\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{array,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,positioning}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Pin}{\mathbb{P}_0}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Ein}{\mathbb{E}_0}
\newcommand{\1}{\mathbf{1}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\En}{\mathcal{E}}
\newcommand{\Pat}{\mathcal{B}}
\newcommand{\Dec}{\mathcal{D}}
\newcommand{\Good}{\mathcal{G}}
\newcommand{\Rlast}{\mathcal{R}}
\newcommand{\nloc}{n_{\mathrm{loc}}}
\newcommand{\lloc}{\ell_{\mathrm{loc}}}
\newcommand{\Csh}{C_{\sharp}}
\newcommand{\A}{\mathsf{A}}
\newcommand{\B}{\mathsf{B}}
\newcommand{\fo}{\varphi}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\dv}{div}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareUrlCommand\lean{\urlstyle{tt}}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1.}\enspace}

\tikzset{
  pt/.style={circle,draw,fill=black,inner sep=0pt,minimum size=3.5pt},
  box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,font=\footnotesize},
  ar/.style={->,>=stealth},
}

\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}
\newcommand{\leanfolder}{\lean{exact-hamilton-decompositions/lean}}
\newcommand{\leanfinalfile}{\lean{Challenge.lean}}
\newcommand{\leanjohnsoncount}{\lean{Decomp.CountLarge.johnsonCounting_all}}

\newcommand{\leanabstract}{The results on all these graphs have been verified in Lean, the criterion only in part.}

\newcommand{\leanstatus}{Theorems~\ref{thm:odd} and~\ref{thm:johnson}, that is, the existence and the count for all the graphs named there, have been proved in the proof assistant Lean~4, without any unproved hypothesis. The same is true for the existence and the count in Theorem~\ref{thm:criterion} when the degree is at most a fixed power of $\ell$.
For larger degrees only a more restrictive form of the criterion is proved there, by a different route; so for the generalized Johnson graphs of large degree the result has been verified, but not the proof given in this paper. The random ordered decompositions are \emph{not} covered. Nothing is said there about a particular $k$, and the present text has not been verified line by line. See Section~\ref{sec:formal}.}

\newcommand{\leancriterion}{%
\item \emph{The criterion for polynomial degree.} The proposition \lean{Decomp.HostCriterion}, in the file \lean{Decomp/Host.lean}, is the existence part of Theorem~\ref{thm:criterion} for graphs with $d\le\ell^{A}$, where $A$ is any constant fixed in advance; it includes copies of $\Pat$ that are not exactly uniform, as in \ref{G4}(a). It is proved, without any hypothesis, as \lean{Decomp.hostCriterion}. Under the same hypotheses, \lean{Decomp.Count.hostCounting} is the estimate \eqref{eq:criterioncount}.
}
\newcommand{\leanjohnson}{%
\item \emph{Generalized Johnson graphs.} The existence statement of Theorem~\ref{thm:johnson} is the proposition \lean{Decomp.JohnsonTheorem}. It is proved, for all parameters and all degrees, as \lean{Decomp.johnsonTheorem_unconditional}. The count \eqref{eq:count}, also for all degrees and uniformly in $k$ and $s$, is \leanjohnsoncount. Both statements include the bipartite double covers. Together they are Theorem~\ref{thm:johnson}.
}
\newcommand{\leanlargecriterion}{%
\item \emph{A restrictive form of the criterion for large degree.} For given exponents in \ref{G1} and \ref{G2} there are constants $T$ and $A$ such that the existence and the estimate \eqref{eq:criterioncount} are proved for graphs with $d\ge\ell^A$ and $N$ large, if the image of each place of $\Pat$ is exactly uniform, each arc of $\Pat$ is mapped to a given arc of $G$ with probability at most $1/(Md)$, and the conditional probabilities in \ref{G3} are at most $\ell^{-T}$ instead of $\ell^{-a}$ (\lean{Decomp.CountLarge.largeHostCounting}).
}

\newcommand{\leanmissing}{%
\item \emph{The criterion for large degree, as it is stated here.} Theorem~\ref{thm:criterion} is not verified for $d>\ell^{2\Theta}$ under the hypotheses \ref{G3} and \ref{G4}(b); only the restrictive form above is.
\item \emph{The proof in this paper for large degree.} The arguments for the regime of high degree in Sections~\ref{sec:sectors} to~\ref{sec:extraction}, in particular the sampling, the matrix martingale and the weak sectors, are not formalized. The formal proof takes the route described in Section~\ref{ss:leanlarge}.
\item \emph{Random ordered decompositions.} The last part of Theorem~\ref{thm:criterion}, with the probabilities $2/d$ and $1/d$ for each cycle and for the matching, is not verified; nor is the corresponding remark after Theorem~\ref{thm:johnson}.
}

\newcommand{\leanscale}{%
\item The criterion is formalized with the scale $n=d$, for degrees that are polynomial in $\ell$, and without the parameter $\Theta$. One constant $A$ bounds the degree and also plays the role of $C_1$ in \ref{G4}(a).
}
\newcommand{\leanweak}{The extension to weak sectors in Theorem~\ref{thm:law} is not used in the formal proof, and is not covered.}

\newcommand{\leanchecks}{At every change of the project, an automatic check of the public repository compiles all its modules on a new machine, compares the statements in \leanfinalfile{} with those that are proved, and verifies the list of axioms. The compiled files can be submitted to the kernel once more with the program \texttt{leanchecker}; the project contains a script for this.}

\newcommand{\leanplace}{The project is public, in the folder \leanfolder{} of the repository \leanrepository, under the Apache License~2.0. The file \leanfinalfile, which imports only Mathlib, contains the definitions and the main statements, with the criterion for polynomial degree.}

\pdftrailerid{}
\hypersetup{pdftitle={Exact Hamilton decompositions of odd graphs, middle levels graphs and generalized Johnson graphs},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Exact Hamilton decompositions]{Exact Hamilton decompositions of odd graphs,\\ middle levels graphs and generalized Johnson graphs}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
The odd graph $O_k$ has the $k$-element subsets of a $(2k+1)$-element set as vertices, and disjoint subsets are
joined. A conjecture attributed to Biggs (1979) says that for $k\ge3$ it contains $\lfloor(k+1)/2\rfloor$ edge-disjoint Hamilton cycles.
We prove this for all sufficiently large $k$: the edges can be partitioned into Hamilton cycles and, if the degree $k+1$ is
odd, one perfect matching. The same holds for the middle levels graph of the cube of dimension $2k+1$ and, uniformly in
the parameters, for all generalized Johnson graphs on a large ground set, except perfect
matchings, and for their bipartite double covers. We also find the logarithm of their number to first order. The results follow from a criterion for regular graphs whose degree may be a small
power of the logarithm of the number of vertices, and whose relative spectral gap may tend to $0$. The last cycles are joined
by switches in copies of a fixed graph with $8340$ vertices. The proof gives no explicit bound for $k$ and
relies on several results of an earlier paper.
\leanabstract
\end{abstract}

\maketitle
\markboth{\MakeUppercase{Exact Hamilton decompositions}}{\MakeUppercase{Exact Hamilton decompositions}}

\setcounter{tocdepth}{1}
{\footnotesize\tableofcontents}

\section{Introduction}\label{sec:intro}

\subsection{The question}
For $k\ge1$ the \emph{odd graph} $O_k$ has as vertices the $k$-element subsets of $\{1,\dots,2k+1\}$, and two subsets
are joined when they are disjoint. It is the sparsest connected Kneser graph with sets of size $k$; its degree is $k+1$, which is about half the
binary logarithm of the number of its vertices. The graph $O_2$ is the Petersen graph, which has no Hamilton cycle.
Whether $O_k$ has one for all $k\ge3$ was asked in the 1970s by Meredith and Lloyd~\cite{ML73} and by Biggs; this was
settled by M\"utze, Nummenpalo and Walczak~\cite{MNW21}. Biggs conjectured much more: the odd graph should contain as many edge-disjoint
Hamilton cycles as its degree allows, namely $\lfloor(k+1)/2\rfloor$, for all $k\ge3$. According to \cite{MMN22}, the question of a decomposition was raised by Meredith and Lloyd as well. We quote this conjecture from M\"utze's
survey~\cite{Mut23}, which refers to \cite{Big79}; we have not consulted the original paper. As far as we know, not even two edge-disjoint Hamilton cycles were known in $O_k$ for general $k$; see
\cite{MMN22}.

A closely related graph is the \emph{middle levels graph} $M_k$. Its vertices are the subsets of $\{1,\dots,2k+1\}$ with $k$ or $k+1$
elements, joined by inclusion. By complementing the larger sets one sees that it is the bipartite double cover of $O_k$. It has a
Hamilton cycle by a theorem of M\"utze~\cite{Mut16}. The question whether it can be decomposed into Hamilton cycles is
mentioned in \cite{MMN22}, with a reference to a survey of Gould~\cite{Gou91}; again, two edge-disjoint cycles were not known~\cite{Mut23}.

\begin{definition}\label{def:exact}
Let $G$ be a $d$-regular graph. An \emph{exact Hamilton decomposition} of $G$ is a partition of its edge set
into $\lfloor d/2\rfloor$ Hamilton cycles and, if $d$ is odd, one perfect matching. We denote by $\Dec(G)$ the
number of these partitions, where the vertices are labelled and the cycles have neither an orientation nor an order.
\end{definition}

\begin{theorem}\label{thm:odd}
There is $k_0$ such that for every $k\ge k_0$ the odd graph $O_k$ and the middle levels graph $M_k$ have an exact
Hamilton decomposition. For each of these graphs, if $N$ is the number of vertices, then as $k\to\infty$
\[
 \log\Dec=\frac{N(k+1)}2\bigl(\log(k+1)-2+o(1)\bigr).
\]
\end{theorem}

In particular Biggs's conjecture, as stated above, is true for all sufficiently large $k$. The proof gives no reasonable value for $k_0$
(Section~\ref{ss:limits}).

\subsection{Generalized Johnson graphs}\label{ss:johnson}
Let $1\le s\le k\le v/2$. The \emph{generalized Johnson graph} $J(v,k,s)$ has as vertices the $k$-element subsets of
$\{1,\dots,v\}$, and $X,Y$ are joined when $\abs{X\setminus Y}=s$. (In \cite{MMN22} these graphs are indexed by the size
$k-s$ of the intersection.) For $s=1$ they are the Johnson graphs, for $s=k$ the Kneser graphs, and $O_k=J(2k+1,k,k)$.
The degree is $d=\binom ks\binom{v-k}s$. For $v=2k=2s$ the graph is a perfect matching; in all other cases with $k\le v/2$ it
is connected. The \emph{bipartite double cover} of a graph $G$ has the vertices $(x,i)$, $x\in V(G)$, $i\in\{0,1\}$, and the edges
$(x,0)(y,1)$ for all ordered pairs of adjacent vertices $x,y$.

\begin{theorem}\label{thm:johnson}
There is $v_0$ such that for all $v\ge v_0$ and all $1\le s\le k\le v/2$, except $v=2k=2s$, the graph $J(v,k,s)$ and its
bipartite double cover have an exact Hamilton decomposition. If $G$ is one of these graphs, $N$ is the number of its
vertices and $d$ its degree, then
\begin{equation}\label{eq:count}
 \log\Dec(G)=\frac{Nd}2\bigl(\log d-2+o(1)\bigr),
\end{equation}
where $o(1)$ tends to $0$ as $v\to\infty$, uniformly in $k$ and $s$.
\end{theorem}

Theorem~\ref{thm:odd} is the case $v=2k+1$, $s=k$. That all connected graphs $J(v,k,s)$ except the Petersen graph have a Hamilton cycle was proved by Merino,
M\"utze and Namrata~\cite{MMN22}, who also mention the question of a decomposition for these families.

The number in \eqref{eq:count} is the largest possible one for a $d$-regular graph, up to the term $o(1)$: this follows from Br\`egman's
inequality for permanents (Section~\ref{ss:counting}). By symmetry there is also a random \emph{ordered}
decomposition in which every edge lies in the $i$-th cycle with probability exactly $2/d$, for each $i$.

\subsection{A criterion}\label{ss:introcriterion}
The proof uses few properties of these graphs. Let $G$ be a $d$-regular graph with $N$ vertices, let $\ell=\lceil\log(2N)\rceil$, and let
$W$ be its adjacency matrix divided by $d$ or, if $G$ is bipartite and we use its two parts, the block of this matrix from one part to
the other. The criterion, Theorem~\ref{thm:criterion}, has three hypotheses, with fixed exponents $a,B>0$:
\begin{itemize}
\item the second singular value of $W$ is at most $1-\ell^{-B}$;
\item every submatrix of $W$ whose numbers of rows and columns are at most a fixed power of $\ell$ has operator norm at most $\ell^{-a}$;
\item there is a random copy in $G$ of a certain fixed graph $\Pat$ with $8340$ vertices, such that each vertex and each arc of the
copy is uniformly distributed, and such that the position of one vertex of the copy gives little information on the position of any other vertex.
\end{itemize}
The conclusion is that $G$ has an exact Hamilton decomposition, with the count \eqref{eq:count}, if $N$ is large. So the degree may be a small power of $\log N$, and the graph need not
be a good expander: the ratio of the second eigenvalue to the degree may tend to $1$, as it does for $O_k$, where
it is $k/(k+1)$. In the third hypothesis the uniform
distribution can be replaced by a weaker condition, in which the deviations from it are transported by a small flow. We include this variant in Theorem~\ref{thm:criterion}, because it does not
make the proof longer and because it is needed for graphs with less symmetry.

\subsection{The idea}\label{ss:idea}
By \cite{V}, a regular graph that satisfies the first two hypotheses has a Hamilton cycle which is \emph{thin}: it uses at most a
constant times its fair share of every cut, and of every quadratic form associated with the graph. If we delete a thin
cycle, the hypotheses remain almost true, so we can
repeat. In this way one can remove cycles until the degree has dropped from $d$ to $d^{1-\delta}$ for some small $\delta>0$. Then the constant
in the definition of ``thin'' has eaten up the spectral gap, and the remainder, an arbitrary regular graph $Q$, is out of
control. At the very end the difficulty is obvious: a $2$-regular graph need not be connected.

The way out is absorption. Before removing anything, we put aside a sparse graph, the \emph{reserve}, of degree $o(d)$, with the following property: for every
regular graph $Q$ of the right degree outside the reserve, the union of $Q$ and the reserve has an exact Hamilton
decomposition. This is Theorem~\ref{thm:reserve}. It clearly suffices. The reserve is organised in levels $V_1,\dots,V_J$, arranged in
a circle, with about $N/J$ vertices each, and most of its edges lead from one level to the next. It does its work in two phases.

\emph{First phase: absorbing $Q$.} We give the edges of $Q$ to a number $p$ of future Hamilton cycles, the \emph{colours}, where $p$ is a bit larger than the degree
of $Q$. A colour receives a few edges of $Q$, which form a matching but may join any two levels. Then we complete each colour to a Hamilton cycle with edges of the reserve, taken from a part that belongs to this colour alone.
Outside the edges of $Q$ the cycle goes up one level at each step, and it is not hard to see
that this works if the number of vertices used by $Q$ is suitably balanced at each level. The balance must be exact, and this is achieved by a second small part of the reserve, whose edges lead
\emph{down} one level: moving one such edge from one colour to another changes the balance by one.

\emph{Second phase: using up the reserve.} What remains of the reserve is a regular graph $D'$, whose edges all go up one level. It must be decomposed completely. All but
a few cycles are again found by the theorem of \cite{V}. For the last cycles, there is no choice left: we have $r$ perfect matchings between any two consecutive levels, and we
combine them to get $r$ factors, each of which may have many cycles. To join the cycles we use a \emph{commutator}, Lemma~\ref{lem:commutator}. This is the graph $\Pat$ of the criterion. It is
the union of $30$ paths, ten in each of three colours, and there are switches which redistribute its edges among the colours. The effect of a switch is a
transposition of two paths of the first colour; the paths of the other two colours still have the same ends as
before. It is built from the two factorisations of the middle levels graph $M_2$ and from the identity
\[
 (0\,s\,a\,b)\,(0\,s\,a\,b)\,(0\,a\,s\,b)=(0\,s)
\]
for permutations (applied from left to right), while the other two colours undergo the cube of a $3$-cycle, which is the identity. Many disjoint copies of $\Pat$, installed in
the reserve from the beginning, allow us to join all cycles of the last $r$ factors one after another, without destroying what has been done before.

The main technical difficulty is that $\log N$ may be as large as the degree, or much larger. If we choose the levels at random, then
somewhere in the graph every bad event will occur. We therefore choose at random, and then repair the bad events locally, in the spirit of the algorithm of Moser and Tardos~\cite{MT10}. The spectral gap, which is much smaller than the
fluctuations of the degrees, survives because the slowly varying functions cannot concentrate on few vertices, an idea already used in \cite{V}.

\subsection{Limits}\label{ss:limits}
We want to be clear about what is not proved.
\begin{itemize}
\item \emph{The result is purely asymptotic.} The numbers $k_0$ and $v_0$ exist, but the proof does not give their values. The exponents that we choose are so small that already the
condition that a certain number of windows fits into the circle of levels forces $\log k>10^{18}$, and the thresholds taken from \cite{V} are not
explicit either. So the conjecture of Biggs remains open for all moderate values of $k$. For $k=3,4,5,6$ decompositions are known according to \cite{MW}, which is our only source for these cases: it attributes those for $k=4,5$ to
Meredith and Lloyd~\cite{ML73}, and mentions computer certificates for $k=3,6$. We have not checked them.
\item \emph{The proof depends on \cite{V}.} We use its main theorem as a black box, and several of its intermediate results; they are listed in Section~\ref{ss:inputs}. That paper is a preprint.
\item \emph{The formal verification does not cover everything.} \leanstatus
\item \emph{No human expert has checked the proof.} See the declaration at the end.
\item The count \eqref{eq:count} has an error $o(Nd)$ in the logarithm. It is not an asymptotic formula for the number itself.
\end{itemize}

\subsection{Related work}\label{ss:related}
\emph{Dense graphs.} For degrees linear in the number of vertices, exact Hamilton decompositions are well understood. K\"uhn and Osthus~\cite{KO13} proved that regular robustly expanding digraphs of linear
degree have one, and Csaba, K\"uhn, Lo, Osthus and
Treglown~\cite{CKLOT} proved this for all $d$-regular graphs on $N$ vertices with $d\ge\lfloor N/2\rfloor$, $N$ large. The number of decompositions in the dense case was estimated by Glebov, Luria and
Sudakov~\cite{GLS}. The strategy of
absorbing the leftover of an approximate decomposition is common to many of these results.

\emph{Sparse graphs.} For $(N,d,\lambda)$-graphs with $d/\lambda$ at least a large constant depending on $\varepsilon$, Dragani\'c, Kim, Lee, Munh\'a Correia, Pavez-Sign\'e and
Sudakov~\cite{DKLMPS} found $(1-\varepsilon)d/2$ edge-disjoint Hamilton cycles, and they conjecture that there is an exact
decomposition. Their hypothesis covers Kneser graphs of sets of size $k$ in a ground set of size at least $Ck$, but not $O_k$ or $M_k$. Our hypotheses are of a different nature: we allow $\lambda/d\to1$, but we require small norms on small sets and
a random copy of $\Pat$. For weak expanders, Brada\v c and Janzer~\cite{BJ26} proved that regular graphs with sublinear
expansion, whose degree is a large power of $\log N$, have a Hamilton cycle, and M\"uyesser~\cite{Muy26} gave another proof with better bounds in a spectral setting. Brada\v c and Janzer
apply this to Kneser graphs, and obtain in $K(2k+t,k)$, for large constant $t$, many edge-disjoint cycles. Particular families of sparse graphs with $\lambda/d\to1$ are known to have exact decompositions; the classical example is the
hypercube of even dimension, see~\cite{BMST20}. We are not aware of a previous general criterion that gives them for sparse regular graphs with $\lambda/d\to1$.

\emph{Cases that were known.} Parts of Theorem~\ref{thm:johnson} are not new. If $v$ is large and $k^2$ is smaller than a suitable constant times $v$, the Kneser graph $K(v,k)$ has degree larger than half
its order, and the existence follows from~\cite{CKLOT}. The graph $J(v,2,1)$ is the line graph of the complete graph $K_v$, for which Bryant, Herke, Maenhaut and Smith~\cite{BHMS20} give a decomposition.

\subsection{Organisation}
Section~\ref{sec:overview} describes the architecture of the proof. Section~\ref{sec:commutator} contains the commutator, and Section~\ref{sec:criterion} the statement of the criterion. Sections~\ref{sec:sectors} and~\ref{sec:resampling} collect the
tools. Two selection theorems follow: Section~\ref{sec:sparsification} selects random edges, and Section~\ref{sec:restriction} random vertices. The first
phase is treated in Section~\ref{sec:absorption}. The architecture of the levels and the second phase are in Section~\ref{sec:architecture}. In Sections~\ref{sec:placement}
and~\ref{sec:reserve} the reserve is constructed. Section~\ref{sec:extraction} removes the first cycles, puts everything together and counts. Section~\ref{sec:johnson} verifies the
criterion for the generalized Johnson graphs. After some remarks in Section~\ref{sec:remarks}, Section~\ref{sec:formal} describes what has been verified in Lean.

\subsection{Conventions}
Graphs are finite and simple. An \emph{arc} is an edge with an orientation; two arcs in opposite directions belong to the same \emph{physical} edge, which can be used only once in a decomposition. Logarithms are natural. Permutations are
composed as maps, except where another order is stated.

As many quantities occur, some letters are used more than once. The numbers $\ell$, $n$ and $T$ (the number of decisive transitions) and the exponents $a_0,B_0,D_0,\delta_0,\kappa$ have the same meaning in the whole paper. The letters
$A$, $C$, $M$, $S$, $\lambda$ and $\rho$, with or without indices and primes, are local: their meaning is fixed in the statement or in the subsection where they occur. Usually $C$ is a constant, which may change from one line to the next, and $A$ is an exponent; but
$A$ also denotes some matrices and sets, and $M$ is the number of rows of the matrix $W$ or, where this is said, a matching. Without an index, $\rho$ is always the number in condition \ref{G4} of the criterion.

\section{Overview of the proof}\label{sec:overview}

We describe the main steps in the case of a non-bipartite graph $G$ whose degree $d$ is a power of $\log N$; so $n=d$ is the natural scale, and
$N$ is larger than every power of $n$. The case of larger degrees is easier in most places, and is treated in parallel.

\subsection{The levels}
Let $T$ be a large constant and $L=3^T$. We arrange $J=KL$ \emph{levels} as follows (Figure~\ref{fig:levels}). There are $K\approx n^\kappa$ \emph{stages}, arranged in a circle, where $\kappa>0$ is
a tiny constant. Each stage consists of $L$ levels, which are indexed by the words $z=(z_1,\dots,z_T)$ with letters in $\{0,1,2\}$. All levels have the same number $m$ of vertices, except that one level (two in the bipartite case) may be a little shorter, for reasons of divisibility.

From one stage to the next the word is kept, except at $T$ \emph{decisive transitions}. At the $j$-th of them the letter $z_j$ changes, according to a rule that depends on the letters after it.
The rule is chosen so that by following it around the circle again and again one visits all $J$ levels before one returns to the starting point. This gives the cyclic order $V_1,\dots,V_J$ of
the levels that is used in the first phase. In the second phase we use at the $j$-th decisive transition also \emph{free} edges, which may change the letters $z_1,\dots,z_{j-1}$ arbitrarily and have to change $z_j$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.0cm,y=0.62cm]
\foreach \i in {0,...,12}{
  \foreach \z in {0,1,2}{
    \ifnum\i=5\ifnum\z=1 \draw[fill=gray!25] (\i-0.17,\z-0.13) rectangle (\i+0.17,\z+0.13);\else\draw[fill=gray!25] (\i-0.17,\z-0.28) rectangle (\i+0.17,\z+0.28);\fi
    \else\draw[fill=gray!25] (\i-0.17,\z-0.28) rectangle (\i+0.17,\z+0.28);\fi
  }}
\foreach \i in {0,2,3,4,5,6,7,8,9,10,11}{
  \foreach \z in {0,1,2} \draw[ar,thick] (\i+0.2,\z)--(\i+0.8,\z);
}
\draw[ar,thick] (1.2,0)--(1.8,2); \draw[ar,thick] (1.2,1)--(1.8,0); \draw[ar,thick] (1.2,2)--(1.8,1);
\draw[ar,gray,dashed] (1.2,0)--(1.8,1); \draw[ar,gray,dashed] (1.2,1)--(1.8,2); \draw[ar,gray,dashed] (1.2,2)--(1.8,0);
\draw[ar,thick] (12.2,0)--(12.7,0); \draw[ar,thick] (12.2,1)--(12.7,1); \draw[ar,thick] (12.2,2)--(12.7,2);
\draw[ar,thick] (-0.7,0)--(-0.2,0); \draw[ar,thick] (-0.7,1)--(-0.2,1); \draw[ar,thick] (-0.7,2)--(-0.2,2);
\draw[blue!60!black,rounded corners=3pt,thick] (7.65,-0.55) rectangle (11.35,2.55);
\node[font=\footnotesize,blue!60!black] at (9.5,2.95) {window};
\node[font=\footnotesize] at (1.5,2.95) {decisive};
\node[font=\footnotesize] at (5,2.95) {short level};
\node[font=\footnotesize,left] at (-0.75,0) {$0$};\node[font=\footnotesize,left] at (-0.75,1) {$1$};\node[font=\footnotesize,left] at (-0.75,2) {$2$};
\draw[ar,bend left=38] (4,1.32) to (6,1.32);
\node[font=\footnotesize] at (6.2,-0.95) {stages, in cyclic order $\longrightarrow$};
\end{tikzpicture}
\caption{The levels for $T=1$. Each box is a level. Bold arrows show the deterministic order; dashed arrows are free edges at the decisive transition. Some arcs jump over
the short level. A window contains copies of the commutator. In the proof there are $T$ decisive transitions and $3^T$ levels in each stage.}\label{fig:levels}
\end{figure}

\subsection{The steps}
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2.2em]
\item \emph{Installing the levels and the commutators} (Section~\ref{sec:placement}). We assign the vertices at random to the levels and, in some \emph{windows} of consecutive stages, to the places
of disjoint copies of $\Pat$. After repairs, the graph between any two consecutive levels still has a weight whose spectral gap is not smaller than a fixed power of $1/n$ (Theorem~\ref{thm:restriction}).
\item \emph{The reserve} (Section~\ref{sec:reserve}). Between consecutive levels we choose disjoint regular graphs: a graph $D$ of degree $h=n^{1-4\kappa}$ whose arcs go up one level, and a graph $D^-$ of degree $b$ whose arcs go
down one level. Inside $D$, at each transition, we choose $p$ disjoint \emph{private} supports, one for each colour of the first phase.
\item \emph{First extraction} (Section~\ref{sec:extraction}). In $G\setminus(D\cup D^-)$, after one perfect matching has been put aside if necessary, we remove thin random Hamilton cycles until the degree is $2q$, where $q\approx\frac12n^{1-\delta_0}$. We orient the remaining graph $Q$ along Euler
tours.
\item \emph{First phase, absorption} (Section~\ref{sec:absorption}). The arcs of $Q\cup D^-$ are coloured with $p$ colours. Each colour is completed, with arcs from its private supports, to one Hamilton cycle.
\item \emph{Second phase, termination} (Section~\ref{sec:architecture}). The remainder $D'$ of $D$ has degree $h'$. Its $h'$ cycles are found in groups $S_1,\dots,S_T,\Rlast$. All cycles of the group $S_j$ are closed at the $j$-th decisive transition, where the degree falls from $h_j$ to $h_{j+1}$, by the theorem
of \cite{V}. The $r$ cycles of the last group $\Rlast$ are obtained with the commutators.
\end{enumerate}

The reason for having several decisive transitions is that each application of \cite{V} lets the degree of a block fall only by a factor $n^{-\delta}$ with a small $\delta$ which we cannot control. So we need about $1/\delta$ of them to descend from
$h'$ to $r=n^{\kappa/10}$, and to keep them independent we use a different transition for each. It is essential that $\delta$ does not depend on $T$. The order in which the constants are chosen is given in Section~\ref{ss:exponents}, with a table.

\subsection{Three points where care is needed}
\emph{(a) No union bound over the vertices.} One should expect that a random choice fails near a given vertex with a probability not smaller than $\exp(-n^{C})$ for some constant $C$, while $N$ may be larger than $\exp(n^{C})$. (This lower bound is only a heuristic; we neither prove nor use it.) The failures are repaired by drawing the variables
concerned again. Lemma~\ref{lem:resampling} controls the law of the result. The estimates for quadratic forms are first proved for the initial law and then transferred to the final one.

\emph{(b) The gap is smaller than the fluctuations.} When a graph is restricted to random subsets, the degrees fluctuate by a relative amount $n^{-c}$ with small $c$, while the gap may be $n^{-B}$ with large $B$. Therefore degrees can be repaired only by a flow whose
divergence becomes tiny after a bounded number of steps of the random walk. This is a condition that can be tested locally (Lemma~\ref{lem:flow}).

\emph{(c) $Q$ is arbitrary.} The reserve is fixed first, and the absorption must work for every $Q$. In Theorem~\ref{thm:absorption}, all randomness is in the colouring, which is drawn after $Q$ is known. Nothing is assumed about how the arcs of
$Q$ are distributed among the levels.

\subsection{Dependencies}
The logical order is the order of the sections, and there is no circularity: Theorem~\ref{thm:absorption} and Proposition~\ref{prop:termination} are statements about graphs with levels that have certain properties; the reserve is then
constructed to have these properties. The figure shows the main dependencies.
\begin{center}
\begin{tikzpicture}[node distance=5mm and 7mm]
\node[box] (V) {thin cycles \cite{V}\\ Theorem~\ref{thm:law}};
\node[box,right=of V] (S) {sparsification\\ Theorem~\ref{thm:sparsification}};
\node[box,right=of S] (R) {restriction\\ Theorem~\ref{thm:restriction}};
\node[box,right=of R] (C) {commutator\\ Lemma~\ref{lem:commutator}};
\node[box,below=8mm of V] (A) {termination\\ Proposition~\ref{prop:termination}};
\node[box,below=8mm of S] (B) {absorption\\ Theorem~\ref{thm:absorption}};
\node[box,below=8mm of R] (P) {placement\\ Prop.~\ref{prop:placement}, \ref{prop:network}};
\node[box,below=8mm of B] (Re) {reserve\\ Theorem~\ref{thm:reserve}};
\node[box,right=20mm of Re] (F) {criterion\\ Theorem~\ref{thm:criterion}};
\draw[ar] (V)--(A); \draw[ar] (V)--(B); \draw[ar] (R)--(B); \draw[ar] (R)--(P); \draw[ar] (C)--(P);
\draw[ar] (A)--(Re); \draw[ar] (B)--(Re); \draw[ar] (P)--(Re); \draw[ar] (S.south west) .. controls +(-0.55,-0.9) and +(-1.0,0.5) .. (Re.north west); \draw[ar] (Re)--(F);
\end{tikzpicture}
\end{center}

\section{A transposition that leaves two other colours unchanged}\label{sec:commutator}

This section is finite combinatorics. For integers $0<j<u$ let $H(u,j)$ denote the graph whose vertices are the subsets of a $u$-element set with $j$ or $j+1$ elements, joined by inclusion. We call the vertices with $j$ elements \emph{left} and the
others \emph{right}. So $M_k=H(2k+1,k)$.

\subsection{The commutator}

\begin{lemma}[Commutator with three colours]\label{lem:commutator}
There is a connected bipartite graph $\Pat$ with $8340$ vertices, called \emph{places}, which are arranged in $314$ stages such that all edges join consecutive stages. It has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Pat$ is a subgraph of $H(1701,850)$. The odd stages consist of left vertices and the even stages of right vertices.
\item There are $2^9$ \emph{settings}. In each setting all edges of $\Pat$ are partitioned among three colours, one \emph{principal} and two \emph{auxiliary} colours, and the edges of each colour form ten disjoint paths from the first to the last
stage. The first and the last stage have ten places each. Every stage has either ten places, each of which is used by all three colours \emph{(common stages)}, or thirty places, ten for each colour \emph{(separate stages)}. The set of
the places used by a colour does not depend on the setting.
\item For each colour, let the ten paths of a reference setting be numbered from $0$ to $9$. In the setting $(t_1,\dots,t_9)\in\{0,1\}^9$ the principal path which starts at the beginning of the reference path $w$ ends at the end of the reference path $w'$, where $w'$ is the
image of $w$ under the product, in the order $s=1,\dots,9$, of the transpositions $(0\,s)$ with $t_s=1$. The auxiliary paths have the same ends in all settings.
\end{enumerate}
\end{lemma}

\begin{proof}
\step{Two factorisations of $H(5,2)$} Number the $2$-element subsets of a $5$-element set in lexicographic order from $0$ to $9$: $12,13,14,15,23,24,25,34,35,45$. The number $i$ also denotes the right vertex of $H(5,2)$ that is the
\emph{complement} of the $i$-th pair. So $i$ on the left and $j$ on the right are adjacent if the $i$-th and the $j$-th pair are disjoint. For $c=0,1,2$ define permutations $F_c,G_c$ of $\{0,\dots,9\}$ by the lists of the images of $0,1,\dots,9$:
\[
\begin{array}{c|c|c|c}
 c & F_c & G_c & F_c^{-1}G_c\\ \hline
 0&7564981320&7564982301&(6\,8\,9)\\
 1&8945237601&8945317620&(4\,5\,9\,8)\\
 2&9687312054&9687231054&(4\,6\,5)
\end{array}
\]
In each of the ten columns the three digits of $F$ are the three neighbours of the corresponding vertex, and the same three digits appear for $G$. So $F_0,F_1,F_2$ and $G_0,G_1,G_2$ are two partitions of the edges of $H(5,2)$ into three perfect matchings. The principal colour is $c=1$.

\step{Chaining 27 copies} Take $27$ disjoint copies of $H(5,2)$, each on two common stages. For each colour $c$ and each copy $i$ we choose a bijection $\lambda_{c,i}$ from the set $\{0,\dots,9\}$ of \emph{wires} to the left vertices of the copy. In the reference setting all copies use the matchings $F_c$, so the
wire $w$ of colour $c$ leaves the copy $i$ at the right vertex $F_c\lambda_{c,i}(w)$. We join this vertex to the left vertex $\lambda_{c,i+1}(w)$ of the next copy by a path of length $11$ of colour $c$; the interiors of the $30$ paths between two consecutive copies are disjoint. Thus in the reference setting each colour has ten paths from the first to the last stage, and the wire is constant along each of them. If the copy $i$ is switched to the matchings
$G_c$, then the path that enters it on the wire $w$ leaves it on the wire $w'$ with $F_c\lambda_{c,i}(w')=G_c\lambda_{c,i}(w)$; that is, the copy permutes the wires of colour $c$ by
\[
 \lambda_{c,i}^{-1}\,F_c^{-1}G_c\,\lambda_{c,i}.
\]
By the choice of $\lambda_{c,i}$ we can make this any permutation with the cycle type of $F_c^{-1}G_c$, independently for the three colours and for all copies.

We group the copies into nine consecutive triples; the three copies of the $s$-th triple are switched together, by the command $t_s$. For an auxiliary colour we let all three copies of a triple act by the same $3$-cycle. Then the whole triple acts by its cube, the identity. For the principal colour we choose
$a\ne b$ outside $\{0,s\}$ and let the three copies act by $(0\,s\,a\,b)$, $(0\,s\,a\,b)$, $(0\,a\,s\,b)$, in this order. Under the product
\[
 0\mapsto s\mapsto a\mapsto s,\qquad s\mapsto a\mapsto b\mapsto0,\qquad a\mapsto b\mapsto0\mapsto a,\qquad b\mapsto0\mapsto s\mapsto b,
\]
so the triple acts by $(0\,s)$. This proves (iii). There are $2\cdot27+10\cdot26=314$ stages and $27\cdot20+26\cdot30\cdot10=8340$ places. Common stages are the $54$ stages of the copies. Property (ii) is clear.

\step{Realisation in $H(1701,850)$} In the ground set choose disjoint sets: a \emph{core} $U$ of size $847$, five \emph{positions}, $27$ \emph{markers} $u_1,\dots,u_{27}$, and $780$ \emph{symbols}, one for each of the $26\cdot30$ connecting paths. This is possible as
$847+5+27+780\le1701$. The left vertices of the copy $i$ are the sets $U\cup\{u_i\}\cup\{\text{two positions}\}$, and its right vertices the sets $U\cup\{u_i\}\cup\{\text{three positions}\}$; they have $850$ and $851$ elements. Fix two elements $f_1,f_2$ of $U$.

Consider a connecting path from a right vertex $X$ of the copy $i$ to a left vertex $Y$ of the copy $i+1$, let $z$ be its symbol, and choose $v\in U\setminus\{f_1,f_2\}$, different for the $780$ paths. Let $e=\abs{Y\setminus X}$. As
$Y\setminus X$ contains $u_{i+1}$ and at most two positions, $e\in\{1,2,3\}$. Write $Y\setminus X=\{y_1,\dots,y_e\}$ and $X\setminus Y=\{x_1,\dots,x_{e+1}\}$. The path starts at $X$, removes $v$, adds $z$, then makes the following seven steps, where $-$ is a removal and $+$ an addition,
\begin{align*}
 e=1:&\quad -f_1,\ +y_1,\ -f_2,\ +f_1,\ -x_1,\ +f_2,\ -x_2,\\
 e=2:&\quad -f_1,\ +y_1,\ -x_1,\ +y_2,\ -x_2,\ +f_1,\ -x_3,\\
 e=3:&\quad -x_1,\ +y_1,\ -x_2,\ +y_2,\ -x_3,\ +y_3,\ -x_4,
\end{align*}
and finally adds $v$ and removes $z$. It has $11$ steps, alternately down and up, and ends at $Y$. In each of the three lists the eight sets before, between and after the seven steps are different. Hence the ten interior vertices of the path are different. The first one is $X\setminus\{v\}$, the only place of
$\Pat$ that does not contain the core and has no symbol, except for the similar vertices of the other paths, which lack a different element of the core. The other nine contain the symbol $z$, which belongs to this path alone. The copies of $H(5,2)$ are disjoint because of their markers. So all $8340$ places are different vertices of $H(1701,850)$.

Finally $\Pat$ is connected, as $H(5,2)$ is connected and consecutive copies are joined.
\end{proof}

The finite statements in this proof (the table, the nine products, and the injectivity) can easily be checked by a computer, and we have done this with two independent programs.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.92cm,y=0.42cm]
\foreach \k/\x in {1/0,2/4,3/8}{
  \draw[rounded corners=2pt,fill=gray!12] (\x,-0.6) rectangle (\x+1.6,8.6);
}
\node[font=\footnotesize] at (0.8,4) {$(0\,s\,a\,b)$};
\node[font=\footnotesize] at (4.8,4) {$(0\,s\,a\,b)$};
\node[font=\footnotesize] at (8.8,4) {$(0\,a\,s\,b)$};
\node[font=\footnotesize] at (0.8,1.5) {$\sigma$};\node[font=\footnotesize] at (4.8,1.5) {$\sigma$};\node[font=\footnotesize] at (8.8,1.5) {$\sigma$};
\node[font=\footnotesize] at (0.8,0) {$\sigma'$};\node[font=\footnotesize] at (4.8,0) {$\sigma'$};\node[font=\footnotesize] at (8.8,0) {$\sigma'$};
\foreach \y/\lab in {7.5/0,6.3/s,5.1/a,3.0/b}{
 \draw[thick] (-1.4,\y)--(0,\y); \draw[thick] (1.6,\y)--(4,\y); \draw[thick] (5.6,\y)--(8,\y); \draw[ar,thick] (9.6,\y)--(11,\y);
 \node[font=\footnotesize,left] at (-1.4,\y) {$\lab$};}
\foreach \y/\lab in {7.5/s,6.3/0,5.1/a,3.0/b} \node[font=\footnotesize,right] at (11,\y) {from $\lab$};
\foreach \y in {1.7,1.3}{\draw[dashed] (-1.4,\y)--(0,\y);\draw[dashed] (1.6,\y)--(4,\y);\draw[dashed] (5.6,\y)--(8,\y);\draw[dashed,ar] (9.6,\y)--(11,\y);}
\foreach \y in {0.2,-0.2}{\draw[dotted,thick] (-1.4,\y)--(0,\y);\draw[dotted,thick] (1.6,\y)--(4,\y);\draw[dotted,thick] (5.6,\y)--(8,\y);\draw[dotted,thick,ar] (9.6,\y)--(11,\y);}
\node[font=\footnotesize,right] at (11,1.5) {$\sigma^3=1$};\node[font=\footnotesize,right] at (11,0) {$\sigma'^3=1$};
\end{tikzpicture}
\caption{One command of the commutator. Each box is a copy of $H(5,2)$, switched from the matchings $F_c$ to $G_c$. The principal colour (solid; four of the ten wires are shown) undergoes the transposition $(0\,s)$, the two auxiliary colours (dashed,
dotted) the cube of a $3$-cycle.}\label{fig:commutator}
\end{figure}

\subsection{Joining cycles by transpositions}
Let $\fo$ be a permutation of a finite set, all of whose cycles meet a subset $E$. The \emph{first return map} of $\fo$ to $E$ sends $x\in E$ to the first of the elements $\fo(x),\fo^2(x),\dots$ that lies in $E$. It has the same number of cycles as $\fo$.

\begin{lemma}[Fusion]\label{lem:fusion}
Let $P$ be a permutation of a finite set $E$, and let $\tau_1,\dots,\tau_m$ be transpositions of $E$. Consider the graph on $E$ in which $x$ is joined to $P(x)$ for all $x$ and the two points moved by $\tau_i$ are joined for all $i$. If this graph is connected, then there
are $t_1,\dots,t_m\in\{0,1\}$ such that the permutation $P\circ\tau_m^{t_m}\circ\dots\circ\tau_1^{t_1}$ has a single cycle.
\end{lemma}
\begin{proof}
We choose $t_m,t_{m-1},\dots,t_1$ in this order. If $R$ is the permutation $P\circ\tau_m^{t_m}\circ\dots\circ\tau_{i+1}^{t_{i+1}}$ and $\tau_i=(x\,y)$, we put $t_i=1$ if and only if $x,y$ lie in different cycles of $R$. In this case the two cycles become one cycle of $R\circ\tau_i$, and all
other cycles remain. So the partition of $E$ into cycles only becomes coarser. At the end the two points of every $\tau_i$ are in the same cycle, and so are $x$ and $P(x)$, for all $x$. As the graph is connected, there is only one cycle.
\end{proof}

Note that the edges between $x$ and $P(x)$ count: the transpositions alone need not connect $E$. In the proof of Proposition~\ref{prop:termination} they connect only the paths with the same last letter, and the cycles of $P$ do the rest.

We shall apply this as follows. A factor of a graph with cyclically arranged stages is a union of cycles which go around the circle, and pass through a window of stages which contains copies of $\Pat$. Let $E$ be the set of the vertices at the entrance of the window, and $P$ the first return map in the reference
setting. For each command in the window, let $\tau_i$ be the transposition of the two reference paths concerned, identified with their entrances. The commands are ordered as they follow each other in the window, and commands in disjoint copies at the same stages commute. Then the first return map for a general setting is $P\circ\tau_m^{t_m}\circ\dots\circ\tau_1^{t_1}$. For the auxiliary colours the first return
map does not depend on the setting.

\section{The criterion}\label{sec:criterion}

\subsection{Blocks, places and divergences}
Let $G$ be a $d$-regular graph with $N$ vertices. We consider two cases.
\begin{itemize}
\item \emph{One part.} $W=A_G/d$, where $A_G$ is the adjacency matrix. Rows and columns are both indexed by $V(G)$, and we put $M=N$.
\item \emph{Two parts.} $G$ is bipartite with a fixed bipartition, and $W$ is the block of $A_G/d$ whose rows are the left vertices and whose columns are the right ones. We put $M=N/2$.
\end{itemize}
So $W$ is a doubly stochastic matrix with $M$ rows and $M$ columns, and $Md$ entries equal to $1/d$. In the second case the transposed matrix $W^\top$ describes the arcs from right to left.

The rows and the columns of a matrix are always regarded as different \emph{places}, even if they correspond to the same vertex. Let $\sigma_x=1$ if $x$ is a row and $\sigma_x=-1$ if $x$ is a column. A \emph{flow} on a nonnegative matrix $Y$ is a real matrix $F$
with the same rows and columns that vanishes where $Y$ does. We write $\abs F\le tY$ if $\abs{F_{xy}}\le tY_{xy}$ for all $x,y$. The \emph{divergence} of $F$ is the function on places
\[
 (\dv F)_x=\sum_yF_{xy}\ \ (x\text{ a row}),\qquad(\dv F)_y=-\sum_xF_{xy}\ \ (y\text{ a column}).
\]

\subsection{Hypotheses}
Let $\ell=\lceil\log(2N)\rceil$. Norms of matrices are Euclidean operator norms, and $\sigma_2$ is the second largest singular value.

\begin{definition}\label{def:data}
The \emph{data} consist of real numbers $0<a<1$, $B\ge1$, $0<\rho<1$, $C_1\ge1$, an integer $\Theta\ge1000(B+2)+1$ and a function $\lloc\colon\mathbb N\to\mathbb N$. A $d$-regular graph $G$ with $N$ vertices, in one of the two cases above, \emph{satisfies the hypotheses} with these data
if the following hold.
\begin{enumerate}[label=\textup{(G\arabic*)}]
\item\label{G1} $\sigma_2(W)\le1-\ell^{-B}$.
\item\label{G2} If $C\in\mathbb N$, $\ell\ge\lloc(C)$ and $\abs S,\abs{S'}\le\ell^C$, then $\norm{W_{S,S'}}\le\ell^{-a}$.
\item\label{G3} There is a random injective map $\phi$ from the places of $\Pat$ to the vertices of $G$ that maps edges to edges; in the case of two parts it maps left places to left vertices and right places to right vertices. For any two different places
$\zeta,\zeta'$ of $\Pat$ and all vertices $x,y$ with $\Prob(\phi(\zeta)=x)>0$,
\[
 \Prob\bigl(\phi(\zeta')=y\mid\phi(\zeta)=x\bigr)\le\ell^{-a}.
\]
\item\label{G4} For a place $\zeta$ let $\beta_\zeta(x)=M\,\Prob(\phi(\zeta)=x)-1$, where $x$ runs over the $M$ vertices of $G$ (in the case of two parts, over the vertices of the part to which $\zeta$ is mapped).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $d\le\ell^{2\Theta}$, then for any two adjacent places $\zeta,\zeta'$ and any edge $xy$ of $G$ we have $\Prob(\phi(\zeta)=x,\phi(\zeta')=y)\le C_1/(Md)$. Moreover the function on the places of $W$ which is equal to $\beta_\zeta$ on the rows and $0$ on the columns (or $0$ on the rows and
$\beta_\zeta$ on the columns, if $\zeta$ is mapped to the right part) is the divergence of a flow $F$ on $W$ with $\abs F\le\ell^{-\rho}W$.
\item If $d>\ell^{2\Theta}$, then $\abs{\beta_\zeta(x)}\le\ell^{-\Theta/2}$ for all $x$.
\end{enumerate}
\end{enumerate}
\end{definition}

\begin{remark}[Uniform copies]\label{rem:uniform}
Suppose that the image of each place is uniformly distributed over its $M$ possible values, and that for adjacent places $\zeta,\zeta'$ the arc $\phi(\zeta)\phi(\zeta')$ is uniformly distributed over the $Md$ arcs of $G$, or over the $Md$ arcs from one part to the other in the required direction. Then \ref{G4} holds for all
$\Theta$ and $\rho$, with $C_1=1$ and $\beta_\zeta=0$. This is the case for the graphs in Theorem~\ref{thm:johnson}. In general, \ref{G4}(a) says that the deviations from the uniform distribution are small, and also that they can be balanced by moving mass \emph{locally}. If there
is only a bound on the size of $\beta_\zeta$, the spectral gap may be too small to correct them.
\end{remark}

In the case of one part it does not matter whether one puts $\beta_\zeta$ on the rows or on the columns: if $F$ has the divergence $\beta_\zeta$ on the rows and $0$ on the columns, then $-F^\top$ has the divergence $0$ on the rows and $\beta_\zeta$ on the columns, and $W$ is symmetric.

\begin{theorem}[Criterion]\label{thm:criterion}
For all data there are $N_0$ and a function $\varepsilon(N)\to0$ such that the following holds. Let $G$ be a $d$-regular graph with $N\ge N_0$ vertices that satisfies the hypotheses with these data. Then $G$ has an exact Hamilton decomposition, and
\begin{equation}\label{eq:criterioncount}
 \Bigl\lvert\log\Dec(G)-\frac{Nd}2(\log d-2)\Bigr\rvert\le\varepsilon(N)\,Nd .
\end{equation}
If moreover the automorphism group of $G$ is transitive on the edges, there is a random ordered exact Hamilton decomposition in which, for each $i$, the $i$-th cycle contains every edge with probability $2/d$, and the perfect matching, if there is one, contains every edge with probability $1/d$.
\end{theorem}

The number $N_0$ depends on all the data, in particular on the function $\lloc$, which describes how fast the local condition \ref{G2} sets in. We do not have an explicit value.

\subsection{Two regimes and the scale \texorpdfstring{$n$}{n}}\label{ss:scale}
From now on we fix the data. We introduce an integer $n$, the \emph{scale}, in one of two ways.
\begin{itemize}
\item \emph{Low degree:} if $d\le\ell^{2\Theta}$, then $n=d$. By \ref{G2} for single entries, $1/d\le\ell^{-a}$, so $\ell^a\le n\le\ell^{2\Theta}$.
\item \emph{High degree:} if $d>\ell^{2\Theta}$, then $n=\ell^\Theta$. So $d>n^2$.
\end{itemize}
In both regimes $n\to\infty$ as $N\to\infty$, and $N\ge\frac12e^{\ell-1}$ is larger than every fixed power of $n$. Fix
\begin{equation}\label{eq:a0}
 0<a_0<\frac{\min(a,\rho)}{16\,\Theta},\qquad B_0=\max(1,B/a),\qquad D_0=2/a .
\end{equation}
Then for large $N$ we have the following estimates.
\begin{itemize}
\item[] \emph{Low degree:} $\log(4N)\le n^{D_0}$ and $1-\sigma_2(W)\ge n^{-B_0}$.
\item[] \emph{High degree:} $\log(4N)\le n^{1/1000}$ and $1-\sigma_2(W)\ge n^{-1/1000}$; in \ref{G4}(b) we have $\abs{\beta_\zeta}\le n^{-1/2}$.
\item[] \emph{Both regimes:} $\norm{W_{S,S'}}\le n^{-8a_0}$ if $\abs S,\abs{S'}\le n^C$, for every fixed $C$, if $n$ is large in terms of $C$; and the conditional probabilities in \ref{G3} and the number $\ell^{-\rho}$ in \ref{G4}(a) are at most $n^{-8a_0}$.
\end{itemize}
Indeed, $\ell^{-a}\le n^{-a/(2\Theta)}$ in the first and $\ell^{-a}=n^{-a/\Theta}$ in the second regime, and $\ell^{2\Theta C}\ge n^C$. For the high regime note that $\Theta>1000(B+2)$, so that $\log(4N)\le2\ell\le n^{1/1000}$.

\emph{Uniformity.} In the following sections there will be many statements ``for large $n$''. The implied thresholds, and the rates of all terms $o(1)$, depend only on the data and on the exponents that have been fixed. We say that a quantity is \emph{polynomial} if it is at most
$n^{C}$ for a fixed exponent $C$, and \emph{negligible} if it is $O(n^{-C})$ for every fixed $C$. We write $x\asymp y$ if $x/y$ is bounded from above and below by positive constants.

\subsection{What has to be proved}
Theorem~\ref{thm:criterion} will be deduced in Section~\ref{sec:extraction} from the following statement, which contains the combinatorial part of the argument. An orientation of a graph is \emph{balanced} if at every vertex the in-degree is equal to the out-degree.

\begin{theorem}[Absorbing reserve]\label{thm:reserve}
For all data there is $\delta_*>0$ such that for each $\delta_0\in(0,\delta_*)$ there is $\kappa>0$ with the following property, for $N$ large. Let $G$ be a graph that satisfies the hypotheses, let $n$ be its scale and $q=\lfloor n^{1-\delta_0}/2\rfloor$. There are $h,b=O(n^{1-\kappa})$ and oriented
subgraphs $D,D^-$ of $G$ without common physical edges, such that $D$ has all in- and out-degrees equal to $h$, $D^-$ has all in- and out-degrees equal to $b$, and:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $G_0=G\setminus(D\cup D^-)$, a regular graph of degree $d_0=d-2h-2b$, and let $W_0$ be the block of $G_0$ divided by $d_0$. Then $1-\sigma_2(W_0)\ge\frac12(1-\sigma_2(W))$, and $\norm{(W_0)_{S,S'}}\le n^{-7a_0}$ for $\abs S,\abs{S'}\le n^C$, for every fixed $C$ and $n$ large in terms of $C$.
\item For every subgraph of $G_0$ that is regular of degree $2q$, and every balanced orientation $Q$ of it, the arcs of $Q\cup D^-\cup D$ can be partitioned into $q+b+h$ oriented Hamilton cycles of $G$.
\end{enumerate}
\end{theorem}

\section{Sectors, flows and thin cycles}\label{sec:sectors}

\subsection{Energy and gap}
Let $Y$ be a nonnegative matrix. For a function $f$ on its places let
\[
 \En_Y(f)=\sum_{x,y}Y_{xy}(f_x-f_y)^2 ,
\]
where $x$ runs over the rows and $y$ over the columns. A set of entries, or a bipartite graph between rows and columns, is identified with its $0$-$1$ matrix; so $\En_M$ is defined for a matching $M$. For a set $U$ of places, $\En_Y(\1_U)$ is the total weight of the entries
with exactly one of their two places in $U$. Let $r_x$ be the sum of the entries in the row or column $x$, the \emph{degree} of $x$. The \emph{gap} of $Y$ is the largest $\lambda$ such that
\[
 \En_Y(f)\ge\lambda\min_{c\in\R}\sum_xr_x(f_x-c)^2\qquad\text{for all }f .
\]
If $Y$ is doubly stochastic, let $P$ be the symmetric matrix on the set of all places with the off-diagonal blocks $Y$ and $Y^\top$, the \emph{walk} of $Y$. Then $\En_Y(f)=\ip f{(I-P)f}$, the eigenvalues of $P$ are $\pm$ the singular values of $Y$, and the gap is $1-\sigma_2(Y)$. A function on the places is
\emph{centred} if its sum is $0$. If $Y'\ge cY$ entrywise, then $\En_{Y'}\ge c\En_Y$. We often compare gaps in this way.

\begin{definition}\label{def:sector}
A \emph{sector} with exponents $(a_1,B_1,D_1)$, where $0<a_1<1$ and $B_1,D_1>0$, is a doubly stochastic matrix $Y$ such that
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item\label{S1} the gap of $Y$ is at least $n^{-B_1}$;
\item\label{S2} $Y$ has at most $\exp(n^{D_1})$ places;
\item\label{S3} the positive entries of $Y$ are at least $n^{-D_1}$;
\item\label{S4} for all $C\in\mathbb N$, if $n\ge\nloc(C)$ and $\abs S,\abs{S'}\le n^C$, then $\norm{Y_{S,S'}}\le n^{-a_1}$.
\end{enumerate}
We call $a_1$ the \emph{dispersion exponent}. Several sectors are \emph{uniform} if they have the same exponents and the same function $\nloc$. A \emph{weak sector} satisfies \ref{S1}, \ref{S2}, \ref{S4}, but not necessarily \ref{S3}. All exponents may be made worse, that is, $a_1$ smaller and $B_1,D_1$ larger.
\end{definition}

The function $\nloc$ will always be determined by the data and the exponents chosen before. By \ref{S3} every place has at most $n^{D_1}$ neighbours in the support, and by \ref{S4} all entries are at most $n^{-a_1}$. A sector has more than $n^C$ places for every $C$, if $n$ is large, because a doubly stochastic matrix has norm $1$.
A \emph{ball} is a ball in the graph of the support, and balls of fixed radius have polynomial size.

If $Y$ is a sector and $Y'=(1+o(1))Y$ is doubly stochastic, then $Y'$ is a sector with slightly worse exponents. The same holds for $Y^\top$, and if the columns are renamed by a bijection.

\subsection{Flows}

\begin{lemma}[Flows and cuts]\label{lem:cutflow}
Let $Y$ be a nonnegative matrix, $\beta$ a function on its places and $t\ge0$. There is a flow $F$ with $\abs F\le tY$ and $\dv F=\beta$ if and only if $\sum_x\beta_x=0$ and
\begin{equation}\label{eq:cut}
 \Bigl\lvert\sum_{x\in U}\beta_x\Bigr\rvert\le t\,\En_Y(\1_U)\qquad\text{for every set $U$ of places.}
\end{equation}
\end{lemma}
\begin{proof}
This is the max-flow min-cut theorem \cite{FF56} for the bipartite graph with capacity $tY_{xy}$ in both directions, after a source has been joined to the places with $\beta_x>0$ and a sink to those with $\beta_x<0$.
\end{proof}

A flow with divergence $\beta$ changes the degrees of a matrix: the degrees of $Y+F$ are $r_x+\sigma_x\beta_x$. Note that entries which join two places of $U$ contribute nothing to $\sum_{U}\beta_x$ if $\beta_x=\sigma_x\deg_Z(x)$ for a matrix $Z$.

\begin{corollary}[Deletion]\label{cor:deletion}
Let $Y$ be nonnegative, $0\le Z\le Y$ and $\En_Z\le\eta\En_Y$, where $0\le\eta<1$. There is a matrix with the same degrees as $Y$ whose entries lie between $(1\pm\frac{\eta}{1-\eta})(Y-Z)_{xy}$.
\end{corollary}
\begin{proof}
We need a flow on $Y-Z$ with divergence $\beta_x=\sigma_x\deg_Z(x)$. We have $\abs{\sum_U\beta_x}\le\En_Z(\1_U)\le\eta\En_Y(\1_U)$ and $\En_{Y-Z}\ge(1-\eta)\En_Y$. Apply Lemma~\ref{lem:cutflow}.
\end{proof}

\begin{lemma}[Flows from the walk]\label{lem:flow}
Let $Y$ be a doubly stochastic matrix with gap at least $n^{-B_2}$ and at most $\exp(n^{D_2})$ places, where $B_2,D_2>0$, let $P$ be its walk, and let $\beta$ be a centred function. For every integer $j\ge0$ there is a flow $F$ with $\dv F=\beta$ and $\abs F\le tY$, where
\begin{equation}\label{eq:smooth}
 t=C\bigl(j\norm\beta_\infty+n^{B_2+D_2}\norm{P^j\beta}_\infty\bigr)
\end{equation}
and $C$ is a constant depending only on $B_2,D_2$.
\end{lemma}
\begin{proof}
This is \cite[Lemma~4.3]{V}; here is the argument. The lazy walk $P'=(I+P)/2$ has its spectrum in $[0,1-\frac12n^{-B_2}]$ on centred functions. Comparing the uniform with the Euclidean norm we lose at most a factor $\exp(n^{D_2})$, so $\norm{P'^{\,s}f}_\infty\le\frac12\norm f_\infty$ for centred $f$ and some
$s=O(n^{B_2+D_2})$. Hence
\[
 g=\sum_{i<j}P^i\beta+\tfrac12\sum_{i\ge0}P'^{\,i}P^j\beta
\]
converges, $\norm g_\infty$ is bounded by the right side of \eqref{eq:smooth} for a suitable $C$, and $(I-P)g=\beta$ because $I-P=2(I-P')$. Put $F_{xy}=Y_{xy}(g_x-g_y)$. Then $\dv F=(I-P)g=\beta$.
\end{proof}

We shall use \eqref{eq:smooth} in the following way. The function $\beta$ is a random error in the degrees, of size $n^{-c}$ with small $c$; but it is a sum of local contributions, so that $P^j\beta$ is much smaller than any given power of $n$ if $j$ is large. Therefore the large factor $n^{B_2+D_2}$ does no harm.

\subsection{Slow functions do not concentrate}\label{ss:slow}
Let $Y$ be a sector with exponents $(a_1,B_1,D_1)$ and walk $P$. For each fixed $j$,
\begin{equation}\label{eq:shortproduct}
 \max_{x,y}(P^j)_{xy}\le C_j\,n^{-a_1j}.
\end{equation}
Indeed the paths of length $j$ from $x$ stay in a ball of polynomial size, and the restriction of $P$ to this ball has norm at most $n^{-a_1}$, by \ref{S4}.

For $0<\theta\le1$ let $U_\theta$ be the space spanned by the eigenvectors of $P$ whose eigenvalue has modulus at least $\theta$. These are the \emph{slow} functions. The space $U_\theta$ contains the constants and is invariant under $P$, and
\begin{equation}\label{eq:fast}
 \En_Y(v)\ge(1-\theta)\norm v_2^2\qquad\text{if $v$ is orthogonal to }U_\theta.
\end{equation}

\begin{lemma}[Slow functions]\label{lem:slow}
For every function $u\ge0$ on the places, every $j\ge0$ and $g\in U_\theta$,
\begin{equation}\label{eq:slow}
 \sum_xu_xg_x^2\le\theta^{-2j}\,\norm{P^ju}_\infty\,\norm g_2^2 .
\end{equation}
If $g$ is also centred, then $\norm g_2^2\le n^{B_1}\En_Y(g)$. In particular, if $\theta\ge n^{-a_1/4}$, then for every $C$ we have $g_x^2\le n^{-C}\En_Y(g)$ for all places $x$ and all centred $g\in U_\theta$, if $n$ is large.
\end{lemma}
\begin{proof}
Write $g=P^jv$ with $v\in U_\theta$ and $\norm v_2\le\theta^{-j}\norm g_2$. By Jensen's inequality $g_x^2\le(P^j(v^2))_x$, and $P$ is symmetric, so the left side is at most $\ip{P^ju}{v^2}$. The second claim is the definition of the gap. For the last one take $u=\1_{\{x\}}$, use \eqref{eq:shortproduct}, and take $j$ large.
\end{proof}

\begin{lemma}[Removal of few places]\label{lem:removal}
Let $0\le\alpha<a_1$. Remove from a sector $Y$ equally many rows and columns, at most $n^\alpha$ of each. The remaining rectangle carries a sector $Y'=(1+O(n^{\alpha-a_1}))Y$, whose gap is at least $(1-o(1))$ times the gap of $Y$. Moreover, let $\eta_x$ be the weight lost by the remaining place $x$, and $\eta_x=0$ for the removed places.
Then
\begin{equation}\label{eq:loss}
 \sum_x\eta_xf_x^2=o(1)\,\En_Y(f)\qquad\text{for all centred functions $f$.}
\end{equation}
\end{lemma}
\begin{proof}
The first part is a special case of \cite[Corollary~4.5]{V}. The estimate \eqref{eq:loss} is contained in its proof \cite[Lemma~4.4]{V}: write $f=(I-P^j)f+P^jf$. As $(1-x^j)^2\le2j^2(1-x)$ for $-1\le x\le1$, we have $\norm{(I-P^j)f}_2^2\le2j^2\En_Y(f)$, and Jensen's inequality gives
\[
 \sum_x\eta_xf_x^2\le4j^2\norm\eta_\infty\En_Y(f)+2\norm{P^j\eta}_\infty\norm f_2^2 .
\]
Here $\norm\eta_\infty\le n^{\alpha-a_1}$, $\norm f_2^2\le n^{B_1}\En_Y(f)$, and $\norm{P^j\eta}_\infty$ is smaller than any given power of $n$ for large $j$, by \eqref{eq:shortproduct}, since $\eta$ is supported on polynomially many places.
\end{proof}

\subsection{What we use from the paper on arc marginals}\label{ss:inputs}
Besides the elementary facts above we use the following results of \cite{V}. The numbers refer to its second version.
\begin{enumerate}[label=\textup{(V\arabic*)}]
\item\label{V1} \emph{Theorem~1.3.} Let $V=V_0\sqcup\dots\sqcup V_{r-1}$ with $r\le n^{D_1}$ classes of the same size, and let $W$ be a matrix on $V$ whose support leads from each class $V_i$ to $V_{i+1}$ (indices modulo $r$), such that the blocks $W_i$ are uniform sectors; if $r=1$, the diagonal of $W$ is $0$. Then for large $n$ there is a random Hamilton cycle
$H$, supported on $W$, with $\Prob(xy\in H)=W_{xy}$ for all $x,y$, such that always $\En_{H_i}\le C_0\En_{W_i}$, where $H_i$ is the set of the arcs of $H$ from $V_i$ to $V_{i+1}$. The constant $C_0$ depends only on the exponents, not on $\nloc$.
\item\label{V2} \emph{The density.} In \ref{V1} one can also have $\Prob(H)\le e^{N+o(N)}\prod_{e\in H}W_e$ for each cycle $H$, where $N=\abs V$. This is shown at the end of the proof of Theorem~1.3 in \cite[Section~3]{V}.
\item\label{V3} \emph{Lemma~3.2,} a convexity argument: if for every doubly stochastic $Y$ with the support of $W$ and $\abs{Y-W}\le\delta W$ there is a law $\pi_Y$ on the Hamilton cycles of $W$ whose arc probabilities differ from $Y$ by at most $\varepsilon Y$, where $\varepsilon<\delta/(1+\delta)$ and $0<\delta\le\frac12$, then a limit of mixtures of the laws $\pi_Y$ has the arc probabilities $W$.
\item\label{V4} \emph{Section~7 and Lemma~8.1.} For each sector $Y$ there is a certain law on the perfect matchings of its support, which we call the \emph{standard law}. Let $\bar Y$ be another sector with the same exponents, or the same one, and $n^{-C}\le\eta\le1$. To each entry $(u,j)$ of $Y$ let there be attached a number $0\le c_{uj}\le\eta$ and, if
$c_{uj}>0$, a row $\alpha_{uj}$ and a column $\beta_{uj}$ of $\bar Y$, such that in every perfect matching of $Y$ the entries with $c_{uj}>0$ have different rows $\alpha_{uj}$ and different columns $\beta_{uj}$. If for all functions $f$ on the places of $\bar Y$
\[
 \sum_{u,j}Y_{uj}c_{uj}(f_{\alpha_{uj}}-f_{\beta_{uj}})^2\le\eta\,\En_{\bar Y}(f),
\]
then for a matching $M$ with the standard law, except with negligible probability,
\[
 \sum_{(u,j)\in M}c_{uj}(f_{\alpha_{uj}}-f_{\beta_{uj}})^2\le20\,\eta\,\En_{\bar Y}(f)\qquad\text{for all }f .
\]
\item\label{V5} \emph{Lemma~6.2,} a concentration inequality for sums of random quadratic forms, quoted in the proof of Lemma~\ref{lem:slowforms}.
\end{enumerate}

The formalization described in \cite[Section~17]{V} concerns the main theorem and some of its consequences; \ref{V2}--\ref{V5} and the lemmas of \cite[Section~4]{V} quoted above are not stated there as separate formal theorems. The formal proof that belongs to the present paper does not assume them; see Section~\ref{ss:leancode}.

We call a perfect matching $M$ in the support of $Y$, or more generally a graph $M$ of bounded degree between the rows and the columns, \emph{thin} in $Y$ if $\En_M\le C\En_Y$ with a constant $C$ that depends only on the exponents. If we take $\bar Y=Y$, $c_{uj}=\eta=1$, $\alpha_{uj}=u$ and $\beta_{uj}=j$ in \ref{V4}, we see that every sector contains a perfect matching with $\En_M\le20\En_Y$.

\subsection{Thin random Hamilton cycles}
In the regime of high degree, $1/d$ may be smaller than every power of $1/n$, so that \ref{S3} fails. We therefore need \ref{V1} without this condition.

\begin{theorem}[Law of a thin Hamilton cycle]\label{thm:law}
For all $0<a_1<1$ and $B_1,D_1\ge1$ there is a constant $\Csh$ with the following property. Let $W$ be a matrix on $V=V_0\sqcup\dots\sqcup V_{r-1}$ as in \ref{V1}, whose blocks $W_i$ are only required to be uniform \emph{weak} sectors with exponents $(a_1,B_1,D_1)$. Then for large $n$ there is a random Hamilton cycle $H$ supported on $W$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Prob(xy\in H)=W_{xy}$ for all $x,y$;
\item $\Prob(H)\le e^{N+o(N)}\prod_{e\in H}W_e$ for each cycle $H$, where $N=\abs V$;
\item $\En_{H_i}\le\Csh\En_{W_i}$ for all $i$, for every possible value of $H$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $M_0=\lceil n^{D_1+2B_1+10}\rceil$. Let $Y$ be any doubly stochastic matrix with the support of $W$ and $\abs{Y-W}\le\frac1nW$. We round each entry $Y_e$ independently to one of the two neighbouring multiples of $1/M_0$, such that the expectation is $Y_e$ (an entry which is already a multiple of $1/M_0$ is not changed). Let $X$ be the result. The variance of $X_e$ is at most $Y_e/M_0$. We claim that, except with probability at most $e^{-n}$, for every block
\begin{equation}\label{eq:rounding}
 \abs{\deg_X(x)-1}\le n^{-B_1-3}\ \text{for all places }x,\qquad\norm{X-Y}\le n^{-B_1-3}.
\end{equation}
For the degrees this follows from Bernstein's inequality, and for the norm from its matrix version \cite[Theorem~1.4]{Tro12}, applied to the symmetric matrices that have $X-Y$ and its transpose as off-diagonal blocks. The summands are bounded by $1/M_0$, the sum of the expected squares is a diagonal matrix with entries at most $1/M_0$, and so
the exponent is at least $c\,n^{-2B_1-6}M_0\ge c\,n^{D_1+4}$, which is much larger than $n$ and the logarithm of the dimension. Let $\Good$ be the event \eqref{eq:rounding}. If we fix the value of a single $X_e$ to one of its two possible values, this has an effect of at most $1/M_0$, so the same estimate shows $\Prob(\Good^c\mid X_e)\le e^{-n}$. Hence
\begin{equation}\label{eq:roundmean}
 \E[X_e\1_{\Good^c}]\le e^{-n}Y_e .
\end{equation}

Suppose that $\Good$ holds. For large $n$ the gap of the blocks of $Y$ is at least $\frac12n^{-B_1}$, and $\En_X(f)$ differs from $\En_Y(f)$ by at most $2n^{-B_1-3}\norm f_2^2$ for centred $f$; so $\En_X=(1+O(n^{-3}))\En_Y$. Let $U$ be a set of places of a block and $s$ the smaller one of the numbers of places in $U$ and in its complement. Then $\En_X(\1_U)\ge\frac18sn^{-B_1}$, while the sum of
$\sigma_x(1-\deg_X(x))$ over $U$ has absolute value at most $sn^{-B_1-3}$, because the sum over all places is $0$. By Lemma~\ref{lem:cutflow} there is a doubly stochastic matrix $Z=(1+O(n^{-3}))X$ with the support of $X$; we choose it as a function of $X$. Its positive entries are at least $\frac1{2M_0}$. Its norm on small submatrices is at most $(1+o(1))(2n^{-a_1}+n^{-B_1-3})\le n^{-a_1/2}$. So its blocks
are uniform sectors, with exponents that depend only on $a_1,B_1,D_1$. If $r=1$ the diagonal is still $0$.

Now draw $X$ conditionally on $\Good$, and then a Hamilton cycle $H$ according to the law of \ref{V1} and \ref{V2} for $Z$. Let $\pi_Y$ be the law of $H$. By \eqref{eq:roundmean}, $\E[X_e\mid\Good]=(1+O(e^{-n}))Y_e$, so $\pi_Y(e\in H)=\E[Z_e\mid\Good]=(1+O(n^{-3}))Y_e$. As the $X_e$ are independent,
\begin{align*}
 \pi_Y(H)&\le e^{N+o(N)}\,\E\Bigl[\prod_{e\in H}Z_e\Bigm|\Good\Bigr]\le e^{N+o(N)}\,\Prob(\Good)^{-1}\,\E\prod_{e\in H}X_e\\
 &=e^{N+o(N)}\prod_{e\in H}Y_e\le e^{N+o(N)}\prod_{e\in H}W_e .
\end{align*}
Finally $\En_{H_i}\le C_0\En_{Z_i}\le2C_0\En_{W_i}$, where $C_0$ is the constant of \ref{V1} for the exponents of $Z$. By \ref{V3} with $\delta=1/n$ and $\varepsilon=O(n^{-3})$, a limit of mixtures of the laws $\pi_Y$ has the arc probabilities $W$. The bounds (ii) and (iii) hold for all $\pi_Y$, hence for mixtures and limits.
\end{proof}

\subsection{Peeling}
Let $e\in\{1,2\}$. Suppose that $A$ is a $0$-$1$ matrix with all degrees equal to $u$, and that we subtract from it a $0$-$1$ matrix $F\le A$ with all degrees equal to $e$. The following lemma says that the normalised matrix remains a sector for a long time, if the matrices $F$ are thin.

\begin{lemma}[Peeling]\label{lem:peeling}
Let $0<a_1<1$, $B_1,D_1\ge1$ and $C\ge1$, and let $0<\delta<\min(\frac{a_1}3,\frac1{2C})$. For large $n$ the following holds. Let $A^{(0)}$ be a $0$-$1$ matrix with all degrees equal to $u_0\ge n^{a_1}$ such that $A^{(0)}/u_0$ is a weak sector with exponents $(a_1,B_1,D_1)$. Let
$A^{(i+1)}=A^{(i)}-F^{(i)}$, where $F^{(i)}\le A^{(i)}$ is a $0$-$1$ matrix with all degrees equal to $e$ and
\begin{equation}\label{eq:thinstep}
 \En_{F^{(i)}}\le eC\,\En_{Y_i},\qquad Y_i=A^{(i)}/u_i,\quad u_i=u_0-ie .
\end{equation}
Then, as long as $u_i\ge u_0n^{-\delta}$, the matrix $Y_i$ is a weak sector with exponents $(\frac{a_1}2,B_1+2,D_1)$, with a function $\nloc$ that depends only on the one of $A^{(0)}/u_0$. If $u_0\le n^{D_1}$, then $Y_i$ is a sector with these exponents.
\end{lemma}
\begin{proof}
From $u_{i+1}Y_{i+1}=u_iY_i-F^{(i)}$ and \eqref{eq:thinstep} we obtain
\[
 \En_{Y_{i+1}}\ge\frac{u_i-eC}{u_{i+1}}\En_{Y_i}=\Bigl(1-\frac{e(C-1)}{u_{i+1}}\Bigr)\En_{Y_i}.
\]
All $u_i$ that occur are larger than $n^{a_1-\delta}$, hence large. Since $\sum_{i'\le i}e/u_{i'}\le\log(u_0/u_i)+e/u_i$, the product of these factors is at least $\frac12(u_i/u_0)^{C-1}\ge\frac12n^{-\delta(C-1)}\ge\frac12n^{-1/2}$. So the gap of $Y_i$ is at least $n^{-B_1-1}$. Moreover $Y_i\le(u_0/u_i)Y_0\le n^{\delta}Y_0$
entrywise, so the norm of small submatrices is at most $n^{\delta-a_1}\le n^{-2a_1/3}\le n^{-a_1/2}$. The entries of $Y_i$ are at least $1/u_0$.
\end{proof}

The point is that $C$ can be chosen \emph{before} $\delta$. Let $\Csh$ be the constant of Theorem~\ref{thm:law} for the exponents $(\frac{a_1}2,B_1+2,D_1+1)$. Then, as long as the peeling with $C=\Csh$ goes on, Theorem~\ref{thm:law} applies to $Y_i$ and provides thin matrices $F^{(i)}$ for the next step. There are two versions.

\begin{corollary}[Closing many cycles]\label{cor:closingmany}
For all $0<a_1<1$ and $B_1,D_1\ge1$ there is $\delta>0$ such that the following holds for large $n$. Let $A_0,\dots,A_{r-1}$, $r\le n$, be $0$-$1$ matrices of the same size, with disjoint sets of places and all degrees equal to $u_0$, where $n^{a_1}\le u_0\le n^{D_1}$, such that the $A_i/u_0$ are uniform sectors with exponents $(a_1,B_1,D_1)$. Let $u\ge u_0n^{-\delta}$ be an integer. We
remove, one after another, $u_0-u$ perfect matchings $F$ from the support of $A=A_0\oplus\dots\oplus A_{r-1}$. Before each step an adversary, who knows the previous steps, chooses a bijection $\psi$ from the columns to the rows of $A$ that induces a cyclic permutation of the $r$ blocks, such that, if $r=1$, no entry $(x,y)$ of the current matrix has $\psi(y)=x$. Then we can choose each matching $F$ such that
the permutation $x\mapsto\psi(F(x))$ of the rows has a single cycle.
\end{corollary}
\begin{proof}
Rename the columns of the current normalised matrix by $\psi$. This changes neither the gaps nor the norms, and gives a matrix as in Theorem~\ref{thm:law} with $r$ classes. Take for $F$ one of the cycles provided by this theorem. By (iii) it satisfies \eqref{eq:thinstep} with $e=1$ and $C=\Csh$ in each block. Now apply Lemma~\ref{lem:peeling} in each block.
\end{proof}

\begin{corollary}[Removing Hamilton cycles from a graph]\label{cor:peelgraph}
Let $G'$ be a $u_0$-regular graph, in the case of one or two parts, whose normalised block is a weak sector with exponents $(a_1,B_1,D_1)$, where $u_0\ge n^{a_1}$. Remove Hamilton cycles one after another, each chosen, with an orientation, in the support of the law of Theorem~\ref{thm:law} for the current graph. The normalised blocks remain weak sectors with exponents $(\frac{a_1}2,B_1+2,D_1)$ as long as the degree is at least $u_0n^{-\delta}$, where $\delta>0$ depends only on the
exponents $a_1,B_1,D_1$.
\end{corollary}
\begin{proof}
In the case of one part let $H$ be an oriented Hamilton cycle, chosen for the symmetric matrix $Y$ with $r=1$. The block of the removed edges is $F=H+H^\top$, and $\En_{H^\top}(f)=\En_H(f')\le\Csh\En_Y(f')=\Csh\En_Y(f)$, where $f'$ is obtained from $f$ by exchanging the values on the row and the column of each vertex. In the case of two parts we apply Theorem~\ref{thm:law}
with $r=2$ and the two blocks $Y,Y^\top$; if $H_0,H_1$ are the two sets of arcs, then $F=H_0+H_1^\top$, and again $\En_F\le2\Csh\En_Y$. In both cases \eqref{eq:thinstep} holds with $e=2$.
\end{proof}

\subsection{Closing a family of paths}
The following situation occurs in the absorption. Suppose that a set of vertices is covered by disjoint oriented paths, and that a sector $Z$ is given whose rows are the last vertices and whose columns are the first vertices of the paths. We want to choose a perfect matching in $Z$ which joins all paths to one cycle. If we contract the paths, this
is a Hamilton cycle problem with one class, and \ref{V1} solves it, provided that no path can be closed by itself. The arcs that would do this must be deleted from $Z$. If the paths are sufficiently random, these arcs have little weight.

\begin{lemma}[Closing]\label{lem:closing}
Let $Z$ be a sector, and let a family of disjoint paths be given which cover a set of vertices, such that the last vertices of the paths are the rows and the first vertices the columns of $Z$. The paths depend on polynomially many independent random matchings, each with the standard law of a sector; all these sectors and $Z$ are uniform. Suppose
that all their entries are at most $\eta$, where $\eta\ge n^{-C}$ for a fixed $C$. Suppose that the paths are divided into $l$ types, where $l$ is polynomial and $l\eta=o(1)$, such that each type satisfies one of the following conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For no path of this type is the entry (last vertex, first vertex) in the support of $Z$.
\item There is one of the random matchings, $M$, belonging to a sector $Y$, such that after fixing all the \emph{other} matchings the following holds: there are a set $E_0$ of entries of $Y$ and injective maps $\alpha$, from the columns of $Y$ that occur in $E_0$ to the rows of $Z$, and $\beta$, from the rows of $Y$ that occur in $E_0$ to the columns of $Z$, such that the pairs (last vertex, first vertex) of the paths of this type are the pairs
$(\alpha(j),\beta(u))$ with $(u,j)\in M\cap E_0$.
\end{enumerate}
Then for large $n$ there is an outcome of the matchings, each of them thin in its sector, and a perfect matching in the support of $Z$ that joins all paths to a single cycle.
\end{lemma}
The same matching $M$ may be used in (b) for several types.
\begin{proof}
Consider a type as in (b), and fix all matchings except $M$. As the matchings are independent, $M$ still has the standard law of $Y$. For $(u,j)\in E_0$ with $Z_{\alpha(j),\beta(u)}>0$ put $c_{uj}=Z_{\alpha(j),\beta(u)}\le\eta$, and $c_{uj}=0$ otherwise. Different entries $(u,j)$ give different entries of $Z$, and $Y_{uj}\le\eta$, so
\[
 \sum_{u,j}Y_{uj}c_{uj}(f_{\alpha(j)}-f_{\beta(u)})^2\le\eta\,\En_Z(f).
\]
By \ref{V4}, except with negligible probability, the entries of $Z$ that would close a path of this type have an energy, with their weights in $Z$, of at most $20\eta\En_Z$. There are polynomially many types and matchings. So there is an outcome in which all matchings are thin and the entries of $Z$ that would close some path have total energy at most
$20l\eta\En_Z=o(1)\En_Z$. We delete them and restore the degrees by Corollary~\ref{cor:deletion}. The result is a sector $Z'=(1+o(1))Z$ on the remaining support. Now we name each column $y$ of $Z'$ by the last vertex of the path that begins in $y$. The diagonal is $0$, and \ref{V1} with $r=1$ gives a cycle through all paths.
\end{proof}

\section{Random choices and local repairs}\label{sec:resampling}

\subsection{Resampling}\label{ss:resampling}
Consider finitely many independent random variables $X_v$, $v\in\mathcal V$, with finitely many values. A \emph{test} $\mathsf t$ is an event that depends on the variables in a nonempty set $S_{\mathsf t}\subset\mathcal V$; the test \emph{reads} these variables, and it \emph{fails} if a certain condition is violated. Suppose that a set of tests is given, that each test reads at
most $s$ variables, and let $p_{\mathsf t}$ be the probability that $\mathsf t$ fails. The number
\[
 \Gamma=\max_{v\in\mathcal V}\ \sum_{\mathsf t:\,v\in S_{\mathsf t}}p_{\mathsf t}
\]
is the \emph{risk per variable}. The \emph{resampling procedure} is as follows. Draw all variables. As long as some test fails, choose a failing test by a fixed rule and draw all variables that it reads again, independently of everything else. We denote by $\Pin,\Ein$ the probability and the expectation for the initial draw, that is, for the independent variables,
and by $\Prob$ the probability in the procedure. The outcome of the procedure is called the \emph{final} outcome. It satisfies all tests. Let $I_v=1$ if the variable $X_v$ has been drawn again at least once, and $I_v=0$ otherwise.

The following lemma goes back to Moser and Tardos \cite{MT10} and to Haeupler, Saha and Srinivasan \cite{HSS11}; for us it is important that the event $E$ in (ii) may depend on a very large number of variables. Compare \cite[Section~5]{V}.

\begin{lemma}[Resampling]\label{lem:resampling}
Suppose that $32\,s\,\Gamma\le1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The procedure stops almost surely.
\item If an event $E$ depends on $m$ variables, then its probability for the final outcome is at most $\Pin(E)\exp(2m\Gamma)$.
\item If $0\le\omega_v\le1/(2s)$ for all $v$, then $\E\prod_v(1+\omega_vI_v)\le\exp\bigl(4\Gamma\sum_v\omega_v\bigr)$. In particular $\Prob(I_v=1)\le4\Gamma$.
\item If $c_v\ge0$, $\sum_vc_v\le1$, $0<c_*=\max_vc_v$ and $\delta\ge16\Gamma$, then $\Prob\bigl(\sum_vc_vI_v\ge\delta\bigr)\le\exp\bigl(-\delta/(8sc_*)\bigr)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For each variable prepare an infinite sequence of independent values. The first value is the initial one, and each time the variable is drawn again we go to the next value of its sequence. An \emph{action} is a step of the procedure, in which a failing test $\mathsf t$ is chosen and the variables in $S_{\mathsf t}$ are drawn again.

\step{Witness forests} Consider an initial segment of the procedure, and select some of its actions. Read the actions backwards in time. An action is \emph{kept} if it is selected or if its set of variables meets the set of an action which has already been kept. In the second case it becomes a child of one of the kept actions that it meets, namely of one with maximal depth (with a fixed rule for ties); otherwise it becomes a root. So
two kept actions whose sets meet have different depths, and the older one is deeper. The sets of the roots are disjoint. We obtain a forest whose nodes are labelled by tests.

The forest determines which values were read. Let $\mathsf t$ be a node and $v\in S_{\mathsf t}$. All actions before $\mathsf t$ that contain $v$ have been kept, and they are exactly the nodes containing $v$ which are deeper than $\mathsf t$. So at the time of the action $\mathsf t$ the variable $v$ had the value whose index is the number of these nodes. In this way different nodes
refer to different elements of the sequences. It follows that the probability that a given labelled forest occurs is at most $\prod p_{\mathsf t}$, the product over its nodes. Suppose moreover that for each variable of a set $S$ that has been drawn again, the last action containing it is selected. Then the final values of the variables in $S$ are also determined by the forest and the sequences, and are different from the
elements read by the nodes. So the probability that a given forest occurs \emph{and} that the final values on $S$ satisfy an event $E$ is at most $\Pin(E)\prod p_{\mathsf t}$.

\step{Counting forests} There are at most $4^{u-1}$ plane trees with $u$ nodes. Suppose that the sum of $p_{\mathsf t}$ over the possible labels of a root is at most $x$. For a child, the label is a test which meets the set of the parent, so the sum over its labels is at most $s\Gamma$. Hence the sum of $\prod p_{\mathsf t}$ over all labelled trees is at most $x\sum_{u\ge1}(4s\Gamma)^{u-1}\le2x$.

(i) Select a single action. This gives a tree, and different times give different trees: if the same test occurs twice, then in the tree of the later occurrence all the earlier ones are nodes. By the count with $x=\abs{\mathcal V}\Gamma$ the expected number of actions is at most $2\abs{\mathcal V}\Gamma$.

(ii) Let $S$ be the set of the $m$ variables, and select the last action containing $v$ for each $v\in S$ that is drawn again. Every root meets $S$, so $x=m\Gamma$. The labels of the roots of a forest are different, since their sets are disjoint; so a forest with $t$ trees corresponds to $t!$ sequences of trees. The probability in question is at most $\Pin(E)\sum_t(2m\Gamma)^t/t!$.

(iii) Expand the product over the sets $S'$ of variables with $I_v=1$ for all $v\in S'$. For each such set select the last actions containing its elements, and mark each selected action with the corresponding elements of $S'$. Every root has at least one mark. If we sum over all forests with all possible marks, a node with the test $\mathsf t$ gets the additional factor $\prod_{v\in S_{\mathsf t}}(1+\omega_v)\le e^{1/2}$, and a root the
factor $\prod_{v\in S_{\mathsf t}}(1+\omega_v)-1\le e^{1/2}\sum_{v\in S_{\mathsf t}}\omega_v$. So the sum over the trees is at most $e^{1/2}\Gamma\sum_v\omega_v\sum_{u\ge1}(4e^{1/2}s\Gamma)^{u-1}\le4\Gamma\sum_v\omega_v$, and we divide by $t!$ as before. For a single variable let its $\omega_v$ tend to $0$.

(iv) Take $\omega_v=c_v/(2sc_*)$. As $\log(1+\omega)\ge\omega/2$ for $0\le\omega\le1$, Markov's inequality gives the bound $\exp\bigl(\frac{4\Gamma}{2sc_*}-\frac{\delta}{4sc_*}\bigr)$.
\end{proof}

\emph{Convention.} We shall always be in the following situation: the number $s$ is polynomial, and the risk per variable satisfies $\Gamma\le\exp(-n^{\rho_1})$ for some fixed $\rho_1>0$. The number of tests that read a given variable may be larger than polynomial. A set of tests with this property can be enlarged by another one. If each variable is read by polynomially many tests and each of them fails with probability at most $\exp(-n^{\rho_1})$, then this condition holds
with a smaller $\rho_1$. We say that indicators or forms have \emph{polynomial dependencies} if each of them depends on polynomially many variables, and each variable influences polynomially many of them.

\emph{Order of the arguments.} In each application we first fix the list of the tests. The final outcome satisfies them with certainty. Then we show that the final outcome has, except with negligible probability, some further properties, which concern many variables at once. As there are only polynomially many such statements, there is an outcome that has all properties simultaneously, for one and the same procedure.

\subsection{Quadratic forms on slow functions}

\begin{lemma}[Slow forms after the repairs]\label{lem:slowforms}
Let $Y$ be a sector with exponents $(a_1,B_1,D_1)$, let $n^{-a_1/8}\le\theta\le1$, and let $U_\theta^\circ$ be the space of the centred functions in $U_\theta$. Let $X_i$ be random quadratic forms on this space, with polynomial dependencies, such that always $0\le X_i(g)\le n^{C}\sum_{x\in \Omega_i}g_x^2$, where the $\Omega_i$ are fixed sets of places of polynomial size, and every place lies in polynomially many $\Omega_i$.
Then for every $A>0$, in the situation of Section~\ref{ss:resampling}, the final outcome satisfies
\[
 \Bigl\lvert\sum_iX_i(g)-\sum_i\Ein X_i(g)\Bigr\rvert\le n^{-A}\En_Y(g)\qquad\text{for all }g\in U_\theta^\circ,
\]
except with negligible probability.
\end{lemma}
\begin{proof}
We use the norm $\En_Y(g)^{1/2}$ on $U_\theta^\circ$. The forms $A_i(g)=n^{C}\sum_{\Omega_i}g_x^2$ have negligible norms by Lemma~\ref{lem:slow}, and the norm of their sum is polynomial, because $\norm g_2^2\le n^{B_1}\En_Y(g)$. The dimension of the space is at most $\exp(n^{D_1})$. So \cite[Lemma~6.2]{V}, which is \ref{V5}, gives the claim for the initial draw, with a failure probability at most
$\exp(-n^A)$.

Now compare the final with the initial outcome. Let $\Omega$ be the union of the sets $\Omega_i$ for those $i$ for which $X_i$ depends on a variable that has been drawn again. The sum of the forms $X_i$ changes by at most $n^{C'}\sum_{x\in \Omega}g_x^2$ with a fixed $C'$. For a row $x$ of $P^j$ we have $(P^j\1_\Omega)_x\le\sum_vc_vI_v$, where $c_v$ is the sum of $(P^j)_{xy}$ over all $i$ with $X_i$ depending on $X_v$ and all
$y\in \Omega_i$. We have $\sum_vc_v\le n^{C''}$ with $C''$ independent of $j$, and $\max_vc_v\le C_jn^{C''-a_1j}$ by \eqref{eq:shortproduct}. Lemma~\ref{lem:resampling}(iv), applied to the numbers $c_v/n^{C''}$, shows that for large $j$ the sum is at most $n^{-a_1j/2}$ except with probability at most $\exp(-n^{D_1+2})$. We take the union over all rows $x$. Then Lemma~\ref{lem:slow} gives
\[
 \sum_{x\in \Omega}g_x^2\le\theta^{-2j}n^{-a_1j/2}n^{B_1}\En_Y(g)\le n^{B_1-a_1j/4}\En_Y(g),
\]
and this is as small as we want if $j$ is large.
\end{proof}

\subsection{Global counts}\label{ss:counts}
Let $S=\sum_i\eta_i$ be a sum of at most $Nn^C$ indicators with polynomial dependencies. The variance for the initial draw is at most $Nn^{C'}$, since every $\eta_i$ is correlated with polynomially many others. By Lemma~\ref{lem:resampling}(iii) the expected number of indices $i$ for which $\eta_i$ depends on a redrawn variable is negligible compared to $N$. As $N$ is larger than every power of $n$, we conclude that for each fixed $A$ the final outcome satisfies
\begin{equation}\label{eq:counts}
 \abs{S-\Ein S}\le Nn^{-A}
\end{equation}
except with negligible probability.

\subsection{Moments}
The next lemma is used to prove that certain tests have a small failure probability. Therefore it concerns only the \emph{initial} draw, with independent variables. It is a version of known moment inequalities for functions of independent variables, and we give a proof.

\begin{lemma}[Sums of dependent indicators]\label{lem:moments}
Let $X=(X_v)$ be independent variables, and let $X^{(v)}$ arise from $X$ if $X_v$ is replaced by an independent copy. Let $\xi_x$, $x\in\mathcal X$, be polynomially many indicators with polynomial dependencies. Let $\lambda,\rho_1>0$, and let $\Good$ be an event with $\Prob(\Good^c)\le\exp(-n^{\rho_1})$ such that for each $X\in\Good$
\begin{enumerate}[label=\textup{(\roman*)}]
\item for each $v$ and each value of the copy, at most $n^\lambda$ of the indicators change if $X$ is replaced by $X^{(v)}$;
\item for each $x\in\mathcal X$ we have $\sum_v\Prob\bigl(\xi_x(X)\ne\xi_x(X^{(v)})\mid X\bigr)\le n^\lambda$.
\end{enumerate}
Then for real numbers $c_x$ and $F=\sum_xc_x\xi_x$, and for each power of two $\nu$ with $2\le\nu\le n^{\rho_1/2}$,
\[
 \bigl(\E\abs{F-\E F}^\nu\bigr)^{1/\nu}\le C\,\nu\,n^\lambda\Bigl(\sum_xc_x^2\Bigr)^{1/2},
\]
with an absolute constant $C$, if $n$ is large.
\end{lemma}
\begin{proof}
Write $\norm\cdot_\nu$ for the $L^\nu$ norm, $Z=F-\E F$ and $\mathcal W=\sum_v\E[(F(X)-F(X^{(v)}))^2\mid X]$. For any function $h$ of the variables, $\Var h\le\frac12\sum_v\E(h(X)-h(X^{(v)}))^2$ (Efron and Stein). We apply this to $h=\abs Z^{\nu/2}$ and use $\bigl\lvert\abs s^{\nu/2}-\abs t^{\nu/2}\bigr\rvert^2\le(\nu/2)^2(s-t)^2(\abs s^{\nu-2}+\abs t^{\nu-2})$. By the symmetry between $X$ and $X^{(v)}$ and H\"older's inequality
\[
 \norm Z_\nu^\nu-\norm Z_{\nu/2}^\nu\le\tfrac{\nu^2}4\,\E\bigl[\mathcal W\abs Z^{\nu-2}\bigr]\le\tfrac{\nu^2}4\,\norm{\sqrt{\mathcal W}}_\nu^2\,\norm Z_\nu^{\nu-2}.
\]
We divide by $\norm Z_\nu^{\nu-2}$ and obtain $\norm Z_\nu^2\le\norm Z_{\nu/2}^2+\frac{\nu^2}4\norm{\sqrt{\mathcal W}}_\nu^2$. By iteration down to $\norm Z_2^2\le\frac12\E\mathcal W$ it follows that $\norm Z_\nu\le\nu\,\norm{\sqrt{\mathcal W}}_\nu$.

On $\Good$, the Cauchy--Schwarz inequality and (i) give $(F(X)-F(X^{(v)}))^2\le n^\lambda\sum c_x^2$, where the sum is over the $x$ for which $\xi_x$ changes. With (ii) we get $\mathcal W\le n^{2\lambda}\sum_xc_x^2$. In general $\mathcal W\le n^{C'}\sum_xc_x^2$ for a fixed $C'$. Hence $\norm{\sqrt{\mathcal W}}_\nu\le(n^\lambda+e^{-n^{\rho_1}/\nu}n^{C'/2})(\sum c_x^2)^{1/2}$, and $n^{\rho_1}/\nu\ge n^{\rho_1/2}$.
\end{proof}

Both hypotheses are required on the same event $\Good$, and the estimate is unconditional: we do not condition on $\Good$.

\section{Choosing few edges without a loss in \texorpdfstring{$\log N$}{log N}}\label{sec:sparsification}

The theorem in this section selects random subgraphs of a sector whose degree $g$ may be much smaller than $\log N$, and so that the gap is preserved up to a constant factor. It can be applied again inside the selected subgraphs. An approximation $\norm{R-Y}\le g^{-c}$ in the operator norm would not be sufficient, because the gap may be much smaller than $g^{-c}$; the estimate \eqref{eq:thin2} is
relative.

\begin{theorem}[Simultaneous sparsification]\label{thm:sparsification}
Let polynomially many uniform sectors with exponents $(a_1,B_1,D_1)$ be given, and for each sector $Y$ a real number $g=g_Y$ with $n^\gamma\le g\le n^{C}$, where $\gamma,C>0$ are fixed. The set of all positive entries of all these matrices is partitioned into \emph{exclusion classes}. Each class contains at most one entry of each sector, and
\begin{equation}\label{eq:exclusion}
 \sum_{(Y,x,y)\in\text{class}}g_Y\,Y_{xy}\le1 .
\end{equation}
Then for large $n$ one can choose at most one entry of each class such that for each sector $Y$ the following holds. Let $A$ be the $0$-$1$ matrix of the chosen entries of $Y$, and $R=A/g$. Then
\begin{align}
 &\abs{\deg_R(x)-1}\le g^{-1/4}\ \text{ for all places }x,\qquad\norm{R-Y}=O(g^{-1/8}),\label{eq:thin1}\\
 &\En_R=(1+O(g^{-1/8}))\,\En_Y,\label{eq:thin2}\\
 &\Bigl\lvert\sum_{x\in U}\sigma_x(1-\deg_R(x))\Bigr\rvert\le O(g^{-1/4})\,\En_Y(\1_U)\ \text{ for every set $U$ of places.}\label{eq:thin3}
\end{align}
In particular there is a sector $Y'=(1+O(g^{-1/4}))R$ on the chosen entries. Its gap is at least half of the gap of $Y$, and its dispersion exponent is $\min(\frac{a_1}2,\frac\gamma{16})$.
\end{theorem}
\begin{proof}
For each class we choose one of its entries, the entry $(Y,x,y)$ with probability $g_YY_{xy}$, or no entry with the remaining probability. The choices for different classes are independent; they are our variables. Entries of the same sector lie in different classes and are therefore independent. We fix a sector $Y$ and put $\tau=g^{-1/4}$.

\step{Tests for the degrees} The first test at a place $x$ is $\abs{\deg_R(x)-1}\le\tau$. Here $\deg_R(x)-1$ is a sum of independent centred variables that are bounded by $1/g$, with total variance at most $1/g$. By Bernstein's inequality the test fails with probability at most $2\exp(-cg^{1/2})$.

The second kind of test concerns $\beta_x=\sigma_x(1-\deg_R(x))$. Fix $A_0$ such that $n^{B_1+D_1-A_0}\le\tau$ for all the sectors. For a certain large $j$ we require $\abs{(P^j\beta)_x}\le n^{-A_0}$ for all $x$. For fixed $x$ let $f$ be the row $x$ of $P^j$. Then $\sum_yf_y\beta_y$ is centred, and changing the choice in one class changes it by at most $(f_y+f_{y'})/g$, where $yy'$ is the entry of $Y$ in this class. The sum of these bounds is polynomial, with an exponent
that does not depend on $j$, and by \eqref{eq:shortproduct} their maximum is $O_j(n^{-a_1j})$. By the bounded differences inequality~\cite{McD89} the test fails with probability at most $\exp(-n^2)$, if $j$ is large enough.

If all these tests are satisfied, \eqref{eq:thin3} follows from Lemma~\ref{lem:flow}, applied to $\beta$ (which is centred, since the number of rows is equal to the number of columns), and Lemma~\ref{lem:cutflow}.

\step{Tests for rectangles} Let $S$ be a set of rows and $S'$ a set of columns such that $S\cup S'$ is connected in the graph of the support of $Y$, and let $m=\abs S+\abs{S'}$. The test is
\begin{equation}\label{eq:rect}
 \Bigl\lvert\sum_{x\in S,\,y\in S'}(R-Y)_{xy}\Bigr\rvert\le\tau m .
\end{equation}
This is a sum of independent centred variables that are bounded by $1/g$, with total variance at most $m/g$. So the failure probability is at most $2\exp(-cmg^{1/2})$. The number of connected sets with $m$ places that contain a given place is $\exp(O(m\log n))$: go around a spanning tree.

For $m\le n^{D_1+2}$ we include all these tests in the resampling procedure, together with the tests for the degrees. Each test reads polynomially many variables. As $g^{1/2}\ge n^{\gamma/2}$ is much larger than $\log n$, the risk per variable is at most $\exp(-n^{\rho_1})$ for some $\rho_1>0$, also after summation over the sectors. For $m>n^{D_1+2}$ we do not include the test. It depends on at most $mn^{D_1}$ variables, so by Lemma~\ref{lem:resampling}(ii) the probability that \eqref{eq:rect} is false for the final outcome is at
most $2\exp(-cmg^{1/2}+2mn^{D_1}\Gamma)\le2\exp(-c'mg^{1/2})$. The number of connected sets with $m$ places is at most $\exp(n^{D_1}+O(m\log n))$, and $mg^{1/2}$ is much larger than $n^{D_1}$ and $m\log n$. So the sum of these probabilities over all sets, all $m>n^{D_1+2}$ and all sectors is negligible.

Hence we may assume \eqref{eq:rect} for all connected sets. Then it holds for all $S,S'$, with $m=\abs S+\abs{S'}$: decompose $S\cup S'$ into connected components.

\step{The operator norm} Let $E=R-Y$. The sums of the absolute values in the rows and columns of $E$ are at most $3$. Let $f,f'\ge0$ be vectors of norm at most $1$, on the rows and on the columns, and write them in binary: $f=\sum_{i\ge0}2^{-i}\1_{S_i}$ and $f'=\sum_{i\ge0}2^{-i}\1_{S'_i}$. Then $\sum_i4^{-i}\abs{S_i}\le1$, and similarly for $S'_i$. Let $\nu\ge1$. The terms with $\abs{i-i'}\le\nu$ contribute to $\abs{f^\top Ef'}$ at most
\[
 \sum_{\abs{i-i'}\le\nu}2^{-i-i'}\,\tau\,(\abs{S_i}+\abs{S'_{i'}})\le C\tau2^\nu
\]
by \eqref{eq:rect}. For $i'>i+\nu$ we use that the sum of $\abs{E_{xy}}$ over $S_i\times S'_{i'}$ is at most $3\abs{S_i}$; these terms contribute at most $C2^{-\nu}$, and so do the terms with $i>i'+\nu$. We choose $2^\nu\asymp\tau^{-1/2}$. Splitting general vectors into their positive and negative parts we obtain $\norm E=O(\tau^{1/2})$. This is \eqref{eq:thin1}.

\step{Relative comparison of the energies} We decompose a function on the places as $g_0+v$ with $g_0\in U_{1/2}$ and $v$ orthogonal to $U_{1/2}$. We may assume that $g_0$ is centred. As $P$ is symmetric, $\En_Y(g_0+v)=\En_Y(g_0)+\En_Y(v)$. Let $E_{xy}$ also denote the entry for the two places $x,y$ in either order, and
\[
 H_x(g_0)=\sum_yE_{xy}\bigl(g_0(x)-g_0(y)\bigr)\qquad\text{for all places }x.
\]
Then $\Ein\En_R(g_0)=\En_Y(g_0)$. For fixed $x$ the variables $E_{xy}$ are independent and centred with variance at most $Y_{xy}/g$, so $\Ein\sum_xH_x(g_0)^2\le2g^{-1}\En_Y(g_0)$. The forms $R_{xy}(g_0(x)-g_0(y))^2$ and $H_x(g_0)^2$ are bounded by a polynomial factor times the sum of the squares of $g_0$ over a ball of radius $1$. By Lemma~\ref{lem:slowforms} the final outcome satisfies
\[
 \abs{\En_R(g_0)-\En_Y(g_0)}\le g^{-1}\En_Y(g_0),\qquad\sum_xH_x(g_0)^2\le3g^{-1}\En_Y(g_0)
\]
for all $g_0$, except with negligible probability. By \eqref{eq:fast} we have $\norm v_2^2\le2\En_Y(v)$, and \eqref{eq:thin1} gives $\abs{\En_R(v)-\En_Y(v)}=O(g^{-1/8})\norm v_2^2=O(g^{-1/8})\En_Y(v)$. The mixed term is
\[
 \sum_{x,y}E_{xy}(g_0(x)-g_0(y))(v_x-v_y)=\sum_xv_xH_x(g_0),
\]
where the second sum is over all places. Its absolute value is at most $\norm v_2(3g^{-1}\En_Y(g_0))^{1/2}=O(g^{-1/2})(\En_Y(v)\En_Y(g_0))^{1/2}$. This proves \eqref{eq:thin2}.

\step{The sector} By \eqref{eq:thin3} and \eqref{eq:thin2} the condition \eqref{eq:cut} holds for the matrix $R$, the function $\beta$ and some $t=O(g^{-1/4})$. So Lemma~\ref{lem:cutflow} gives a doubly stochastic matrix $Y'=(1+O(g^{-1/4}))R$. Its gap is controlled by \eqref{eq:thin2}. For sets $S,S'$ of polynomial size $\norm{Y'_{S,S'}}\le(1+o(1))\norm{R_{S,S'}}\le(1+o(1))\bigl(n^{-a_1}+O(g^{-1/8})\bigr)$, and $g^{-1/8}\le n^{-\gamma/8}$.
\end{proof}

In Section~\ref{sec:reserve} an exclusion class will consist of all entries that belong to one physical edge. With such classes the theorem cannot be applied directly to a symmetric sector in the case of one part, where the edge $xy$ gives the two entries $(x,y)$ and $(y,x)$ of the same sector. This does not occur below: the rows and the columns of our
sectors are vertices in different stages.

\subsection{Regular subgraphs}

\begin{lemma}[Integral regular subgraph with prescribed edges]\label{lem:integral}
Let $F$ be a matrix with entries in $[0,\frac13]$ whose row and column sums are integers. Let $E$ be a set of positive entries of $F$ with $\En_E\le\eta\En_F$, where $\eta\le\frac14$. Then there is a set of positive entries of $F$ that contains $E$ and has the same degrees as $F$.
\end{lemma}
\begin{proof}
Replace the entries of $F$ in $E$ by $1$. To restore the degrees we need a flow on the entries outside $E$ whose divergence is, up to the sign, $\sigma_x$ times the weight added at $x$. The absolute value of its sum over a set $U$ is at most $\En_E(\1_U)\le\eta\En_F(\1_U)$. The entries outside $E$ have the energy at least $\En_F-\En_E\ge(1-\eta)\En_F$. By Lemma~\ref{lem:cutflow} there is such a flow, which changes these entries at most by the
factor $\frac\eta{1-\eta}\le\frac13$, so they remain in $[0,1]$. Hence there is a matrix with entries in $[0,1]$ with the required degrees and with the value $1$ on $E$. By the integrality of flows with integral capacities, there is also such a matrix with entries in $\{0,1\}$.
\end{proof}

\begin{corollary}[Regular sector]\label{cor:regular}
Let $Y$ be a sector with exponents $(a_1,B_1,D_1)$, and let $h$ be an integer with $h\ge n^\gamma$ and $h\max Y\le n^{-\zeta}$, where $\gamma,\zeta>0$ are fixed. For large $n$ the support of $Y$ contains a set of entries with all degrees equal to $h$ whose matrix, divided by $h$, is a sector with gap at least half of the gap of $Y$ and with dispersion exponent
$\min(\frac{a_1}2,\frac\gamma{32},\frac\zeta8)$.
\end{corollary}
\begin{proof}
Let $\epsilon=n^{-\nu}$ with $\nu=\min(\frac\gamma{16},\frac\zeta4)$, and $g=(1-\epsilon)h$. We apply Theorem~\ref{thm:sparsification} to $Y$ and $g$; every class consists of one entry. We obtain a set $A$ of entries, with $\En_A=(1+o(1))g\En_Y$. We want to add entries outside $A$. Start with the weight $\epsilon hY$ outside $A$. In order that all degrees become $h$, we need a flow on these entries that corrects two errors: the difference between $\deg_A$ and $g$, and the
weight $\epsilon hY$ that is missing on $A$. For a set $U$, their contributions are at most $O(g^{3/4})\En_Y(\1_U)$, by \eqref{eq:thin3}, and
\[
 \epsilon h(\max Y)\En_A(\1_U)\le2\epsilon h\,n^{-\zeta}\En_Y(\1_U).
\]
(Here we used $g\max Y\le n^{-\zeta}$.) The energy of $\epsilon hY$ outside $A$ is at least $(1-o(1))\epsilon h\En_Y$, for the same reason. As $g^{3/4}=o(\epsilon h)$, the required flow changes the weights by a factor $1+o(1)$; they remain in $[0,1]$. By integrality there is a set $A''$ of entries outside $A$ such that $A\cup A''$ has all degrees equal to $h$.

The gap is at least $(1-o(1))$ times the gap of $Y$, because $\En_{A\cup A''}\ge\En_A$. The degrees of $A''$ are at most $2\epsilon h$, so the norm of its matrix divided by $h$ is at most $2n^{-\nu}$. The matrix of $A$ divided by $h$ is controlled as in Theorem~\ref{thm:sparsification}.
\end{proof}

\subsection{Short levels}
One of the levels, or two in the case of two parts, has fewer vertices than the others. The next lemma deals with the edges at such a level.

\begin{lemma}[Boundary of a short level]\label{lem:short}
Let $Y$ be a sector with exponents $(a_1,B_1,D_1)$ and $m$ rows, let $1\le t\le n^{a_1/4}$, let $h\ge2$ be an integer with $h\max Y=o(1)$, and let $E$ be a set of positive entries of $Y$ with $\En_E=o(h)\En_Y$. Remove $t$ columns, and let $S$ be a set of $ht$ rows. For large $n$ there is a set of positive entries of $Y$ in the remaining rectangle which contains all remaining entries of $E$, has degree $h$ at all columns and at the rows outside $S$, and degree $h-1$
at the rows in $S$. The same is true with rows and columns exchanged. If we remove $t$ rows and $t$ columns, there is a set of entries which contains all remaining entries of $E$ and has degree $h$ at all remaining places.
\end{lemma}
\begin{proof}
Partition $S$ into $h$ sets of size $t$. For each of them, remove these rows and the $t$ given columns, and let $Y^{(i)}$, $1\le i\le h$, be the sector from Lemma~\ref{lem:removal}, extended by $0$ to the removed rows. Let $F=\sum_iY^{(i)}$, on the rectangle without the $t$ columns. This matrix has the required degrees, and $(1-o(1))(h-1)Y\le F\le(1+o(1))hY$. In the last case of the lemma we take $h$ times the sector for the remaining square.

Let $E'$ be the set of the remaining entries of $E$. We compare its energy with that of $F$. Let $f$ be a function on the remaining places; we may assume that its sum is $0$. We extend it by $0$ to a centred function $\tilde f$ on all places. The restriction $Y_{\rm rest}$ of $Y$ to the remaining rectangle satisfies $\En_Y(\tilde f)=\En_{Y_{\rm rest}}(f)+\sum_x\eta_xf_x^2$, where $\eta_x$ is the weight lost by $x$. By \eqref{eq:loss} the last sum is
$o(1)\En_Y(\tilde f)$; for this estimate it is not needed that equally many rows and columns are removed. Hence
\[
 \En_{E'}(f)\le\En_E(\tilde f)=o(h)\En_Y(\tilde f)=o(h)\En_{Y_{\rm rest}}(f)=o(1)\En_F(f).
\]
Now apply Lemma~\ref{lem:integral}.
\end{proof}

\section{Restricting a sector to random places}\label{sec:restriction}

The levels of the reserve, and the boxes which organise the paths in Section~\ref{sec:absorption}, are random sets of places. In this section we show that a sector, restricted to such sets, still carries a sector. Compared with \cite[Section~9]{V}, the density of the sets may tend to $0$ like a small power of $1/n$, the indicators of different places may be correlated, their expectations may
deviate from the density, and the sets may be modified afterwards.

\subsection{Statement}
Let $Y$ be a sector with exponents $(a_1,B_1,D_1)$, where $a_1\le\frac14$, and with walk $P$. Let $B_2,D_2>0$ be such that the gap of $Y$ is at least $n^{-B_2}$ and the number of its places is at most $\exp(n^{D_2})$. (One can take $B_2=B_1$ and $D_2=D_1$, but in the regime of high degree it will be important that $B_2,D_2$ can be small.) Let
\[
 n^{-a_1/1000}\le p_*\le p_0\le1 .
\]
Let $\xi_x\in\{0,1\}$, for the places $x$ of $Y$, be functions of independent variables, with polynomial dependencies. The place $x$ is \emph{active} if $\xi_x=1$. We assume the following for the initial draw, where $A,\rho_1>0$ are fixed.
\begin{enumerate}[label=\textup{(M\arabic*)}]
\item\label{M1} There are a flow $F_0$ on $Y$ and a function $r_0$ with
\begin{equation}\label{eq:mean}
 \sigma_x(\Ein\xi_x-p_0)=(\dv F_0)_x+r_0(x),\qquad\abs{F_0}\le n^{-a_1}Y,\qquad\norm{r_0}_\infty\le n^{-A},\qquad A>B_2+D_2+2a_1 .
\end{equation}
\item\label{M2} $\abs{\Ein\xi_x\xi_y-p_0^2}\le n^{-a_1/2}$ for any two places $x\ne y$ that are adjacent in the support of $Y$ or have a common neighbour.
\item\label{M3} $\Pin\bigl(\abs{(P\xi)_x-p_0}>n^{-a_1/4}\bigr)\le\exp(-n^{\rho_1})$ for all places $x$.
\end{enumerate}
In the simplest case $F_0=0$, and \ref{M1} says that $\Ein\xi_x$ is very close to $p_0$.

\begin{theorem}[Restriction]\label{thm:restriction}
There is a radius $j_0$, depending only on $a_1,B_2,D_2$, such that the following holds for large $n$. One can add certain tests to those of Section~\ref{ss:resampling}, with polynomial dependencies and failure probability at most $\exp(-n^{\rho_2})$ for some $\rho_2>0$, such that the final outcome has the following property, except with negligible probability. Change the values $\xi_x$ arbitrarily for the
places $x$ in a set $\Omega$ that has at most $n^{a_1/10}$ places in each ball of radius $j_0$ of $Y$. Let $S$ be the set of the active places after this change, $Y_S$ the restriction of $Y$ to $S$ (with the entries outside $S$ replaced by $0$), and $Z_0=Y_S/p_0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(P\1_S)_x=p_0+O(n^{-a_1/4})$ for all places $x$ of $Y$. The gap of $Z_0$, as a matrix on the active places, is at least $c\,p_0\,n^{-B_2}$, with an absolute constant $c>0$.
\item For all $g\in U_{p_*/4}$ we have $\En_{Y_S}(g)=\bigl(p_0^2+O(n^{-a_1/3})\bigr)\En_Y(g)$.
\item Let $M'$ be a graph between active rows and active columns with maximal degree at most $C$ such that $\En_{M'}(g)\le Cp_0\En_Y(g)$ for all $g\in U_{p_0/4}$. Then $\En_{M'}\le C'\En_{Z_0}$ for all functions, where $C'$ depends only on $C$.
\item If the number of active rows is equal to the number of active columns, there is a sector $Z=\bigl(1+O(n^{-a_1/10})\bigr)Z_0$ on the active places, with dispersion exponent $\frac{a_1}2$.
\end{enumerate}
These properties hold simultaneously for polynomially many sectors and families of indicators, with uniform parameters, that are functions of the same variables.
\end{theorem}

\subsection{Proof: tests}
Let $A_0=B_2+D_2+1$, and let $j_0$ be the smallest integer with $\frac12a_1j_0>A_0+B_2+5$. We fix a larger integer $j\ge j_0$ below; it may depend on the exponents in the polynomial dependencies, while $j_0$ does not. The tests are $\abs{(P\xi)_x-p_0}\le n^{-a_1/4}$ for all $x$, and
\begin{equation}\label{eq:masktest}
 \abs{(P^j(\beta-\Ein\beta))_x}\le n^{-A_0}\ \text{ for all }x,\qquad\text{where}\quad\beta_x=\sigma_x\xi_x\Bigl(1-\frac{(P\xi)_x}{p_0}\Bigr).
\end{equation}
Note that $\beta_x=0$ if $x$ is not active and that, for an active place, $(P\xi)_x/p_0$ is its degree in $Z_0$ before the change on $\Omega$.

We estimate the failure probability of \eqref{eq:masktest}. Let $f$ be the row $x$ of $P^j$, and consider a variable that influences the indicators of the places in the set $\Omega'$. Changing it changes $\beta_y$ by at most $\frac3{p_0}(\1_{\Omega'}+P\1_{\Omega'})_y$, hence it changes $\sum_yf_y\beta_y$ by at most $\frac3{p_0}\sum_{y\in \Omega'}(f_y+(fP)_y)$. The sum of these bounds over all variables is polynomial, with
an exponent independent of $j$, and their maximum is $O_j(n^{C-a_1j})$ with $C$ independent of $j$. By the bounded differences inequality the failure probability is at most $\exp(-n^2)$ if $j$ is large enough.

\step{The change on $\Omega$} For the sets $\Omega$ in the theorem
\begin{equation}\label{eq:spread}
 \norm{P\1_\Omega}_\infty\le n^{-9a_1/10},\qquad\norm{P^i\1_\Omega}_\infty\le C_{j_0}n^{a_1/10-a_1j_0}\quad(i\ge j_0),
\end{equation}
by \eqref{eq:shortproduct}, since a row of $P^{j_0}$ is supported in a ball of radius $j_0$; for $i>j_0$ use that $P$ does not increase the uniform norm. Let $\xi'$ and $\beta'$ be the values after the change. The first bound gives the first assertion of (i). As $\abs{\beta'-\beta}\le\frac3{p_0}(\1_\Omega+P\1_\Omega)$, the second bound and the choice of $j_0$ give
\begin{equation}\label{eq:masktest2}
 \norm{P^j(\beta'-\Ein\beta)}_\infty\le2n^{-A_0}.
\end{equation}

\subsection{Proof: slow functions}
Let $\theta=p_*/4\ge n^{-a_1/8}$. For $g\in U_\theta$ and a place $x$ let
\[
 K_x(g)=\sum_yP_{xy}(\xi_y-p_0)(g_x-g_y).
\]
We claim that for the final outcome, after the change on $\Omega$,
\begin{equation}\label{eq:maskslow}
 \En_{Y_S}(g)=\bigl(p_0^2+O(n^{-a_1/3})\bigr)\En_Y(g),\qquad\sum_xK_x(g)^2=O(n^{-a_1/3})\,\En_Y(g)\qquad(g\in U_\theta).
\end{equation}
All these expressions do not change if we add a constant to $g$, so we may assume that $g$ is centred.

\step{The initial draw} By \ref{M2}, $\Ein\En_{Y_S}(g)=(p_0^2+O(n^{-a_1/2}))\En_Y(g)$. By \ref{M1}, $\abs{\Ein\xi_x-p_0}\le2n^{-a_1}$, hence $\abs{\Ein(\xi_y-p_0)(\xi_{y'}-p_0)}\le5n^{-a_1/2}$ for two different neighbours $y,y'$ of $x$. The terms with $y\neq y'$ in $\Ein K_x(g)^2$ add up to at most
\[
 5n^{-a_1/2}\Bigl(\sum_yP_{xy}\abs{g_x-g_y}\Bigr)^2\le5n^{-a_1/2}\sum_yP_{xy}(g_x-g_y)^2,
\]
and the terms with $y=y'$ to at most $n^{-a_1}\sum_yP_{xy}(g_x-g_y)^2$, because $P_{xy}\le n^{-a_1}$. Summation over $x$ gives $\Ein\sum_xK_x(g)^2\le12n^{-a_1/2}\En_Y(g)$.

\step{The final outcome} The forms $Y_{xy}\xi_x\xi_y(g_x-g_y)^2$ and $K_x(g)^2$ are bounded by a constant times the sum of the squares of $g$ over a ball of radius $1$. By Lemma~\ref{lem:slowforms} the two sums differ from their initial expectations by at most $n^{-1}\En_Y(g)$, except with negligible probability.

\step{The change on $\Omega$} The energy $\En_{Y_S}(g)$ changes by at most
\[
 \sum_{x\in \Omega\text{ or }y\in \Omega}2Y_{xy}(g_x^2+g_y^2)\le4\sum_xg_x^2(\1_\Omega+P\1_\Omega)_x .
\]
The change $\Delta_x$ of $K_x(g)$ satisfies $\Delta_x^2\le\sum_{y\in \Omega}P_{xy}(g_x-g_y)^2$, and so $\sum_x\Delta_x^2\le2\sum_xg_x^2(\1_\Omega+P\1_\Omega)_x$. By Lemma~\ref{lem:slow} with $j=j_0$ and \eqref{eq:spread},
\[
 \sum_xg_x^2(\1_\Omega+P\1_\Omega)_x\le\Bigl(\frac4{p_*}\Bigr)^{2j_0}\,2C_{j_0}n^{a_1/10-a_1j_0}\,n^{B_2}\En_Y(g)\le n^{-1}\En_Y(g),
\]
because $p_*^{-2j_0}\le n^{a_1j_0/500}$. The triangle inequality for the vectors $(K_x(g))_x$ proves \eqref{eq:maskslow}, and (ii).

\subsection{Proof: all functions}
In this subsection $\theta$ is replaced by $p_0/4$; note that $U_{p_0/4}\subset U_{p_*/4}$. We decompose a function $f$ on $S$ as
\[
 f=g|_S+v,\qquad g\in U_{p_0/4},\quad v\perp U_{p_0/4}|_S ,
\]
by orthogonal projection onto the restrictions of the functions in $U_{p_0/4}$. Extended by $0$, the function $v$ is orthogonal to $U_{p_0/4}$. So $\ip v{Pv}\le\frac{p_0}4\norm v_2^2$, and
\[
 \En_{Y_S}(v)=\sum_{x\in S}(P\1_S)_xv_x^2-\ip v{Pv}\ge\frac{p_0}2\norm v_2^2 .
\]
For $x\in S$ we have $\sum_{y\in S}P_{xy}(g_x-g_y)=p_0((I-P)g)_x+K_x(g)$, where $K_x$ is computed with the changed values. Since $(I-P)g\in U_{p_0/4}$, the mixed term of $\En_{Y_S}$ is
\[
 \sum_{x\in S}v_x\sum_{y\in S}P_{xy}(g_x-g_y)=\sum_xv_xK_x(g),
\]
and by \eqref{eq:maskslow} its absolute value is $O(n^{-a_1/6})\norm v_2\En_Y(g)^{1/2}$. As $n^{-a_1/3}$ is much smaller than $p_0^3$, we conclude
\begin{equation}\label{eq:maskenergy}
 \En_{Z_0}(f)=p_0^{-1}\En_{Y_S}(f)\ge c\bigl(p_0\En_Y(g)+\norm v_2^2\bigr).
\end{equation}

\step{The gap} The degrees in $Z_0$ are at most $2$. Let $c_0$ be the mean of $g$ over all places of $Y$. Then
\[
 2\sum_{x\in S}(f_x-c_0)^2\le4\norm{g-c_0}_2^2+4\norm v_2^2\le4n^{B_2}\En_Y(g)+4\norm v_2^2,
\]
and \eqref{eq:maskenergy} proves the second part of (i).

\step{Thin graphs} For $M'$ as in (iii), $\En_{M'}(f)\le2\En_{M'}(g)+2\En_{M'}(v)\le2Cp_0\En_Y(g)+4C\norm v_2^2$. Use \eqref{eq:maskenergy}.

\step{Extension of cuts} We show that each function $f\colon S\to\{0,1\}$ has an extension $\tilde f$ to all places, with values in $\{0,1\}$, such that
\begin{equation}\label{eq:extend}
 \En_Y(\tilde f)\le Cp_0^{-2}\,\En_{Z_0}(f).
\end{equation}
Outside $S$ let $\tilde f_x$ be the element of $\{0,1\}$ which is closest to $g_x$. Let $x$ be any place. For $y\in S$ we have $f_y=g_y+v_y\in\{0,1\}$, so $\dist(g_x,\{0,1\})^2\le2(g_x-g_y)^2+2v_y^2$. We multiply by $P_{xy}$ and sum over $y\in S$; as $(P\1_S)_x\ge p_0/2$, we get
\[
 \frac{p_0}2\dist(g_x,\{0,1\})^2\le2\sum_{y\in S}P_{xy}\bigl((g_x-g_y)^2+v_y^2\bigr).
\]
Summation over $x\notin S$ and $\tilde f-g=v$ on $S$ give $\norm{\tilde f-g}_2^2\le Cp_0^{-1}(\En_Y(g)+\norm v_2^2)$. Hence $\En_Y(\tilde f)\le2\En_Y(g)+4\norm{\tilde f-g}_2^2\le C'p_0^{-1}(\En_Y(g)+\norm v_2^2)$, and \eqref{eq:maskenergy} proves \eqref{eq:extend}.

\subsection{Proof: correction of the degrees}
Suppose that $S$ contains as many rows as columns. The function $\beta'_x=\sigma_x\1_S(x)(1-(P\1_S)_x/p_0)$ vanishes outside $S$, and on $S$ it is $\sigma_x$ times the difference between $1$ and the degree of $x$ in $Z_0$. Its sum is $0$. We first find a flow on the \emph{whole} sector $Y$ with divergence $\beta'$. We have
\[
 \Ein\beta_x=\sigma_x(\Ein\xi_x-p_0)+\sigma_x\sum_yP_{xy}\frac{p_0^2-\Ein\xi_x\xi_y}{p_0}.
\]
By \ref{M1} the first term is $(\dv F_0)_x+r_0(x)$. The second term is the divergence of the flow $F_1$ whose value at the entry $xy$ is $Y_{xy}(p_0^2-\Ein\xi_x\xi_y)/p_0$; by \ref{M2} we have $\abs{F_1}\le n^{-a_1/2}p_0^{-1}Y$. The function
\[
 \beta''=\beta'-\dv(F_0+F_1)=(\beta'-\Ein\beta)+r_0
\]
is centred, $\norm{\beta''}_\infty=O(n^{-a_1/4}p_0^{-1})$ by (i), and $\norm{P^j\beta''}_\infty\le2n^{-A_0}+n^{-A}$ by \eqref{eq:masktest2}. Since $A_0$ and $A$ are larger than $B_2+D_2+2a_1$, Lemma~\ref{lem:flow} shows that $\beta''$ is the divergence of a flow bounded by $O(n^{-a_1/4}p_0^{-1})Y$. Altogether
\[
 \beta'=\dv F_2,\qquad\abs{F_2}\le O(n^{-a_1/4}p_0^{-1})\,Y .
\]
It is important that $\dv F_1$, and also $\dv F_0$, are subtracted \emph{before} Lemma~\ref{lem:flow} is applied: these means are not small after $j$ steps of the walk, and we could not afford the factor $n^{B_2+D_2}$ for them.

Now let $U\subset S$, and let $\tilde f=\1_{\tilde U}$ be the extension of $f=\1_U$ in \eqref{eq:extend}. As $\beta'=0$ outside $S$,
\[
 \Bigl\lvert\sum_{x\in U}\beta'_x\Bigr\rvert=\Bigl\lvert\sum_{x\in\tilde U}\beta'_x\Bigr\rvert\le O(n^{-a_1/4}p_0^{-1})\,\En_Y(\1_{\tilde U})\le O(n^{-a_1/4}p_0^{-3})\,\En_{Z_0}(\1_U).
\]
Since $p_0^{-3}\le n^{3a_1/1000}$, Lemma~\ref{lem:cutflow} gives a flow on $Z_0$, bounded by $O(n^{-a_1/10})Z_0$, that corrects the degrees. The resulting matrix $Z$ is doubly stochastic; it has \ref{S1} by (i), and small submatrices have norm at most $(1+o(1))p_0^{-1}n^{-a_1}\le n^{-a_1/2}$. This proves (iv) and the theorem. \qed

\subsection{Several restrictions of one sector}
In Section~\ref{sec:placement} we shall choose matchings in a restriction of a sector, and then delete them from other restrictions of the same sector.

\begin{corollary}[Transfer]\label{cor:transfer}
In the situation of Theorem~\ref{thm:restriction} consider several restrictions of the same sector $Y$, with densities $p_0$ in $[p_*,Cp_*]$, and let $M'$ be a graph between rows and columns of $Y$ with maximal degree at most $C$ such that
\[
 \En_{M'}(g)\le Cp_*\En_Y(g)\qquad\text{for all }g\in U_{p_*/4}.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item This holds, with another $C$, for every thin perfect matching of the sector $Z$ of one of these restrictions.
\item For each of the restrictions, the edges of $M'$ whose two ends are active form a graph $M''$ with $\En_{M''}\le C'\En_{Z_0}$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) follows from $\En_{M'}\le C\En_Z\le2Cp_0^{-1}\En_{Y_S}$ and part (ii) of the theorem. (ii) Omitting edges does not increase the energy, and $U_{p_0/4}\subset U_{p_*/4}$. So part (iii) of the theorem applies.
\end{proof}

Suppose moreover that all positive entries of $Z$ are at most $C/d_*$. Then deleting the entries of $M''$ from $Z$ removes at most the energy $\frac C{d_*}\En_{M''}\le\frac{C''}{d_*}\En_Z$. If $d_*\to\infty$, the degrees can be restored by Corollary~\ref{cor:deletion}, and we obtain a sector $(1+O(1/d_*))Z$ on the remaining entries. A matching which is thin in the new sector is also thin in $Z$.

\section{First phase: absorbing an arbitrary graph}\label{sec:absorption}

An \emph{oriented graph} has at most one arc between any two vertices. A colouring of arcs is \emph{proper} if any two arcs with a common vertex have different colours, whatever their directions are. So the arcs of one colour form a matching in the underlying graph; in particular a vertex cannot have an incoming and an outgoing arc
of the same colour.

\subsection{A colouring with local dependencies}
\begin{lemma}[Random proper colouring]\label{lem:colouring}
Let $F$ be an oriented graph with all in- and out-degrees equal to $a_*$, let $p$ be an integer with $n^{1/2}\le p\le n^2$, and let $\alpha=a_*/p\asymp n^{-\beta}$, where $\beta>0$ is fixed. Let $A,C>0$ and $0<\epsilon<\frac1{10}$ be fixed. There is a random partial proper colouring of the arcs of $F$ with colours $1,\dots,p$, which is a function of independent variables, one for each arc, with polynomial
dependencies, such that the following holds for large $n$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each arc remains uncoloured with probability at most $n^{-A}$. The law is invariant under permutations of the colours. For each vertex $x$ and colour $c$, the probability that $x$ has an outgoing arc of colour $c$ is $\alpha+O(n^{-A})$, and the same is true for incoming arcs.
\item For each set of at most $n^C$ arcs, the probability that at least $\lceil n^\epsilon\rceil$ of them remain uncoloured is at most $\exp(-n^\epsilon)$.
\item Fix a colour $c$. The \emph{state} of a vertex is ``out'', ``in'' or ``free'', if it has an outgoing arc, an incoming arc, or no arc of colour $c$. It may be complemented by a label, that is, by an additional variable that belongs to this vertex; the labels are independent of each other and of the colouring. For two different vertices $x,y$ and any two events, one of which depends only on
the state and the label of $x$, and the other one on those of $y$, the covariance is $O(1/p)$.
\item Fix a colour $c$, let $\mathcal X$ be a set of polynomially many vertices, and for each $x\in\mathcal X$ let $\xi_x$ be the indicator of an event that depends on the state and the label of $x$. For each $\lambda>0$ there is $\rho_1>0$ such that these indicators satisfy the hypotheses of Lemma~\ref{lem:moments}.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $R$ be a large integer, to be fixed later as a function of $A,C,\beta,\epsilon$. To each arc $e$ we assign a vector $X_e=(X_e(1),\dots,X_e(R))$ of independent uniformly distributed colours, the \emph{proposals} of $e$; the vectors are independent. There are $R$ rounds. In the round $i$ each arc $e$ that is still uncoloured proposes the colour $X_e(i)$. The
proposal is accepted if no adjacent arc has this colour already, and if no adjacent arc that is still uncoloured proposes the same colour in this round. Two arcs are \emph{adjacent} if they have a common vertex. Each arc is adjacent to at most $4a_*$ others. The resulting colouring is proper.

(i) Conditionally on the previous rounds, the proposal of $e$ is rejected with probability at most $4a_*/p=4\alpha$. So the arc remains uncoloured with probability at most $(4\alpha)^R\le n^{-2A}$, if $R$ is large. The symmetry is clear. The events that the different outgoing arcs of $x$ have the colour $c$ are disjoint, and each has the probability $(1-O(n^{-2A}))/p$.

(ii) Fix a set $\mathcal T$ of $t=\lceil n^\epsilon\rceil$ arcs, and suppose that they all remain uncoloured. Then each of the $Rt$ proposals $(e,i)$, $e\in\mathcal T$, was rejected, so it has a \emph{witness}: a proposal $(e',i')$ of an adjacent arc $e'$ with $i'\le i$ and $X_{e'}(i')=X_e(i)$. We choose one witness for each proposal. If $e'\notin\mathcal T$, there are at most $4Ra_*$ possibilities, and otherwise at most $Rt$. Consider the graph
whose nodes are these proposals, and in which every proposal of $\mathcal T$ points to its witness. If a connected component contains a proposal outside $\mathcal T$, it is a tree, and it prescribes as many independent equalities between uniform colours as it has nodes in $\mathcal T$. Any other component has $u\ge2$ nodes, all in $\mathcal T$, and prescribes at least $u-1\ge u/2$ independent equalities. So if $u_0$ proposals have witnesses outside $\mathcal T$,
the probability of the prescribed equalities is at most $p^{-u_0-(Rt-u_0)/2}$. We sum over the choices, and see that the arcs of $\mathcal T$ all remain uncoloured with probability at most
\[
 \Bigl(4R\alpha+\frac{Rt}{\sqrt p}\Bigr)^{Rt}\le n^{-c_1Rt},\qquad c_1=\min\bigl(\tfrac\beta2,\tfrac1{10}\bigr),
\]
for large $n$; here we used $\sqrt p\ge n^{1/4}$ and $\epsilon<\frac1{10}$. There are at most $n^{Ct}$ sets $\mathcal T$. If $c_1R\ge C+1$, the sum is at most $n^{-t}$.

\step{How changes propagate} Let us replace the vector $X_e$ of one arc $e$ by another one, $X'_e$. Consider the \emph{conflict graph} on the arcs of $F$, in which two adjacent arcs are joined if their sets of proposals have a common element, where for $e$ we take the proposals in $X_e$ and in $X'_e$ together. We claim: if the state of $x$ with respect to the colour $c$ changes, then there is a path in the conflict graph of length at most $R$ from $e$ to an arc $f$ which contains $x$
and has $c$ among its proposals. Indeed, let $\mathcal D_i$ be the set of the arcs whose status after the round $i$ (uncoloured, or coloured with a certain colour) is changed. Let $f\in\mathcal D_i\setminus\mathcal D_{i-1}$, $f\ne e$. In the round $i$ the arc $f$ makes the same proposal in both cases, but it is accepted only in one of them. So there is an adjacent arc $f'$ with this colour among its proposals which has a different status after the round $i-1$, or which is
$e$. Hence $f$ is joined in the conflict graph to an element of $\mathcal D_{i-1}\cup\{e\}$, and by induction the distance from $e$ to any element of $\mathcal D_i$ is at most $i$. If the state of $x$ changes, some arc $f\ni x$ has the colour $c$ in only one of the two cases, so $f\in\mathcal D_R\cup\{e\}$. In particular the dependencies are polynomial.

(iii) As the labels are independent of everything else, we can replace the two events by functions $u(\text{state of }x)$ and $u'(\text{state of }y)$ with values in $[0,1]$. Denote these random variables by $H(X)$ and $H'(X)$, where $X=(X_e)$. Let $X'$ be an independent copy of $X$, let $e_1,e_2,\dots$ be the arcs, and let $Z_i$ be the family with the vectors $X'_{e}$ for $e=e_1,\dots,e_i$ and $X_{e}$ for the other arcs. Then
\[
 \Cov(H,H')=\E\,H(X)\bigl(H'(X)-H'(X')\bigr)=\sum_i\E\,H(X)\bigl(H'(Z_{i-1})-H'(Z_i)\bigr).
\]
Exchanging $X_{e_i}$ and $X'_{e_i}$ does not change the joint law, exchanges $Z_{i-1}$ and $Z_i$, and replaces $X$ by the family $X^{(i)}$ with $X'_{e_i}$ instead of $X_{e_i}$. So the $i$-th term is equal to
\[
 \tfrac12\,\E\bigl(H(X)-H(X^{(i)})\bigr)\bigl(H'(Z_{i-1})-H'(Z_i)\bigr).
\]
Consider now the conflict graph in which every arc has all its $2R$ proposals in $X$ and $X'$. If the product is not $0$, then by the claim above there are paths of length at most $R$ in this graph, from $e_i$ to an arc containing $x$ with $c$ among its proposals, and from $e_i$ to an arc containing $y$. So $e_i$ belongs to a set of $u\le2R+1$ arcs that is connected in the conflict graph, contains an arc at $x$ with the proposal $c$, and contains an arc at $y$.

We count the sets of $u$ arcs that are connected in $F$ and touch $x$ and $y$. We build such a set starting from $x$, adding one adjacent arc after the other. There are $O_R(a_*)$ choices for each arc; but the arc by which the vertex $y$ is reached for the first time joins $y$ to a given vertex, so for this arc there are only $O_R(1)$ choices, because $F$ is an oriented graph. So the number of sets is $O_R(a_*^{u-1})$. For a given set, consider a spanning tree of its conflict graph, with a root at $x$ that has the proposal $c$. The root proposes $c$ with
probability at most $2R/p$, and given the proposals of the parent, a child has a common proposal with it with probability at most $4R^2/p$. So the probability that the set has the required property is $O_R(p^{-u})$. Summation over $u$, over the sets, and over the $u$ choices of $e_i$ in the set gives $O_R(\sum_ua_*^{u-1}p^{-u})=O_R(1/p)$.

(iv) Let $\mu>0$ be small, $M_1=\lceil n^\mu\rceil$, and let $\Good$ be the event that for each vertex at distance at most $2R+5$ from $\mathcal X$ in $F$, and for each colour, at most $M_1$ proposals of this colour are made by arcs at this vertex. The expected number of these proposals is $2R\alpha=o(1)$. So $\Prob(\Good^c)\le\exp(-n^{\mu/2})$, by the bound for the binomial distribution and a union over polynomially many vertices and colours. Assume $\Good$. If one vector is replaced, these numbers are at
most $M_1+R$, so every arc near $\mathcal X$ has $O_R(M_1)$ neighbours in the conflict graph. By the claim, at most $(C_RM_1)^{R+1}$ of the states change. A label influences only one vertex. This is condition (i) of Lemma~\ref{lem:moments}.

For condition (ii) fix $x\in\mathcal X$ and $X\in\Good$. Let $\mathcal A_x$ be the set of the arcs that can be reached by paths of length at most $R$ in the conflict graph of $X$ from the arcs at $x$ with the proposal $c$. Then $\abs{\mathcal A_x}\le(C_RM_1)^{R+1}$. If the vector of an arc $e\notin\mathcal A_x$ is replaced by a new one $X'_e$, and the state of $x$ changes, then either $e$ contains $x$ and $X'_e$ contains $c$, or there is a path as in the claim whose first arc $e$ is joined
to the second arc $f_1\in\mathcal A_x$ only by a proposal in $X'_e$. The sum of the probabilities of the first case is at most $2a_*R/p\le1$. For given $f_1$ the probability that $X'_e$ has a common proposal with $f_1$ is at most $R^2/p$, and there are at most $4a_*$ arcs $e$ adjacent to $f_1$; so the sum for the second case is at most $\abs{\mathcal A_x}\cdot4a_*R^2/p\le\abs{\mathcal A_x}$ for large $n$. The arcs $e\in\mathcal A_x$ contribute at most $\abs{\mathcal A_x}$, and the label of $x$ at most $1$. Altogether we get at most $n^\lambda$ if $\mu$ is
small enough in terms of $R$ and $\lambda$.
\end{proof}

\subsection{The absorption theorem}
We consider $J$ disjoint sets $V_1,\dots,V_J$ of vertices, the \emph{levels}, in cyclic order. All of them have $m$ vertices, except possibly for some \emph{short levels}: if $J$ is odd, one level may have only $m-t$ vertices, and if $J$ is even, two consecutive levels may have only $m-t$ vertices. We denote by $X$ the level before and by $Z$ the level after the short level or levels. (We use this notation also if $t=0$.) The numbering is such that the short levels, $X$ and $Z$ are among
$V_1,\dots,V_J$ in this order, that is, the step from $V_J$ to $V_1$ does not belong to this segment. We write $m_i=\abs{V_i}$, and indices are taken modulo $J$. If a level $V_i$ is short, we add $t$ \emph{virtual places} to it and call the result $V_i^+$; otherwise $V_i^+=V_i$.

\begin{theorem}[Absorption]\label{thm:absorption}
Let $0<a_2\le\frac14$, $0<\beta<10^{-4}a_2$ and $0<\kappa<\frac1{10}\beta$, and let the exponents $B,D>0$ and $C>0$ be fixed. Let $7\le J\le Cn^\kappa$, $0\le t\le Cn^\kappa$, and let $m$ be larger than every power of $n$. Let $a_*$, $b$ and $p$ be integers with $b\ge a_*/2$, $n^{1/2}\le p\le n^2$ and $\alpha=a_*/p\asymp n^{-\beta}$. Suppose that the following objects are given.
\begin{enumerate}[label=\textup{(\alph*)}]
\item An oriented graph $F$ on the union of the levels with all in- and out-degrees equal to $a_*$. For each $i$ at least $bm/2$ of its arcs lead from $V_{i+1}$ to $V_i$; they are called \emph{backward arcs}. If $J$ is even, all arcs of $F$ join levels whose indices have different parity, and the levels with even and with odd index have the same total number of vertices.
\item A set of $(p-a_*)t$ arcs from $X$ to $Z$, the \emph{skips}. Their end points are all different.
\item For each colour $c\in\{1,\dots,p\}$ and each $i$ a sector $Y^{c,i}$ with rows $V_i^+$ and columns $V_{i+1}^+$, a \emph{private sector}. These sectors are uniform with exponents $(a_2,B,D)$.
\end{enumerate}
Suppose that no physical edge occurs twice among the arcs of $F$, the skips and the entries of the private sectors between two real places. Then for large $n$ there are $p$ oriented Hamilton cycles, without common physical edges, on the vertex set $V_1\cup\dots\cup V_J$ with the following properties. Together they contain all arcs of $F$ and all skips. All other arcs of the cycle with number $c$ are entries of the sectors $Y^{c,i}$ between real places. Each of the first
$p-a_*$ cycles contains $t$ skips.
\end{theorem}

There is no assumption on how the arcs of $F$ are distributed, apart from (a). In the application $F=Q\cup D^-$, where $Q$ is arbitrary. The proof takes up the rest of this section.

\subsection{Balance}
We give a colour to each arc of $F$ and to each skip, such that the colouring is proper. The arcs of colour $c$ are the \emph{forced arcs} of the cycle $c$. Let $\A_{c,i}$ and $\B_{c,i}$ be the sets of the vertices of $V_i$ with an outgoing and with an incoming forced arc of colour $c$, and $a_{c,i}$, $b_{c,i}$ their cardinalities. The two sets are disjoint. In the cycle $c$ the other vertices of $V_i$ must be followed by a vertex of $V_{i+1}$. This is possible only if $m_i-a_{c,i}=m_{i+1}-b_{c,i+1}$, that is,
\begin{equation}\label{eq:balance}
 a_{c,i}-b_{c,i+1}=\Delta_i,\qquad\text{where }\Delta_i=m_i-m_{i+1}.
\end{equation}
The sum of \eqref{eq:balance} over all colours is automatically true: $F$ contributes $a_*\Delta_i$ to the left side, and the skips contribute $(p-a_*)\Delta_i$, because $\Delta_i=t$ for $V_i=X$, $\Delta_i=-t$ for $V_{i+1}=Z$, and $\Delta_i=0$ otherwise.

\subsection{Boxes}\label{ss:boxes}
Fix a colour $c$, which we omit in the notation, and suppose that \eqref{eq:balance} holds. We want to construct disjoint paths that start in $V_1$ and end in $V_J$, go up one level at each step except that each contains at most one forced arc, and cover all vertices. For this purpose we divide each level $V_i$ into \emph{boxes}:
\begin{itemize}
\item the box $\A_j$ for $i\le j\le J$. For $j=i$ it is the set $\A_{i}$ defined above. For $j>i$ it is reserved for the paths which will reach $\A_j$ in the level $V_j$, and then use a forced arc;
\item the box $\B_j$ for $1\le j\le i$. For $j=i$ it is the set $\B_i$. For $j<i$ it is reserved for the paths which have used a forced arc ending in $\B_j\subset V_j$;
\item the \emph{neutral} box, for the paths without a forced arc.
\end{itemize}
So there are $J+2$ boxes in each level. The boxes $\A_j$ and $\B_j$ must have $a_j$ and $b_j$ elements in all the levels where they occur, and the neutral box has $m_i-\sum_{j\ge i}a_j-\sum_{j\le i}b_j$ elements. By \eqref{eq:balance} this number does not depend on $i$. For $1\le i<J$ the vertices in $V_i\setminus\A_i$ are the boxes $\A_j$ ($j>i$), $\B_j$ ($j\le i$) and the neutral box of $V_i$; the vertices in $V_{i+1}\setminus\B_{i+1}$ are the boxes with the same
names in $V_{i+1}$. We shall choose perfect matchings between boxes of the same name. Then each vertex of $V_1\setminus\B_1$ is the beginning of a path: a neutral path goes straight up to $V_J$, and a path in a box $\A_i$ goes up to $V_i$, uses a forced arc to some $\B_j\subset V_j$, where $j$ may be smaller or larger than $i$, and then goes up to $V_J$. The paths are disjoint, since the boxes are disjoint; they cover all vertices, and end in $V_J\setminus\A_J$. See Figure~\ref{fig:boxes}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=0.5cm]
\foreach \i in {1,...,7}{\draw[rounded corners=3pt,gray] (\i-0.2,-0.6) rectangle (\i+0.2,5.6); \node[font=\footnotesize] at (\i,-1.2) {$V_{\i}$};}
\foreach \i in {1,...,7} \node[pt] (n\i) at (\i,0) {};
\foreach \i/\j in {1/2,2/3,3/4,4/5,5/6,6/7} \draw[ar,gray] (n\i)--(n\j);
\foreach \i in {1,...,5} \node[pt] (a\i) at (\i,5) {};
\foreach \i/\j in {1/2,2/3,3/4,4/5} \draw[ar] (a\i)--(a\j);
\foreach \i in {2,...,7} \node[pt] (b\i) at (\i,2.6) {};
\foreach \i/\j in {2/3,3/4,4/5,5/6,6/7} \draw[ar] (b\i)--(b\j);
\draw[ar,very thick,red!70!black] (a5)--(b2);
\node[font=\footnotesize,left] at (0.8,5) {$\A_5$};\node[font=\footnotesize,left] at (0.8,0) {neutral};
\node[font=\footnotesize,right] at (7.2,2.6) {$\B_2$};
\end{tikzpicture}
\caption{Two paths of one colour, for $J=7$. The forced arc (bold) is arbitrary; here it leads from $\A_5\subset V_5$ to $\B_2\subset V_2$. All other arcs belong to private sectors of this colour.}\label{fig:boxes}
\end{figure}

\subsection{The random draw}\label{ss:absorbdraw}
Let $\Lambda$ be the graph whose vertices are all real and virtual places and whose edges are the entries of all private sectors, the arcs of $F$ and the skips. Its degrees are polynomial. We fix the constants in the following order.
\begin{enumerate}[label=(\arabic*)]
\item Let $j_0$ be the radius of Theorem~\ref{thm:restriction} for sectors with exponents $(a_2,B,D)$, with $B_2=B$ and $D_2=D$.
\item Let $C_2$ be such that $p$, $J$, and the numbers of vertices and edges that meet a ball of radius $10j_0+20$ in $\Lambda$, are at most $n^{C_2}$.
\item Let $A=100(C_2+B+D+10)$ and $\epsilon=a_2/40$.
\item Colour the arcs of $F$ with Lemma~\ref{lem:colouring}, for the precision $2A$, the exponent $C_2$ and this $\epsilon$. This determines the number $R$ of rounds.
\end{enumerate}
At first we ignore the skips. For each vertex $x\in V_i$ and each colour $c$ we also draw an independent label, which is used if $x$ has no arc of colour $c$: with probability $\alpha/(1-2\alpha)$ each, it is one of the boxes $\A_j$ ($j>i$) and $\B_j$ ($j<i$), and with the remaining probability it is the neutral box. This is possible, because $J\alpha=o(1)$. If $x$ has an outgoing or an incoming arc of colour $c$, it belongs to $\A_i$ or $\B_i$, respectively. Hence for each colour the
vertex $x$ belongs to each of the $J+1$ boxes that are not neutral with probability $\alpha+O(n^{-2A})$, and to the neutral box with probability $1-(J+1)\alpha+O(n^{-A})$. Virtual places draw their boxes independently, with the nominal probabilities $\alpha$ and $1-(J+1)\alpha$.

\step{Restrictions} For each colour $c$ and each $i<J$ we consider the restrictions of the sector $Y^{c,i}$ to the boxes with the same name in $V_i^+$ and $V_{i+1}^+$; there are $J+1$ such names. Moreover we consider the restriction of $Y^{c,J}$ to the rows without an outgoing arc and the columns without an incoming arc of colour $c$. In each case the active rows and columns have the same nominal density $p_0$, which is $\alpha$, $1-(J+1)\alpha$ or $1-\alpha$. As $\beta<10^{-4}a_2$, it is at least
$n^{-a_2/1000}$. We verify the hypotheses of Theorem~\ref{thm:restriction} with $a_1=a_2$, $B_2=B$, $D_2=D$, $p_*=p_0$. \ref{M1} holds with $F_0=0$. In \ref{M2} the two places are different vertices, since the rows and the columns belong to different levels; so by Lemma~\ref{lem:colouring}(iii) the covariance is $O(1/p)=O(n^{-1/2})$, which is less than $\frac12n^{-a_2/2}$. For \ref{M3} we use Lemma~\ref{lem:moments} with $c_y=P_{xy}$ and $\lambda=a_2/20$, which is possible by Lemma~\ref{lem:colouring}(iv). Since $\sum_yP_{xy}^2\le n^{-a_2}$, the $\nu$-th moment of $(P\xi)_x-\Ein(P\xi)_x$ is at most
$(C\nu n^{a_2/20-a_2/2})^\nu$. We take $\nu\asymp n^{\rho_2}$ with a small $\rho_2>0$. By Markov's inequality the probability that the deviation is larger than $\frac12n^{-a_2/4}$ is at most $\exp(-n^{\rho_2})$.

\step{Tests} We impose the tests of Theorem~\ref{thm:restriction} for all these restrictions, and also the test that each ball of radius $2j_0+4$ in $\Lambda$ meets fewer than $\lceil n^\epsilon\rceil$ uncoloured arcs of $F$. By Lemma~\ref{lem:colouring}(ii) its failure probability is at most $\exp(-n^\epsilon)$. All dependencies are polynomial.

\step{Global properties} By \eqref{eq:counts}, applied with a sufficiently large exponent, the final outcome has, except with negligible probability, the following properties.
\begin{enumerate}[label=(P\arabic*)]
\item\label{P1} The number of vertices in each box of each real level, for each colour, differs from $mp_0$ by at most $mn^{-A}$, where $p_0$ is the nominal probability of the box. At most $mn^{-A}$ arcs of $F$ are uncoloured.
\item\label{P2} For each $i$ and for all colours $c\ne c'$ there are at least $mb/(4p)$ backward arcs from $V_{i+1}$ to $V_i$ which have the colour $c$, and both ends of which have no arc of colour $c'$.
\end{enumerate}
For \ref{P2}, a given arc has the colour $c$ with probability $(1-O(n^{-2A}))/p$. Given this, the other $p-1$ colours are exchangeable, and at most $4a_*$ of them occur at its ends. So the expected number is at least $(1-o(1))bm/(2p)$. The differences $t$ between the sizes of the levels are negligible here.

We fix an outcome that satisfies all tests, all conclusions of Theorem~\ref{thm:restriction}, and \ref{P1}, \ref{P2}. From now on we change the colours and labels deterministically at few places.

\subsection{Completing and balancing the colouring}
\step{Uncoloured arcs} Colour the uncoloured arcs one after another, avoiding at most $4a_*<p$ colours at the ends of each arc.

\step{Skips} Give the colour $c$ to $t$ skips, for $c=1,\dots,p-a_*$. Suppose $t>0$. Take away the colours of all arcs of $F$ that have a common vertex with a skip of the same colour. For each colour there are at most $2t$ such arcs. Now colour them again, one after another. For each arc we avoid the at most $4a_*$ colours of the adjacent arcs, the at most two colours of skips at its ends, and all colours which have already been given to $10t$ arcs in this step; there are at most $2tp/(10t)=p/5$ of the
latter. So this is possible. For each colour only $O(t)$ vertices are affected.

\step{Transfers} Now the colouring is complete and proper. We correct the balance \eqref{eq:balance} by moving backward arcs from one colour to another. Let $u_{c,i}$ be the number of backward arcs from $V_{i+1}$ to $V_i$ which the colour $c$ should gain (a negative number for a loss). This changes $a_{c,i+1}$ and $b_{c,i}$ by $u_{c,i}$. So we need
\begin{equation}\label{eq:twostep}
 u_{c,i-1}-u_{c,i+1}=\Delta_i-a_{c,i}+b_{c,i+1}\qquad(1\le i\le J).
\end{equation}
Consider this system for fixed $c$. If $J$ is odd, the step $i\mapsto i+2$ is a cyclic permutation of all indices, and the sum of the right sides is $0$, since every forced arc has one tail and one head. If $J$ is even, there are two orbits, the two parities. The sum of $\Delta_i$ over the $i$ of one parity is the difference between the total sizes of the levels of the two parities, which is $0$; and each forced arc with its tail in a level of one parity has its head in a level of the other parity, so
the sums of $a_{c,i}$ and of $b_{c,i+1}$ over this orbit are equal. (The skips have this property too, because for even $J$ there are two short levels.) In both cases the system has an integral solution. We make it unique by the condition $u_{c,i}=0$ for one index $i$ in each orbit, the same for all colours. The sum of the right sides over all $c$ is $0$, as we have seen after \eqref{eq:balance}; so $\sum_cu_{c,i}=0$ for all $i$. By \ref{P1} and the previous steps the right sides are at most $mn^{-A+C_2}$ in absolute value, hence
$\abs{u_{c,i}}\le mn^{-A+3C_2}$.

For every $i$ we can therefore realise these numbers by transfers, each of which changes the colour of one backward arc from $V_{i+1}$ to $V_i$ from a colour $c$ with $u_{c,i}<0$ to a colour $c'$ with $u_{c',i}>0$. We use arcs as in \ref{P2}. We require that the arc is at distance more than $2j_0+4$ in $\Lambda$ from all arcs and vertices that have been changed before, in this step or in the previous ones. There are at most $mn^{-A+6C_2}$ such changes, up to a polynomial number, and each excludes at most $n^{C_2}$ arcs. Since
$mb/(4p)\ge mn^{-2C_2}$, there are always enough arcs left. The colours remain proper, and \eqref{eq:balance} now holds for all $c$ and $i$.

\step{Correcting the boxes} A vertex that has lost its arc of colour $c$ is put into the neutral box for this colour, and a vertex $x\in V_i$ that has obtained an arc of colour $c$ is now in $\A_i$ or $\B_i$. The sizes $a_{c,i},b_{c,i}$ are final, and they determine the required sizes of all boxes. The actual sizes differ from the required ones by at most $mn^{-A+9C_2}$, and in each level the sum of the differences is $0$. We change the labels of vertices without an arc of colour $c$, from boxes which are too large to boxes which are too small, always at distance more than $2j_0+4$ from
all previous changes. This is possible: each box has at least $\alpha m/2$ vertices, and at most $mn^{-A+15C_2}$ vertices, plus a polynomial number, are excluded.

\step{The number of changes in a ball} Finally the virtual places are declared inactive for all boxes. We claim that for each colour $c$, in each ball of radius $j_0$ of a private sector of this colour, at most $n^{a_2/10}$ places have been changed. The arcs which were uncoloured contribute $O(n^\epsilon)$, by the test; the skips contribute $O(t)$; the transfers and the changes of labels contribute $O(1)$, because of the distances; and there are at most $2t$ virtual places. The sum is $O(n^{a_2/40}+n^\kappa)$. So Theorem~\ref{thm:restriction}(iv)
applies to all restrictions. Between any two boxes of the same name in consecutive levels, and between $V_J\setminus\A_{c,J}$ and $V_1\setminus\B_{c,1}$, there is a sector on real places, with entries in the support of the private sector of the colour $c$. The dispersion exponent is $\frac{a_2}2$, and all these sectors are uniform.

\subsection{Closing the cycles}
Fix a colour $c$. For $1\le i<J$ and each name of a box, draw a perfect matching between the two boxes with this name in $V_i$ and $V_{i+1}$ with the standard law \ref{V4} of the sector just obtained, all independently. As explained in Section~\ref{ss:boxes}, this gives disjoint paths from $V_1\setminus\B_1$ to $V_J\setminus\A_J$ that cover all vertices. Let $Z$ be the sector with rows $V_J\setminus\A_J$ and columns $V_1\setminus\B_1$. We apply the Closing Lemma~\ref{lem:closing} with $\eta=n^{-a_2/2}$. The types of paths are the following.
\begin{itemize}
\item \emph{Neutral paths.} Condition (b) holds with the first matching $M$ of the neutral box, between $V_1$ and $V_2$. If the other matchings are fixed, a path is determined by an entry $(u,j)$ of $M$: it starts in $\beta(u)=u$, and ends in the vertex $\alpha(j)$ which is reached from $j$.
\item \emph{Paths with a forced arc from $\A_i$ to $\B_j$, where $i>1$.} Here $M$ is the first matching of the box $\A_i$, between $V_1$ and $V_2$, $\beta(u)=u$, and $\alpha(j')$ is the end of the path which starts in $j'\in V_2$. The set $E_0$ consists of the entries $(u,j')$ for which this path uses a forced arc from $\A_i$ to $\B_j$.
\item \emph{Paths with a forced arc from $\A_1$ to $\B_j$, where $j<J$.} Here $M$ is the last matching of the box $\B_j$, between $V_{J-1}$ and $V_J$. We put $\alpha(j')=j'$; and $\beta(u)$ is the beginning of the path that contains $u\in V_{J-1}$, for those $u$ for which this is a vertex of $\A_1$. The set $E_0$ consists of the entries $(u,j')$ with such a row $u$.
\item \emph{Paths with a forced arc from $\A_1$ to $\B_J$.} Such a path consists of one forced arc $xy$ with $x\in V_1$ and $y\in V_J$. The entry $(y,x)$ is not in $Z$, because the physical edge $xy$ does not occur in a private sector. This is condition (a).
\end{itemize}
In the first three cases the maps are injective, as the paths are disjoint. There are at most $1+J^2$ types, and $(1+J^2)n^{-a_2/2}=O(n^{2\kappa-a_2/2})=o(1)$. So the lemma gives a Hamilton cycle, for each colour. The cycles of different colours have no common physical edge, since the private sectors, $F$ and the skips have none. All arcs of $F$ and all skips are used. This proves Theorem~\ref{thm:absorption}. \qed

\section{The levels, and the second phase}\label{sec:architecture}

\subsection{The choice of the exponents}\label{ss:exponents}
We now choose all constants. The order is important: $\delta_3$ below comes from \cite{V}, and must not depend on $T$. Real numbers are rounded to integers where this is necessary.
\begin{enumerate}[label=\textbf{(\alph*)},leftmargin=2.2em]
\item $a_0,B_0,D_0$ were fixed in Section~\ref{ss:scale}. Let $\delta_*\le\frac1{100}a_0$ be so small that $\delta_*\le\frac12\delta$ for the number $\delta$ in Corollary~\ref{cor:peelgraph} for the exponents $(a_0,B_0+3,D_0+3)$. Let $0<\delta_0<\delta_*$, and
\[
 q=\Bigl\lfloor\frac{n^{1-\delta_0}}2\Bigr\rfloor,\qquad p=\lfloor n^{1-\delta_0/2}\rfloor,\qquad\gamma=\frac{\delta_0}8,\qquad g=\lfloor n^\gamma\rfloor,\qquad H=\lfloor n^{1-\delta_0/4}\rfloor .
\]
\item Let $a_2=\frac\gamma{100}$, then $0<\beta<10^{-5}a_2$, then $0<\kappa<\frac\beta{100}$, and
\[
 b=\lfloor n^{1-\delta_0/2-\beta}\rfloor,\quad a_*=q+b,\quad h=\lfloor n^{1-4\kappa}\rfloor,\quad m_0=\lfloor n^{1-2\kappa}\rfloor,\quad r=\lfloor n^{\kappa/10}\rfloor,\quad h'=h-p+a_* .
\]
\item Let $a_3=\frac\kappa{2000}$, and let $\delta_3$ be the number $\delta$ in Corollary~\ref{cor:closingmany} for the exponents $(a_3,B_0+10,D_0+10)$.
\item Let $T\ge2$ be an integer with $\frac2T<\delta_3$, and $L=3^T$. We choose integers
\begin{equation}\label{eq:hj}
 h'=h_1>h_2>\dots>h_T>h_{T+1}=r\qquad\text{with}\quad n^{-\delta_3}\le\frac{h_{j+1}}{h_j}=o(1)\quad(1\le j\le T),
\end{equation}
for instance by rounding a geometric progression; note that $h'/r$ lies between $n^{1/2}$ and $n$.
\end{enumerate}
In this list $\delta_0,\beta,\kappa$ are functions of the previous constants. The number $L$ is a constant: it does not depend on $n$, and none of the exponents depends on it. We have
\begin{equation}\label{eq:hierarchy}
 r\ll q\ll b\ll p\ll pg\ll H\ll h\ll m_0\ll n^{1-\kappa},
\end{equation}
where $x\ll y$ means that $x\le yn^{-c}$ for some fixed $c>0$. In particular $a_*/p\asymp n^{-\beta}$, $b\ge a_*/2$ and $h'=(1+o(1))h$. Table~\ref{tab:exponents} contains the numbers and the inequalities between the exponents which will be used.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.62\textwidth}l@{}}
\toprule
quantity & meaning & size\\\midrule
$q$ & half of the degree of the graph $Q$ to be absorbed & $\frac12n^{1-\delta_0}$\\
$b$ & degree of the backward graph $D^-$ & $n^{1-\delta_0/2-\beta}$\\
$p$ & number of colours of the first phase & $n^{1-\delta_0/2}$\\
$g$ & degree of a private support & $n^{\delta_0/8}$\\
$H$ & deterministic degree at the first decisive transition & $n^{1-\delta_0/4}$\\
$h$ & degree of the forward graph $D$ & $n^{1-4\kappa}$\\
$m_0$ & degree of the disjoint supports, before regularisation & $n^{1-2\kappa}$\\
$K$ & number of stages & $n^\kappa$\\
$r$ & number of the last cycles, and of the windows & $n^{\kappa/10}$\\\midrule
exponent & meaning & value\\\midrule
$a_0$ & dispersion of $W$ and of its restrictions to levels & \eqref{eq:a0}\\
$a_2$ & dispersion of the private sectors & $\delta_0/800$\\
$a_3$ & dispersion of the sectors at the decisive transitions & $\kappa/2000$\\\midrule
where & inequality & \\\midrule
Section~\ref{sec:absorption} & $\kappa<\beta/10$, $\ \beta<10^{-4}a_2$, $\ 2\kappa<a_2/2$, $\ \kappa<a_2/10$ & \\
Section~\ref{sec:placement} & $\kappa<a_0/1000$ (density of the levels $\ge n^{-a_0/1000}$) & \\
Section~\ref{sec:reserve} & $(1-2\kappa)+\kappa<1$ (exclusion classes) & \\
& $\min(\frac{a_0}{20},\frac\gamma{32})>a_2$ (private sectors) & \\
& $\min(\frac{a_0}{20},\frac\kappa{352},\frac\kappa8)\ge\frac\kappa{500}>a_3$ (free sectors) & \\
& $\frac{\delta_0}4-4\kappa>a_3$ (first decisive transition), $\ \kappa<\frac{a_0}{40}$ (short levels) & \\
Section~\ref{sec:architecture} & $\frac\kappa{10}>a_3$ (degrees at the decisive transitions) & \\
\bottomrule
\end{tabular}
\caption{The main quantities, up to constant factors, and the inequalities between the exponents.}\label{tab:exponents}
\end{table}

\subsection{The order of the levels}\label{ss:levels}
Let $K$ be an integer with $K\asymp n^\kappa$, odd in the case of one part and even in the case of two parts. There are $K$ \emph{stages}, in cyclic order. Each stage consists of $L$ levels, which are indexed by the \emph{words} $z=(z_1,\dots,z_T)\in\{0,1,2\}^T$. So there are $J=KL$ levels, and a level is a pair (stage, word). In the case of two parts the stages belong alternately to the left and
to the right part. Let $m$ be the least multiple of $30$ with $mJ\ge N$. The levels have $m$ vertices, with the following exceptions. In the case of one part, one level has only $m-t$ vertices, where $t=mJ-N$. In the case of two parts, two levels with the same word in consecutive stages have only $m-t$ vertices each, where $t=(mJ-N)/2$; this is an integer, since $J$ and $N$ are even. In both cases $t<30J=O(n^\kappa)$, and the sizes of the levels add up to the
number of vertices, in each part. If $t=0$, we still designate such levels and call them \emph{short}. The level with the same word before the short level or levels is called $X$, the one after them $Z$.

Among the $K$ transitions between consecutive stages we designate $T$ \emph{decisive transitions}, in the cyclic order $1,\dots,T$. A transition is a \emph{deterministic passage} from the levels of one stage to those of the next: at a transition which is not decisive the word is preserved, and at the $j$-th decisive transition the letter $z_j$ is replaced by $z_j+\varepsilon_j(z)$ modulo $3$, where
\[
 \varepsilon_j(z)=\begin{cases}-1&\text{if }z_{j+1}=\dots=z_T=0,\\+1&\text{otherwise,}\end{cases}
\]
while the other letters are preserved. For $j=T$ the condition is empty, so $\varepsilon_T=-1$.

\begin{lemma}[Order of the suffixes]\label{lem:suffix}
For $0\le u\le T$, the deterministic passages of one tour around the circle of stages, from any starting stage, induce on the $3^u$ words $(z_{T-u+1},\dots,z_T)$ a permutation with a single cycle.
\end{lemma}
\begin{proof}
The change of a letter depends only on the letters after it, so a tour induces a permutation of the suffixes of length $u$. Changing the starting stage replaces it by a conjugate permutation. So let the tour begin before the first decisive transition. For $u=0$ there is nothing to prove, and for $u=1$ the last letter decreases by $1$ in each tour. Suppose that the claim holds for some $u\ge1$. In $3^u$ tours the suffix of length $u$ takes each of its values once, at the time when the letter
before it changes, and it returns to its initial value. The sum of the changes of the letter before it is $(3^u-1)-1\equiv1$ modulo $3$. So one needs three times as many tours for the suffix of length $u+1$ to return.
\end{proof}

For $u=T$ this gives a cyclic order $V_1,\dots,V_J$ of all levels, in which each level is followed by its deterministic successor. This is the order used in Theorem~\ref{thm:absorption}. We choose the short levels, $X$ and $Z$ in a segment of transitions that are not decisive, and $V_1$ outside of this segment. Note that $J$ is odd in the case of one part and even in the case of two parts; in the latter case the parity of $i$ determines the part to which $V_i$ belongs.

Finally we designate $r$ disjoint \emph{windows}, each of which consists of $6\cdot314$ consecutive stages, far away from the decisive transitions and from the short levels. This is possible since $r=o(K)$. In the case of two parts each window begins with a stage in the left part. A window is divided into six \emph{phases} of $314$ stages, which also begin in the left part, because $314$ is even.

\subsection{Termination}\label{ss:termination}
We formulate the second phase as a statement about a regular oriented graph $D'$ on the levels, which will be the remainder of $D$ after the first phase. Its degree is $h'$. The $h'$ colours of the second phase are divided into \emph{groups} $S_1,\dots,S_T$ and $\Rlast$, with
\[
 \abs{S_j}=h_j-h_{j+1}\quad(1\le j\le T),\qquad\abs{\Rlast}=r .
\]
Two fixed colours of $S_T$ are called \emph{auxiliary}; for large $n$ this group has at least two elements, because $r=o(h_T)$ by \eqref{eq:hj}. The $r$ windows are assigned to the $r$ colours in $\Rlast$; the colour assigned to a window is the \emph{principal} colour of this window. A \emph{free arc} at the $j$-th decisive transition is an arc from a level with a word $z$ to a level with a word $z'$ in the next stage, such that
\[
 z'_j\ne z_j,\qquad z'_{i}=z_{i}\ \text{ for all }i>j;
\]
the letters before the $j$-th are arbitrary. In particular the arcs of the deterministic passage are of this kind.

\begin{proposition}[Termination]\label{prop:termination}
For large $n$ the following holds. Let $D'$ be an oriented graph on the vertices of all levels, with all in- and out-degrees equal to $h'$, whose arcs are partitioned as follows.
\begin{enumerate}[label=\textup{(\alph*)}]
\item At a transition that is neither decisive nor in the segment from $X$ to $Z$, and not between two stages of a window, the arcs form for each word an $h'$-regular bipartite graph between the two levels with this word. Between two consecutive stages of a window there are three designated perfect matchings between the vertices of the two stages, which preserve the last letter of the word, one for the principal and one for each auxiliary colour; the other arcs form for each word
an $(h'-3)$-regular graph. Moreover each window contains copies of $\Pat$ such that all switches permute only arcs of the three designated families of matchings, with the principal and the auxiliary colours as in Lemma~\ref{lem:commutator}. For each value of the last letter let $E$ be the set of the vertices with this last letter at the first stage of the window. The graph on $E$, in which the beginnings of any two principal paths are joined if some command transposes them, is connected.
\item In the segment from $X$ to $Z$ the arcs of $D'$ which belong to the word of $X$ are partitioned into $h'$ families of paths. The paths of one family start in $X$, end in $Z$, give a bijection from $X$ to $Z$, and cover each vertex of the short levels exactly once. Arcs from $X$ to $Z$ are allowed as paths. For the other words the transitions of this segment are as in \textup{(a)}.
\item At the $j$-th decisive transition the arcs are divided into a deterministic part, which is an $(h'-h_j)$-regular bipartite graph between any level and its deterministic successor, and a part of free arcs. For each suffix $(z_{j+1},\dots,z_T)$ the free arcs between the $3^j$ levels with this suffix in the two stages form an $h_j$-regular bipartite graph whose matrix, divided by $h_j$, is a sector with exponents $(a_3,B_0+10,D_0+10)$, uniformly.
\end{enumerate}
Then the arcs of $D'$ can be partitioned into $h'$ oriented Hamilton cycles.
\end{proposition}
\begin{proof}
All arcs of $D'$ lead from one stage to the next, except those from $X$ to $Z$. By the choice of the short levels and of the windows, these arcs do not pass over a decisive transition or over the first stage of a window. So a path along the arcs of $D'$ goes through each decisive transition, and meets the first stage of each window, exactly
once in every tour around the circle.

By K\"onig's theorem a regular bipartite graph is a union of disjoint perfect matchings. We use this to distribute the following arcs among the $h'$ colours. At the transitions as in (a) each colour gets one perfect matching between any two consecutive levels with the same word; in a window, the principal and the two auxiliary colours get the designated matchings, and the other $h'-3$ colours the rest. In the segment from $X$ to $Z$ each colour gets one family of paths. At the $j$-th decisive transition the
deterministic part is given to the colours in $S_1\cup\dots\cup S_{j-1}$, whose number is $h'-h_j$.

It remains to distribute the free parts. We treat the groups $S_1,\dots,S_T$ in this order. When we come to $S_j$, the arcs at all decisive transitions with a smaller number have been distributed completely, and the free part of the $j$-th decisive transition is still untouched. Consider a colour $c\in S_j$. It has perfect matchings at all transitions, except for the $j$-th decisive one. So its arcs form disjoint paths from the stage after this transition once around the circle to the stage before it, which
cover all vertices. We look at the letters after the $j$-th along such a path. They are not changed by free arcs at the decisive transitions $i<j$. At the decisive transitions $i>j$ the colour $c$ uses the deterministic part. In the windows it preserves the words, unless it is one of the auxiliary colours; but these belong to $S_T$, and for $j=T$ there is no letter after the $j$-th. So the path from a vertex in a level with a certain suffix $(z_{j+1},\dots,z_T)$ ends in a level whose suffix is given
by the permutation of Lemma~\ref{lem:suffix}, with $u=T-j$. It is a cyclic permutation of the $3^{T-j}$ suffixes. We name the columns of the free part, that is, the vertices after the transition, by the ends of their paths. If $j<T$, there are at least three suffixes, which are permuted cyclically. If $j=T$, there is only one suffix, but no arc of the free part joins the end of a path to its beginning: every free arc changes the last letter, while the path, which does not use the $T$-th decisive
transition, preserves it.

Hence Corollary~\ref{cor:closingmany} applies to the $3^{T-j}\le n$ blocks of the free part at the $j$-th decisive transition, with $u_0=h_j$ and $u=h_{j+1}$; the degrees are at least $r\ge n^{a_3}$. We remove $h_j-h_{j+1}$ perfect matchings, one for each colour of $S_j$, using in each step the renaming that belongs to this colour. Each colour in $S_j$ becomes a Hamilton cycle. The rest of the free part is regular of degree $h_{j+1}$. We decompose it into perfect matchings, and give them to the $h_{j+1}$ colours in
$S_{j+1}\cup\dots\cup S_T\cup\Rlast$, in any way. Then we go on with $S_{j+1}$.

At the end each colour in $\Rlast$ is a spanning union of oriented cycles, which go around the circle of stages. Consider one of these colours, its window, and the set $E'$ of all vertices of the first stage of this window. Let $P$ be the first return map to $E'$. Between two visits there is exactly one tour, which passes the $T$-th decisive transition once, and this is the only place where the last letter is changed. So $x$ and $P(x)$ have different last letters. In the graph on $E'$ that has an edge
between $x$ and $P(x)$, for all $x$, and an edge between any two vertices whose principal paths are transposed by some command, the vertices with a given last letter are connected to each other, by (a). Identify the vertices with the same last letter. We obtain a graph with three vertices without an isolated vertex. Such a graph is connected. By Lemma~\ref{lem:fusion} there is a setting of the commands of this window for which the colour has only one cycle. This changes only the matchings of the three
colours of this window. The auxiliary colours keep their first return maps, so they remain Hamilton cycles. As the windows are disjoint, we can do this for all colours in $\Rlast$ independently. The three colours together use the same arcs as before.
\end{proof}

In (a) the designated matchings of a window are only required to preserve the last letter of the word. For the principal colour one cannot ask for more. The commands transpose paths that pass through the same copy of $\Pat$, and in our construction all places of a copy have the same word. So if the principal matchings
preserved the whole word, the paths with a given last letter could not be connected with each other by the commands, as $T\ge2$. All colours that are neither principal nor auxiliary in a window preserve the word there.

\section{Placing the levels and the commutators}\label{sec:placement}

From now on $G$ is a graph that satisfies the hypotheses of Theorem~\ref{thm:criterion}, and we use the notation of Sections~\ref{sec:criterion} and~\ref{sec:architecture}.

\subsection{The basic sector and the random copy}\label{ss:basic}
We work with a sector $Y$ whose support consists of edges of $G$, and with a random embedding $\phi$ of $\Pat$ which takes only polynomially many values that contain a given vertex.

\emph{Low degree.} We take $Y=W$, whose positive entries are $1/n$, and the random map $\phi$ of \ref{G3}. As $\Pat$ is connected and has a fixed number of places, there are only polynomially many embeddings of $\Pat$ in $G$ that contain a given vertex.

\emph{High degree.} Here the degrees of $W$ and the number of values of $\phi$ may be too large, and we replace them by samples.

\begin{lemma}[Preparation in the regime of high degree]\label{lem:highdegree}
Let $d>\ell^{2\Theta}$. For large $n$ there is a doubly stochastic matrix $Y$, symmetric in the case of one part, whose support is contained in that of $W$, with the following properties: its positive entries are $(1+o(1))/n$, its gap is at least $n^{-1/200}$, and $\norm{Y_{S,S'}}\le n^{-2a_0}$ for $\abs S,\abs{S'}\le n^C$, for each $C$ and $n$ large in terms of $C$. Moreover there is a random embedding $\phi'$ of $\Pat$, uniformly distributed over a finite list of embeddings (with
repetitions), such that each vertex occurs in polynomially many elements of the list, and for all places $\zeta\ne\zeta'$ and vertices $x,y$
\begin{equation}\label{eq:sample}
 \Prob(\phi'(\zeta)=x)=\frac{1+O(n^{-2/5})}M,\qquad\Prob(\phi'(\zeta')=y\mid\phi'(\zeta)=x)\le n^{-2a_0},
\end{equation}
where in the first formula $x$ is a possible image of $\zeta$.
\end{lemma}
\begin{proof}
Keep each edge of $G$ independently with probability $n/d$, and give the weight $1/n$ to the edges that are kept. Let $Y_0$ be the resulting matrix. By Bernstein's inequality and its matrix version \cite[Theorem~1.4]{Tro12} we have
\[
 \abs{\deg_{Y_0}(x)-1}\le n^{-1/3}\ \text{ for all }x,\qquad\norm{Y_0-W}\le n^{-1/3}
\]
with probability $1-o(1)$. Indeed the contribution of one edge has norm at most $1/n$, the sum of the expected squares is a diagonal matrix with entries at most $1/n$, so the exponent is at least $cn^{1/3}$, and the logarithm of the dimension is at most $n^{1/1000}$. (In the case of two parts use the symmetric matrix with the blocks $Y_0,Y_0^\top$.) As the gap of $W$ is at least $n^{-1/1000}$, we get $\En_{Y_0}=(1+O(n^{-1/4}))\En_W$. If a set $U$ or its complement has $s$ places, where $s$ is the smaller number,
then $\En_{Y_0}(\1_U)\ge\frac14sn^{-1/1000}$, while the sum of $\sigma_x(1-\deg_{Y_0}(x))$ over $U$ is at most $sn^{-1/3}$ in absolute value. By Lemma~\ref{lem:cutflow} the degrees can be corrected by a relative change of the entries by $O(n^{-1/4})$. If there is one part, we take the mean of the resulting matrix and its transpose. The claims about $Y$ follow; for the norms use that $\norm{W_{S,S'}}\le n^{-8a_0}$.

Now draw $Mn^2$ independent copies of $\phi$ and let $\phi'$ be a random element of this list. For a place $\zeta$ and a possible image $x$, the expected number of copies with $\phi(\zeta)=x$ is $(1+O(n^{-1/2}))n^2$. By Chernoff's inequality the number is $(1+O(n^{-2/5}))n^2$, except with probability at most $\exp(-cn^{6/5})$. For $\zeta\ne\zeta'$ and vertices $x,y$ the expected number of copies with $\phi(\zeta)=x$, $\phi(\zeta')=y$ is at most $2n^{2-8a_0}$, and the number is at most $\frac12n^{2-2a_0}$, except with
probability at most $\exp(-cn^{2-2a_0})$. There are $O(N^2)$ such events, and $\log N\le n^{1/1000}$.
\end{proof}

In both regimes $Y$ is a sector with dispersion exponent $2a_0$, hence also with the smaller exponent $a_0$, and its positive entries are $\asymp1/n$. We write $\phi$ for the random embedding in both regimes. Then
\begin{equation}\label{eq:partner}
 \Prob(\phi(\zeta)=x)\le\frac2M,\qquad\Prob(\phi(\zeta')=y\mid\phi(\zeta)=x)\le n^{-2a_0}\quad(\zeta\ne\zeta').
\end{equation}
In the regime of low degree the first estimate follows from \ref{G4}(a): since $W$ is doubly stochastic, a flow $F$ with $\abs F\le\ell^{-\rho}W$ has a divergence of at most $\ell^{-\rho}$, so that $\abs{\beta_\zeta}\le\ell^{-\rho}\le1$. In the regime of high degree it follows from \eqref{eq:sample}. In the latter regime the edges of a copy need not be entries of $Y$. For the numbers $B_2,D_2$ in Theorem~\ref{thm:restriction} we can take $B_2=B_0$, $D_2=D_0$ in the low regime, and
\begin{equation}\label{eq:highexponents}
 B_2=\tfrac1{200},\qquad D_2=\tfrac1{100}
\end{equation}
in the high regime.

\subsection{Labels and quotas}\label{ss:labels}
Every vertex shall get one \emph{label}. The labels of a stage are the levels of this stage or, in the windows, certain subsets of the levels, as follows. Let a window be given. Each level of a stage of the window is divided into three \emph{lots}, and each lot into ten \emph{positions} $0,\dots,9$; so there are $30$ \emph{classes} (lot, position) with $m/30$ vertices each. The six phases of the window have the \emph{active} lots $1,2,3,1,2,3$, in this order; the first three phases are the \emph{first pass}, the last three
the \emph{second pass}.

In a phase with the active lot $i$ we want to have, for each word $z$, $m/30$ disjoint copies of $\Pat$, such that the stages of $\Pat$ are mapped to the $314$ stages of the phase, and all places of the copy lie in levels with the word $z$. At a common stage of $\Pat$ the ten places occupy the ten positions of the lot $i$, where the numbers of the positions are the numbers of the reference paths of the principal colour. The two other lots remain free there. At a separate stage the thirty places occupy the $30$ classes: the principal colour has the
lot $i$, with the positions as before, and each auxiliary colour has one of the other lots, with one place in each position. We fix these correspondences once and for all.

A \emph{type} consists of a window, a phase and a word; there are $6rL$ types. For each type and each place $\zeta$ of $\Pat$ we have a \emph{role}. So the labels are: the levels outside the windows, with the \emph{quota} $m$ or $m-t$; the classes which are not occupied by copies, with the quota $m/30$; and the roles, with the quota $m/30$. The first two kinds are called \emph{free labels}. In each part, the sum of the quotas is the number of vertices. After the placement, each label shall be given to a number of vertices equal to its quota, and the vertices with the
roles of one type shall form copies of $\Pat$.

\subsection{The restrictions}\label{ss:restrictions}
We list the restrictions of $Y$ (or of $Y^\top$, if in the case of two parts the first stage is in the right part) to which Theorem~\ref{thm:restriction} will be applied. In all of them the rows lie in one stage and the columns in another.
\begin{enumerate}[label=(R\arabic*)]
\item\label{R1} All pairs of levels in consecutive stages, with arbitrary words; and the pair $X,Z$.
\item\label{R2} In a window, for consecutive stages and a letter $e\in\{0,1,2\}$: all pairs $\mathcal U,\mathcal U'$ of sets of the same number of classes (lot, position), where the rows are all vertices of the first stage in a class of $\mathcal U$, in all levels whose word has the last letter $e$, and the columns are defined in the same way by $\mathcal U'$ in the second stage.
\end{enumerate}
A short level is completed by $t$ virtual places; these will be vertices of $G$ from other levels, see below. Then rows and columns always have the same number. The number of restrictions is polynomial. The nominal densities are between $\frac m{30M}$ and $\frac{Lm}M$; so they are $\asymp1/K$, where the constants may depend on $L$. Let $p_*$ be the smallest density. As $\kappa<a_0/1000$, we have $p_*\ge n^{-a_0/1000}$.

\begin{proposition}[Simultaneous placement]\label{prop:placement}
For large $n$ one can assign the labels to the vertices of $G$, such that all quotas are satisfied exactly and the vertices with the roles of each type form $m/30$ disjoint copies of $\Pat$ in $G$, and such that for all restrictions in \ref{R1} and \ref{R2} the conclusions of Theorem~\ref{thm:restriction} hold with $a_1=a_0$. In particular there is a sector $Z=(1+o(1))Y_S/p_0$ on the active places of each restriction, with positive entries $\asymp K/n$.

In the regime of low degree let $E_s$ be the set of the edges of all these copies between the stages $s$ and $s+1$, for a transition in a window. Then
\begin{equation}\label{eq:copyenergy}
 \En_{E_s}(g)=O(1/K)\,\En_Y(g)\qquad\text{for all }g\in U_{p_*/4}.
\end{equation}
\end{proposition}

\subsection{Proof: the random draw}
\step{Isolated candidates} A \emph{candidate} is a pair $\mathbf e$ consisting of a type and an embedding of $\Pat$ in the support of the law of $\phi$ (in the high regime, an element of the list); in the case of two parts all types begin on the left, so the parts are respected. If the embedding has the probability $\mu_{\mathbf e}$, let $\pi_{\mathbf e}=\frac m{30}\mu_{\mathbf e}$. The sum of these numbers over the candidates of one type is $m/30$. For vertices $x,y$ let
\[
 s(x,y)=\sum_{\mathbf e\ni x,y}\pi_{\mathbf e}.
\]
By \eqref{eq:partner}, $s(x,x)\le6rL\cdot8340\cdot\frac m{30}\cdot\frac2M=O(r/K)=o(1)$, and
\begin{equation}\label{eq:pairmass}
 s(x,y)=O(n^{-2a_0})\ \ (x\ne y),\qquad\sum_ys(x,y)=O(1).
\end{equation}

Two candidates are in \emph{conflict}, $\mathbf e\sim\mathbf f$, if they are different and have a common vertex. We \emph{propose} each candidate independently with a probability $\lambda_{\mathbf e}$, and \emph{keep} it if it is proposed and no candidate in conflict with it is proposed. We want that it is kept with probability exactly $\pi_{\mathbf e}$, that is,
\begin{equation}\label{eq:isolation}
 \lambda_{\mathbf e}=\pi_{\mathbf e}\prod_{\mathbf f\sim\mathbf e}(1-\lambda_{\mathbf f})^{-1}.
\end{equation}
The iteration of this formula, starting with $\lambda=\pi$, is increasing and stays in $[\pi,2\pi]$, because $\sum_{\mathbf f\sim\mathbf e}\pi_{\mathbf f}\le8340\max_xs(x,x)=o(1)$. Its limit is a solution. The kept candidates are disjoint. Their vertices get the corresponding roles. Every other vertex gets a free label of its part, with a probability proportional to the quota; for this purpose we draw such a label independently for each vertex in advance, and use it if the vertex is not in a kept copy. All dependencies are polynomial.

\step{Expectations} Let $u=\frac m{30M}$. A vertex $x$ gets the role of the place $\zeta$ for a given type with the probability $u(1+\beta_\zeta(x))$, if $x$ is a possible image of $\zeta$; here $\beta_\zeta$ is the function in \ref{G4} for the law of $\phi$. Consider one part of $G$, or all vertices if there is only one. Let $\mathcal L$ be the set of the roles in this part. The sum of the quotas of the free labels is $M(1-u\abs{\mathcal L})$. So a free label with quota $\mathbf q$ is given to $x$ with the probability
\[
 \frac{\mathbf q}{M(1-u\abs{\mathcal L})}\Bigl(1-u\sum_{\zeta\in\mathcal L}(1+\beta_\zeta(x))\Bigr).
\]
Consider the event that the label of $x$ belongs to a set $\mathcal U$ of labels, whose quotas have the sum $\mathbf q(\mathcal U)$, and let $l$ be the sum of the quotas of the free labels in $\mathcal U$ divided by the sum for all free labels. The formulas show that this event has the probability
\begin{equation}\label{eq:labelmean}
 \frac{\mathbf q(\mathcal U)}M+\sum_{\zeta\in\mathcal L}u\bigl(\1_{\zeta\in\mathcal U}-l\bigr)\beta_\zeta(x).
\end{equation}
The coefficients satisfy $\sum_\zeta u\abs{\1_{\zeta\in\mathcal U}-l}\le u\abs{\mathcal L}=o(1)$.

This gives \ref{M1} for each restriction, where $p_0$ is the sum of the quotas divided by $M$, with the quota $m$ instead of $m-t$ for a short level. The error from this replacement is $t/M$, which is negligible. In the low regime we multiply \eqref{eq:labelmean} by $\sigma_x$, and use the flows in \ref{G4}(a) for the rows and for the columns; as $\ell^{-\rho}\le n^{-8a_0}$, the sum is a flow $F_0$ with $\abs{F_0}\le n^{-a_0}Y$, and $\norm{r_0}_\infty$ is negligible. If the first stage is on the right, use the transposed flows. In
the high regime we take $F_0=0$. By \eqref{eq:sample} the error is $O(n^{-2/5})\le n^{-A}$ with $A=\frac13$, and
\[
 \tfrac13>\tfrac1{200}+\tfrac1{100}+2a_0=B_2+D_2+2a_1 .
\]

\step{Correlations} Let $x\ne y$. We compare the joint law of the labels of $x$ and $y$ with the product of their laws. Two disjoint candidates $\mathbf e,\mathbf f$ are both kept with the probability
\[
 \lambda_{\mathbf e}\lambda_{\mathbf f}\prod_{\mathbf g\sim\mathbf e\text{ or }\mathbf g\sim\mathbf f}(1-\lambda_{\mathbf g})=\pi_{\mathbf e}\pi_{\mathbf f}\prod_{\mathbf g\sim\mathbf e,\ \mathbf g\sim\mathbf f}(1-\lambda_{\mathbf g})^{-1}=\bigl(1+O(n^{-2a_0})\bigr)\pi_{\mathbf e}\pi_{\mathbf f},
\]
because each $\mathbf g$ in the last product contains a vertex of $\mathbf e$ and a different vertex of $\mathbf f$, so that the sum of $\lambda_{\mathbf g}$ is $O(n^{-2a_0})$ by \eqref{eq:pairmass}. The probability that $x$ and $y$ lie in the same kept candidate is at most $s(x,y)=O(n^{-2a_0})$. In the product of the two laws, the pairs of candidates $\mathbf e\ni x$, $\mathbf f\ni y$ which have a common vertex or are equal contribute at most
\[
 \sum_vs(x,v)s(y,v)\le s(x,x)s(x,y)+s(x,y)s(y,y)+\max_{v\ne x}s(x,v)\sum_vs(y,v)=O(n^{-2a_0}).
\]
So for all sets $\mathcal U,\mathcal U'$ of roles, the probability that $x$ has a role in $\mathcal U$ and $y$ has a role in $\mathcal U'$ differs from the product of the two probabilities by $O(n^{-2a_0})$. By taking complements we may include the event that $x$, or $y$, or both, are not in a kept copy. Given that, the free labels are independent. Hence the same estimate holds for arbitrary sets of labels. By \eqref{eq:labelmean} the individual probabilities are $p_0+O(n^{-a_0})$. This gives \ref{M2} with $a_1=a_0$. Here two places which are
adjacent in $Y$ or have a common neighbour are always different vertices of $G$; that $x$ occurs both as a row and as a column does not matter.

\step{Degrees} We verify \ref{M3} by Lemma~\ref{lem:moments}, for a place and its neighbours. Let $\mu>0$ be small, and let $\Good$ be the event that at most $n^\mu$ proposed candidates contain any given vertex in a certain set of polynomial size, which contains all vertices relevant for these indicators. As the expected number is $o(1)$, $\Prob(\Good^c)\le\exp(-n^{\mu/2})$. If the decision about one candidate $\mathbf e$ is changed, then besides $\mathbf e$ only proposed candidates in conflict with $\mathbf e$ can change their status; those among them which are kept when $\mathbf e$ is not proposed are disjoint
and meet $\mathbf e$, so there are at most $8340$ of them. Thus the number of labels that change is bounded by a constant. This is condition (i) of the lemma. For (ii) let $x$ be a vertex. Its label can change, first, by a change of a candidate that contains $x$. The sum of the conditional probabilities is at most $n^\mu$ for the proposed candidates, plus $\sum_{\mathbf e\ni x}\lambda_{\mathbf e}=o(1)$ for the others. Secondly it can change by a change of a candidate in conflict with a proposed candidate $\mathbf f\ni x$. There are at most $n^\mu$ such $\mathbf f$, and for each of its
$8340$ vertices we have the same bound. Thirdly, the free label of $x$ contributes at most $1$. So the sum is at most $O(n^{2\mu}+1)\le n^{a_0/20}$, if $\mu$ is small. Since the sum of the squares of the numbers $P_{xy}$ is at most $n^{-a_0}$, \ref{M3} follows with Markov's inequality for the $\nu$-th moment, $\nu\asymp n^{\rho_2}$, exactly as in Section~\ref{ss:absorbdraw}.

\step{The final outcome} We impose the tests of Theorem~\ref{thm:restriction} for all restrictions. Then we consider the edges of the copies in the low regime. Let $g\in U_{p_*/4}$ be centred, on the places of $Y$. Each kept candidate contributes the sum of $(g_x-g_y)^2$ over its edges $xy$ between the stages $s$ and $s+1$, where $x$ is regarded as a row and $y$ as a column, or conversely if in the case of two parts the stage $s$ is on the right. The expectation of the sum is, by \ref{G4}(a), at most
\[
 L\cdot8340^2\cdot\frac m{30}\cdot\frac{C_1}{Md}\sum_{(x,y):\,W_{xy}>0}(g_x-g_y)^2=O\Bigl(\frac mM\Bigr)\En_W(g)=O\Bigl(\frac1K\Bigr)\En_Y(g).
\]
By Lemma~\ref{lem:slowforms} the final outcome satisfies \eqref{eq:copyenergy} for all $s$, except with negligible probability; the set $\Omega_i$ for a candidate consists of the places of its vertices.

\subsection{Proof: exact quotas}
Let $j_0$ be the radius of Theorem~\ref{thm:restriction} for $a_1=a_0$ and $B_2,D_2$. If necessary, we make it larger, such that \eqref{eq:slow} with $j=j_0$, $\theta=p_*/4$ and any set $\Omega$ as in \eqref{eq:spread} gives $\sum_{x\in\Omega}g_x^2\le n^{-1}\En_Y(g)$; this is what was shown in Section~\ref{sec:restriction}. Let $j_1=2j_0+4$. By \eqref{eq:counts} there is, for every fixed $A'$, a final outcome with the properties obtained so far such that the number of the kept candidates of each type and the number of the vertices with each free label
differ from their expected values by at most $Nn^{-A'}$. These expected values are exactly the quotas: the expected number of kept candidates of each type is $m/30$; hence the expected number of vertices of a part that are not in kept copies is the sum of the quotas of its free labels, and the free labels are distributed proportionally to their quotas. We take $A'$ so large that $Nn^{-A'}$, multiplied by the number of the labels, by the maximal number of vertices of a ball of radius $2j_1$, and by any constant depending on
$\Pat$, is $o(m)$. This is possible since $m\asymp N/K$, and since $j_1$ does not depend on $A'$.

Now we change the outcome at few places. All changes are made such that the sets of vertices of two different changes have distance larger than $j_1$ in the graph of the support of $Y$. For a copy of $\Pat$ this concerns the whole set of its vertices; in the regime of high degree these may be far away from each other.
\begin{enumerate}[label=(\arabic*)]
\item If a type has too many copies, delete some of them. There are at least $\frac m{60}$ disjoint copies to choose from, and only $o(m)$ vertices are excluded by previous changes. Give arbitrary free labels of the right part to the vertices which become vacant.
\item If a type has too few copies, add some. All copies together occupy $O(rN/K)=o(N)$ vertices. The random embedding $\phi$ meets a given set of $o(N)$ vertices with probability $o(1)$, by \eqref{eq:partner}. So there is an embedding that avoids all copies and the neighbourhoods of all previous changes.
\item Now the roles satisfy their quotas. In each part the numbers of the free labels have the correct sum, and their total deviation is $o(m)$, also after multiplication by the size of the balls. Correct them by changing the label of one vertex after another. Each free label that occurs too often is available at $cm$ vertices, with some constant $c>0$, of which $o(m)$ are excluded.
\end{enumerate}
\step{Virtual places} For each short level choose $t$ further vertices of the same part, in levels that belong to neither the stage of a short level, $X$ or $Z$ nor to a neighbouring stage; for two short levels choose disjoint sets. In all restrictions that contain a short level, these vertices are declared active as well. So the number of active vertices is $m$ on both sides, and a restriction never contains a vertex twice.

In each ball of radius $j_0$ the set of the changed places has at most $8340+2t\le n^{a_0/10}$ elements. Therefore Theorem~\ref{thm:restriction} applies to all restrictions, with the final sets. The entries of the sector $Z$ in part (iv) are $(1+o(1))Y_{xy}/p_0\asymp K/n$. In the low regime $\En_{E_s}(g)$ changes by at most a constant times $\sum_{x\in\Omega}g_x^2$, where $\Omega$ is the set of the changed places. By the choice of $j_0$ this is $O(n^{-1})\En_Y(g)$, and \eqref{eq:copyenergy} remains true. This proves Proposition~\ref{prop:placement}. \qed

\subsection{Deleting reserved edges}\label{ss:deleting}
Let $M'$ be a graph between the stages $s,s+1$ with bounded degree, of one of the following kinds: the set of the edges of all copies of $\Pat$ between these stages; or a perfect matching which is thin in one of the sectors belonging to the restrictions between these stages; or a union of a bounded number of such graphs. We claim that we can delete the edges of $M'$ from each of the sectors belonging to the restrictions between the two stages, and restore the degrees by a relative change of the other entries by $o(1)$.

In the low regime \eqref{eq:copyenergy} and Corollary~\ref{cor:transfer}(i) show that $\En_{M'}(g)\le Cp_*\En_Y(g)$ for $g\in U_{p_*/4}$, as $p_*\asymp1/K$. By Corollary~\ref{cor:transfer}(ii) and the remark after it, the deletion costs a relative energy $O(K/n)$. In the high regime we argue directly: by Theorem~\ref{thm:restriction}(i) with \eqref{eq:highexponents}, the gap of each of these sectors is at least $n^{-1/50}$, so that $\En_{M'}(f)\le C\min_c\sum_x(f_x-c)^2\le Cn^{1/50}\En_Z(f)$. The entries of $Z$ are $O(K/n)$, so the deletion of those
entries that belong to $M'$ costs a relative energy $O(n^{1/50}K/n)=o(1)$. In both cases Corollary~\ref{cor:deletion} applies. A matching that is thin in the new sector is thin in the old one.

\subsection{From single commutators to a connected system}

\begin{proposition}[Three matchings in the windows]\label{prop:network}
In the situation of Proposition~\ref{prop:placement} one can choose, between any two consecutive stages of a window, three disjoint perfect matchings of edges of $G$ between these stages, which contain all edges of the copies of $\Pat$ between these stages, for the principal and the two auxiliary colours, such that the condition on the windows in Proposition~\ref{prop:termination}\textup{(a)} is satisfied. For any two levels in these stages, there is a sector whose support consists of edges of $G$ between these levels
that do not belong to the three matchings, with positive entries $\asymp K/n$ and dispersion exponent $\frac{a_0}3$, and with gap at least $n^{-B_0-3}$.
\end{proposition}
\begin{proof}
Fix a window and a last letter $e$, and consider only the levels whose words have the last letter $e$. We define the matchings for the reference setting of all commands. The edges of the copies are given. The rest consists of matchings in the sectors for the restrictions \ref{R2}. There are three kinds of transitions.

\step{Transitions inside a phase} Let $i$ be the active lot. The edges of the principal colour in the copies form a bijection of the lot $i$ in the first stage to the lot $i$ in the second one, which preserves the position. For the principal colour we add a matching for each of the $20$ classes (lot, position) outside the lot $i$, from this class to the same class. For an auxiliary colour, the copies use one entire lot in each of the two stages, not necessarily the same one. We add one matching from the union of the two other lots in the first stage to the
union of the two other lots in the second one.

\step{Transitions between two phases of the same pass} There are no edges of copies. For the principal colour we choose a matching from each of the $30$ classes to the same class. For an auxiliary colour we choose one matching between the two whole stages (for the last letter $e$).

\step{The junction, between the third and the fourth phase} For an auxiliary colour we proceed as before. For the principal colour, we require only that the position is preserved: for each position we choose a matching between the unions of the three classes with this position. For the positions $0$ and $1$ they will be chosen in a special way. The matchings at the junction are chosen after those at all other transitions.

\step{The order of the choices} For each transition we proceed in the following order.
\begin{enumerate}[label=(\arabic*)]
\item Delete the edges of all copies of $\Pat$, for all three colours, from all sectors between the two stages. The set of these edges does not depend on the setting.
\item Choose the matchings of the principal colour, at most $30$ of them, in sectors with disjoint sets of places. Delete them from all sectors.
\item Choose the matching of the first auxiliary colour. Delete it from all sectors.
\item Choose the matching of the second auxiliary colour. Delete it from all sectors, including those for the pairs of levels in \ref{R1}.
\end{enumerate}
In each step the matchings are thin; they exist by \ref{V4}, or by \ref{V1} at the junction. By Section~\ref{ss:deleting}, all these deletions are possible, and the sectors are changed only by factors $1+o(1)$. The errors of the successive steps do not accumulate: in each step we start again from the original sector of Theorem~\ref{thm:restriction} and delete the union of all edges reserved so far. This is a union of a bounded number of graphs as in Section~\ref{ss:deleting}, and the constant in the definition of a thin matching depends only on the exponents, not on the previous steps. So the three matchings are disjoint, and the last sentence of the proposition follows from Theorem~\ref{thm:restriction}, since the gap in \ref{R1} is at least $cp_*n^{-B_0}(1-o(1))$.

\step{The junction for the principal colour} In the reference setting, along the first pass each path of the principal colour stays in the same class (lot, position). In the phase of its lot it runs through exactly one copy of $\Pat$, on the wire whose number is its position. So the paths through the first pass are partitioned into \emph{packets} of ten: the packets correspond to the copies in the first three phases, and each packet contains one path in each position. The same holds for the second pass. Let $\mathcal S_1,\mathcal S_2$ be the sets of the packets of the
first and the second pass; both have $\frac1{10}\cdot\frac{mL}3$ elements. For each position $w$, the vertices in this position at the last stage before the junction correspond to the elements of $\mathcal S_1$, and those at the first stage after the junction to the elements of $\mathcal S_2$. So we can regard the sector for the position $0$ as a matrix with rows $\mathcal S_1$ and columns $\mathcal S_2$, and the transpose of the sector for the position $1$ as a matrix with rows $\mathcal S_2$ and columns $\mathcal S_1$. By \ref{V1} with the two classes
$\mathcal S_1,\mathcal S_2$ there is a Hamilton cycle on $\mathcal S_1\cup\mathcal S_2$ that consists of a thin matching in the first and a thin matching in the second matrix. These are our matchings for the positions $0$ and $1$. The other eight positions are treated as usual.

\step{Verification} The principal paths through the whole window, for the last letter $e$, correspond to their first vertices. The commands of a copy transpose the wires $0$ and $s$, $1\le s\le9$. So the ten paths of a packet, in the first or in the second pass, are connected with each other in the graph of Proposition~\ref{prop:termination}(a). A path which joins the packet $\mathbf s_1\in\mathcal S_1$ to $\mathbf s_2\in\mathcal S_2$ belongs to both packets. By the choice for the positions $0$ and $1$ all packets are linked in this way in a cycle. Hence the graph is
connected. The paths of an auxiliary colour run through each copy from its first to its last stage on the ten wires of this colour. By Lemma~\ref{lem:commutator}(iii) their ends do not depend on the setting. By Lemma~\ref{lem:commutator}(ii) the three colours use the same places in all settings, so they always give perfect matchings between consecutive stages. Finally, all matchings preserve the last letter.
\end{proof}

\section{Construction of the reserve}\label{sec:reserve}

In this section we prove Theorem~\ref{thm:reserve}, with the constants of Section~\ref{ss:exponents}. We start with the levels, the copies of $\Pat$, and the three matchings between any two consecutive stages of a window that are provided by Propositions~\ref{prop:placement} and~\ref{prop:network}. The arcs of these matchings, oriented towards the next stage, belong to $D$. We call them \emph{designated}. For the moment all levels have the size $m$, with the virtual places.

\subsection{Disjoint supports}
\step{The sectors} By Propositions~\ref{prop:placement} and~\ref{prop:network} there is, for any two levels in consecutive stages, a sector whose support does not contain designated edges. We consider the following \emph{demands}.
\begin{enumerate}[label=(\arabic*)]
\item For each level and its deterministic successor: this sector, for arcs of $D$; and once more this sector, transposed, for arcs of $D^-$ in the opposite direction.
\item For the $j$-th decisive transition and each suffix $(z_{j+1},\dots,z_T)$: a sector for the free arcs, whose rows and columns are the vertices in the $3^j$ levels with this suffix in the two stages. Its block for a pair of words $z,z'$ is the sector for these two levels, divided by $2\cdot3^{j-1}$, if $z'_j\ne z_j$, and $0$ if $z_j'=z_j$.
\end{enumerate}
We check that the matrix $Y$ in (2) is a sector. For each word $z$ there are $2\cdot3^{j-1}$ words $z'$ with the same suffix and $z_j'\ne z_j$, and conversely; so $Y$ is doubly stochastic. Both $Y$ and $Y^\top$ map functions that are constant on each level to such functions, and functions whose sum is $0$ on each level to such functions. On the first space, $Y$ acts as the tensor product of the matrix with all entries $3^{-(j-1)}$, for the letters before the $j$-th, and the $3\times3$ matrix with $0$ on the
diagonal and $\frac12$ elsewhere; the singular values are $1$, $\frac12$ and $0$, and $1$ is simple. On the second space, if the second singular values of all blocks are at most $1-\lambda$, the norm of $Y$ is at most $1-\lambda$, because the matrix of the numbers $\frac1{2\cdot3^{j-1}}\1[z'_j\ne z_j]$ has norm $1$. So the gap of $Y$ is at least $\min(\lambda,\frac12)$. In the same way norms of small submatrices are bounded by the maximum over the blocks.

So all demands are uniform sectors with dispersion exponent $\frac{a_0}3$, gap at least $n^{-B_0-3}$ and positive entries $\asymp K/n$, where the constants may depend on $L$.

\step{Making them disjoint} We apply Theorem~\ref{thm:sparsification} to all demands, with the parameter $m_0\ge n^{1/2}$. An exclusion class consists of all entries, in all demands, that correspond to the same physical edge of $G$, in any direction. The rows and columns of a demand are disjoint sets of vertices, since they belong to different stages, and virtual places are vertices from levels which are far away. So every demand contains a physical edge at most once. A vertex occurs in its own level, and perhaps as a virtual place in one short level. So a
physical edge occurs in at most four pairs of levels, and for each pair there is a bounded number of demands. Hence the sum in \eqref{eq:exclusion} is $O(m_0K/n)=O(n^{-\kappa})$.

We obtain for each demand a sector $Y_0$ on the chosen entries, whose positive entries are $(1+o(1))/m_0$. All these supports are disjoint as sets of physical edges. The dispersion exponent is $\min(\frac{a_0}6,\frac1{32})\ge\frac{a_0}{10}$ and the gap is at least $n^{-B_0-4}$.

\subsection{Regular subgraphs}\label{ss:regular}
In the supports for $D^-$ we shall choose regular graphs of degree $b$. For $D$, the degrees are given in Table~\ref{tab:degrees}. Transitions between a window and the stages outside are ordinary.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lccc@{}}
\toprule
transition&designated&deterministic&free\\\midrule
ordinary (not decisive, not inside a window)&$0$&$h$&$0$\\
inside a window&$3$&$h-3$&$0$\\
first decisive transition&$0$&$H$&$h-H$\\
$j$-th decisive transition, $2\le j\le T$&$0$&$h-h_j$&$h_j$\\
\bottomrule
\end{tabular}
\caption{The degrees of $D$ at the transitions. The segment of the short levels is treated separately.}\label{tab:degrees}
\end{table}

\step{Free parts} For a free demand let $u=h-H$ or $u=h_j$ be the degree in the table. We apply Corollary~\ref{cor:regular} to $Y_0$ and $u$. We have $u\ge r\ge n^{\kappa/11}$ and $u\max Y_0=O(h/m_0)\le n^{-\kappa}$. So we get a $u$-regular graph whose matrix divided by $u$ is a sector with gap at least $n^{-B_0-5}$ and dispersion exponent
\[
 \min\Bigl(\frac{a_0}{20},\frac\kappa{352},\frac\kappa8\Bigr)\ge\frac\kappa{500}.
\]

\step{Private sectors} Let $Y_0$ be the sector for a deterministic demand of $D$. We apply Theorem~\ref{thm:sparsification} to $p$ copies of $Y_0$ with the parameter $g=\lfloor n^\gamma\rfloor\ge n^{\gamma/2}$, where an exclusion class consists of the $p$ copies of the same entry. This is possible since $pg\max Y_0=O(pg/m_0)=o(1)$. We obtain $p$ sectors with disjoint supports, one for each colour of the first phase. Their dispersion exponent is $\min(\frac{a_0}{20},\frac\gamma{32})>a_2$, their positive entries are
$(1+o(1))/g$, and their gap is at least $n^{-B_0-5}$. These are the private sectors. Let $E$ be the union of their supports. By \eqref{eq:thin2}
\begin{equation}\label{eq:mandatory}
 \En_E\le2pg\,\En_{Y_0}.
\end{equation}

\step{Deterministic parts} Let $u$ be the degree in the column ``deterministic'' of Table~\ref{tab:degrees}. By \eqref{eq:hj} and \eqref{eq:hierarchy}, $u\ge H$. We apply Lemma~\ref{lem:integral} to $F=uY_0$ and $E$. We have $u\max Y_0=o(1)$, and $\En_E\le(2pg/u)\En_F=o(1)\En_F$ because $pg\ll H$. This gives a $u$-regular graph which contains all private supports. For $D^-$ we apply the same lemma with $u=b$ and $E=\emptyset$.

\subsection{The short levels}\label{ss:shortlevels}
If $t=0$, there are no virtual places and no skips, and the transitions at the short levels are treated like all others. Let $t\ge1$; now we remove the virtual places. By Proposition~\ref{prop:placement} there is a sector for the pair $X,Z$, and hence a perfect matching between $X$ and $Z$. We choose $(h+b)t$ of its edges, which is possible since $m$ is larger than every power of $n$. We orient $ht$ of them from $X$ to $Z$; they belong to $D$, and are called \emph{skips}. The other $bt$ are oriented from $Z$ to $X$ and belong to $D^-$. None of these edges occurs elsewhere between real places, because the stages of $X$ and $Z$ are not consecutive.

Consider the passage from $X$ to the first short level, with the sector $Y_0$ of the demand for $D$, whose columns are the $m-t$ real and the $t$ virtual places. We apply Lemma~\ref{lem:short}, with the dispersion exponent $\frac{a_0}{10}$. It gives a set of entries of $Y_0$ between $X$ and the real places which has degree $h$ at all columns, degree $h-1$ at the $ht$ vertices of $X$ where skips begin, and degree $h$ at the other vertices of $X$, and which contains all entries of $E$ between real places. The hypotheses hold, since $t=O(n^\kappa)\le n^{a_0/40}$, and
$\En_E=O(pg)\En_{Y_0}=o(h)\En_{Y_0}$. For the passage from the last short level to $Z$ we exchange the roles of rows and columns: the degree is $h$, except at the $ht$ vertices of $Z$ where skips end; there it is $h-1$. If there are two short levels, we use the last part of the lemma for the passage between them. For $D^-$ we argue in the same way, with $b$ instead of $h$ and $E=\emptyset$.

Now $D$ and $D^-$ are defined. $D$ has all in- and out-degrees equal to $h$, $D^-$ has all in- and out-degrees equal to $b$, no physical edge is used twice, and no virtual place is involved.

\subsection{The remaining graph}
We prove part (i) of Theorem~\ref{thm:reserve}. Let $E_D$ be the block of the edges of $D\cup D^-$ in the block of $G$, as a $0$-$1$ matrix. All its degrees are $\Delta=2h+2b=o(n^{1-\kappa})$. The block of $G_0$ is $dW-E_D$. We claim that
\begin{equation}\label{eq:reservecost}
 \En_{E_D}=o(d)\,\En_W .
\end{equation}

In the regime of high degree, $\En_{E_D}(f)\le2\Delta\norm f_2^2\le2\Delta n^{1/1000}\En_W(f)$ for centred $f$, and $d>n^2$.

In the regime of low degree, $Y=W$ and $d=n$. Let $f=g+v$ with $g\in U_{1/2}$ and $v\perp U_{1/2}$. By \eqref{eq:fast} we have $\En_{E_D}(v)\le2\Delta\norm v_2^2\le4\Delta\En_W(v)$. For $g$ we use that all edges of $D\cup D^-$ join levels in consecutive stages, or $X$ and $Z$. So $E_D$ is contained in the union of the restrictions of $dW$ to the pairs of levels in \ref{R1}, in both directions. By Theorem~\ref{thm:restriction}(ii) each of them has on $U_{1/2}\subset U_{p_*/4}$ the energy $O(dK^{-2})\En_W(g)$. There are $O(K)$ of them, as $L$ is a constant.
(In the case of one part the transposed pairs are obtained by exchanging the values of $g$ on the row and on the column of each vertex; since $W$ is symmetric, this preserves $\En_W$ and $U_{1/2}$.) Hence $\En_{E_D}(g)=O(d/K)\En_W(g)$. As $\En_{E_D}(g+v)\le2\En_{E_D}(g)+2\En_{E_D}(v)$ and $\En_W(g+v)=\En_W(g)+\En_W(v)$, this proves \eqref{eq:reservecost}.

Since $d_0=(1-o(1))d$, it follows that $W_0=(dW-E_D)/d_0$ satisfies $\En_{W_0}\ge(1-o(1))\En_W$. Moreover $W_0\le(d/d_0)W$ entrywise. This proves (i).

\subsection{The absorption property}
We prove part (ii). Let $Q$ be a balanced orientation of a $2q$-regular subgraph of $G_0$, and $F=Q\cup D^-$. This is an oriented graph with all in- and out-degrees equal to $a_*=q+b$. We verify the hypotheses of Theorem~\ref{thm:absorption} for the levels in the order $V_1,\dots,V_J$ of Section~\ref{ss:levels}. In every passage from $V_i$ to $V_{i+1}$ the graph $D^-$ contains at least $b(m-t)\ge\frac12bm$ arcs from $V_{i+1}$ to $V_i$; this is also true for the passages at the short levels, if we do not count the arcs from $Z$ to $X$. In the case of two parts $J$ is even,
$F$ is bipartite, and the two parts have the same size. We choose $(p-a_*)t$ of the $ht$ skips in $D$ for hypothesis (b). The private sectors are those constructed above, for the deterministic passages; their supports between real places are contained in $D$. The inequalities between the exponents are in Table~\ref{tab:exponents}; and $p\ge n^{1/2}$.

So there are $p$ Hamilton cycles that contain all arcs of $Q\cup D^-$. The other arcs in these cycles are in $D$. At each vertex the $p$ cycles use $p-a_*$ outgoing and $p-a_*$ incoming arcs of $D$. All these arcs are chosen skips or belong to private supports, hence to the deterministic parts. The free parts and the designated matchings have not been touched. Let $D'$ be the graph of the remaining arcs of $D$. All its in- and out-degrees are $h-(p-a_*)=h'$. We verify the hypotheses of Proposition~\ref{prop:termination}.

(a) At an ordinary transition, all outgoing arcs of $D$ from a level lead to its successor. So the remaining bipartite graph between the two levels is $h'$-regular, and between two stages of a window the arcs that are not designated form $(h'-3)$-regular graphs. The property of the designated matchings is Proposition~\ref{prop:network}.

(b) If $t=0$, combine perfect matchings between consecutive levels. Let $t\ge1$, and consider the short levels. The remaining number of skips is $ht-(p-a_*)t=h't$. Let $\Sigma,\Sigma'$ be the first and the last short level, which may be equal. Consider the bipartite graph with rows $X\sqcup\Sigma'$ and columns $\Sigma\sqcup Z$, whose edges are the remaining arcs from $X$ to $\Sigma$, from $\Sigma'$ to $Z$, and the remaining skips from $X$ to $Z$. If $\Sigma=\Sigma'$, its vertices occur once as rows and once as columns. The graph is $h'$-regular. By K\"onig's theorem it is a union of $h'$ perfect matchings. In each of them the
$m-t$ vertices of $\Sigma$ are matched with vertices of $X$, so exactly $t$ vertices of $X$ are matched with vertices of $Z$. If $\Sigma\ne\Sigma'$, the arcs from $\Sigma$ to $\Sigma'$ also form an $h'$-regular bipartite graph, and we combine each of the matchings above with one of its perfect matchings. This gives the $h'$ families of paths.

(c) At the $j$-th decisive transition with $j\ge2$ the deterministic part has the degree $h-h_j-(p-a_*)=h'-h_j$, and the free part is $h_j$-regular; divided by $h_j$ it is a sector with exponents better than $(a_3,B_0+10,D_0+10)$. At the first decisive transition we declare \emph{all} remaining arcs to be free; this is allowed, because the deterministic passage changes the first letter and preserves the others. The degree is $(h-H)+H-(p-a_*)=h'=h_1$. The matrix, divided by $h'$, is the sum of $\frac{h-H}{h'}$ times the sector of the free part, and
of a matrix with norm at most $\frac H{h'}=O(n^{-\delta_0/4+4\kappa})$. The first summand guarantees the gap. The dispersion exponent is at least $a_3$, because $\frac\kappa{500}>a_3$ and $\frac{\delta_0}4-4\kappa>a_3$. All these estimates are uniform; they do not depend on $Q$ or on the choice of the $p$ cycles.

So Proposition~\ref{prop:termination} gives $h'$ further Hamilton cycles, and together we have $p+h'=q+b+h$. This proves Theorem~\ref{thm:reserve}. \qed

\section{Extraction of most cycles, and counting}\label{sec:extraction}

In this section we deduce Theorem~\ref{thm:criterion} from Theorem~\ref{thm:reserve}. Let $D,D^-$ be a reserve in $G$, and $G_0=G\setminus(D\cup D^-)$, of degree $d_0=d-2h-2b$.

\subsection{Parity}\label{ss:parity}
If $d$ is odd, so is $d_0$, and $N$ is even. By Theorem~\ref{thm:reserve}(i) the normalised block of $G_0$ is a weak sector with exponents $(4a_0,B_0+1,D_0)$. By Theorem~\ref{thm:law}, applied as in the proof of Corollary~\ref{cor:peelgraph}, $G_0$ has a Hamilton cycle whose block has an energy of at most $2\Csh\En_{W_0}$. Every second edge of this cycle forms a perfect matching of $G_0$, whose energy is not larger. We put it aside once and for all, and remove it
from $G_0$. This costs a relative energy $O(1/d_0)$. If $d$ is even we remove nothing. In both cases let $G_1$ be the resulting graph and $d_1$ its degree, which is even, and $W_1$ its normalised block. It is a weak sector with dispersion exponent $a_0$ and exponents $B_0+3,D_0+3$. More precisely, in the regime of high degree its gap is at least $\frac14n^{-1/1000}$.

It is important that the matching is chosen \emph{after} the reserve. Otherwise it could destroy the random copies of $\Pat$.

\subsection{The random extraction}
We remove Hamilton cycles from $G_1$ one after another, until the degree is $2q$. Let $u$ be the current degree, $W_{(u)}$ the current normalised block; the next cycle is chosen with a random orientation according to the law of Theorem~\ref{thm:law} for $W_{(u)}$ (one part) or for the two blocks $W_{(u)}$, $W_{(u)}^\top$ (two parts). All its arcs have the weight $1/u$.

\step{Low degree} We have $2q/d_1\ge n^{-2\delta_0}\ge n^{-2\delta_*}$. By the choice of $\delta_*$ in Section~\ref{ss:exponents}, Corollary~\ref{cor:peelgraph} shows that the blocks $W_{(u)}$ remain weak sectors with fixed exponents, for all possible choices of the cycles. So the extraction never fails.

\step{High degree} Here the number of steps may be so large that $2q/d_1$ is smaller than every power of $1/n$, and we use the randomness. Let $\mathcal L_u=I-P_u$, where $P_u$ is the walk of $W_{(u)}$, so that $\En_{W_{(u)}}(f)=\ip f{\mathcal L_uf}$, and let $\mathcal L=\mathcal L_{d_1}$. We consider these matrices on the space of centred functions, where $\mathcal L$ is positive definite, and put $R_u=\mathcal L^{-1/2}\mathcal L_u\mathcal L^{-1/2}$. We stop the process at the first $u$ with
\begin{equation}\label{eq:stop}
 \norm{R_u-I}>n^{-a_0/2},
\end{equation}
and let $R_{u'}=R_u$ for all $u'<u$ in this case. Suppose that the process has not been stopped at $u$. Then the gap of $W_{(u)}$ is at least half of the gap of $W_1$. Moreover $\norm{\mathcal L_u-\mathcal L}\le2n^{-a_0/2}$, and hence $\norm{W_{(u)}-W_1}\le2n^{-a_0/2}$. So $W_{(u)}$ is a weak sector with exponents $(\frac{a_0}4,B_0+4,D_0+3)$, and Theorem~\ref{thm:law} applies with a constant $\Csh$ which does not depend on $u$.

Let $F$ be the block of the edges of the chosen cycle, with all degrees equal to $2$, let $\mathcal L_F$ be the matrix of the form $\En_F$, and $\Phi_u=\mathcal L^{-1/2}\mathcal L_F\mathcal L^{-1/2}$. As $(u-2)W_{(u-2)}=uW_{(u)}-F$, we have
\[
 R_{u-2}-R_u=\frac{2R_u-\Phi_u}{u-2},\qquad0\preceq \Phi_u\preceq2\Csh R_u,\qquad\E[\Phi_u\mid\text{the past}]=2R_u ;
\]
the last equality follows from Theorem~\ref{thm:law}(i), since the expectation of $F$ is $2W_{(u)}$. So $(R_u)$ is a matrix martingale, also after the time when it is stopped. As $\norm{R_u}\le2$, its increments are bounded by $C/(u-2)$, and $\sum_{u>2q}(u-2)^{-2}=O(1/q)$. The matrix version of Azuma's inequality \cite[Theorem~7.1]{Tro12}, applied to $R_{2q}-I$ and $I-R_{2q}$, shows that the process is stopped with probability at most
\[
 4N\exp(-cqn^{-a_0})=o(1),
\]
since $qn^{-a_0}\ge n^{1/2}$ and $\log N\le n^{1/1000}$. So with probability $1-o(1)$ we reach the degree $2q$.

\subsection{Existence}
Consider a possible outcome of the extraction that reaches the degree $2q$. All vertices of the remaining graph have the even degree $2q$, so we can orient each of its components along an Euler tour. We obtain a balanced orientation $Q$. By Theorem~\ref{thm:reserve}(ii), the arcs of $Q\cup D^-\cup D$ are partitioned into $q+b+h$ Hamilton cycles. Together with the $\frac12(d_1-2q)$ cycles that have been extracted, these are
\[
 \frac{d_1}2+b+h=\Bigl\lfloor\frac d2\Bigr\rfloor
\]
cycles. With the perfect matching, if $d$ is odd, we have an exact Hamilton decomposition of $G$.

\subsection{Counting}\label{ss:counting}
\step{Lower bound} An \emph{extraction} is a sequence of $\frac12(d_1-2q)$ oriented Hamilton cycles of $G_1$ that can occur in the process and reaches the degree $2q$. By Theorem~\ref{thm:law}(ii) the process produces a given extraction with a probability of at most
\[
 \exp\Bigl(\sum_u\bigl(N+o(N)-N\log u\bigr)\Bigr),\qquad u=d_1,d_1-2,\dots,2q+2,
\]
where $o(N)$ is uniform in $u$. As an extraction is produced with probability at least $\frac12$, there are at least
\[
 \tfrac12\exp\Bigl(N\sum_u(\log u-1)-o(Nd)\Bigr)
\]
of them. We complete each of them to an exact decomposition of $G$, as above. How many extractions can lead to the same decomposition? Each of them is a sequence of different cycles of the decomposition, with orientations; so there are at most $2^{d/2}\lfloor d/2\rfloor!$, whose logarithm is $O(d\log d)=o(Nd)$. Comparing the sum with an integral,
\[
 \sum_u(\log u-1)=\tfrac12\bigl(d_1\log d_1-2d_1\bigr)-\tfrac12\bigl(2q\log(2q)-4q\bigr)+O(\log d).
\]
Moreover $d-d_1\le2h+2b+1$ and $q$ are $O(n^{1-\kappa})$, so that $(d-d_1+q)\log d=o(d)$: this is clear if $d=n$, and in the regime of high degree we have $d>n^2$ and $\log d\le\log N\le n^{1/1000}$. This proves $\log\Dec(G)\ge\frac{Nd}2(\log d-2)-o(Nd)$.

\step{Upper bound} This holds for every $d$-regular graph. We count the sequences of $\lfloor d/2\rfloor$ oriented Hamilton cycles with disjoint edge sets; the perfect matching, if $d$ is odd, is then determined. If the edges of some cycles have been removed and the degree is $u$, an oriented Hamilton cycle of the remaining graph is a permutation supported on its adjacency matrix. By Br\`egman's inequality~\cite{Bre73} there are at most $(u!)^{N/u}$ of them. As $\frac1u\log u!=\log u-1+O(\frac{\log(2u)}u)$, the logarithm of the number of sequences is
at most
\[
 N\sum_{u=d,d-2,\dots}\Bigl(\log u-1+O\Bigl(\frac{\log(2u)}u\Bigr)\Bigr)=\frac{Nd}2(\log d-2)+O(N\log^2(2d)),
\]
where $u\ge2$ in the sum. Since $d\ge\ell^a\to\infty$, the error is $o(Nd)$. This proves \eqref{eq:criterioncount}.

\subsection{Symmetric graphs}
Suppose that the automorphism group of $G$ is transitive on the edges. Fix an exact Hamilton decomposition with an order of its cycles, and apply a uniformly random automorphism. Then every edge lies in the $i$-th cycle with probability $N/\abs{E(G)}=2/d$, and in the perfect matching, if there is one, with probability $1/d$. This completes the proof of Theorem~\ref{thm:criterion}. \qed

\section{Generalized Johnson graphs}\label{sec:johnson}

We prove Theorem~\ref{thm:johnson}, and with it Theorem~\ref{thm:odd}, by verifying the hypotheses of Theorem~\ref{thm:criterion}. We take $a=\frac14$, $B=3$, and for $\Theta$ and $\rho$ any admissible numbers, for example $\Theta=5001$ and $\rho=\frac12$.

Let $1\le s\le k\le v/2$, not $v=2k=2s$, and let $v$ be large. We consider $J(v,k,s)$ as a graph with one part, and its bipartite double cover as a graph with two parts. In both cases the matrix $W$ has the $k$-element subsets of $\{1,\dots,v\}$ as rows and as columns, with $W_{XY}=\frac1d$ if $\abs{X\setminus Y}=s$. The numbers $\ell=\lceil\log(2N)\rceil$ with $N=\binom vk$ or $N=2\binom vk$ satisfy
\begin{equation}\label{eq:ell}
 k\log2\le\ell\le v+3,\qquad\ell=O(k\log v),\qquad\ell\ge\log v .
\end{equation}
In particular $\ell\to\infty$ as $v\to\infty$, uniformly in $k$ and $s$. The symmetric group acts transitively on the ordered pairs $(X,Y)$ with $\abs{X\setminus Y}=s$, because the size of $X\cap Y$ determines the sizes of the four cells of the Venn diagram.

\subsection{The spectral gap}
Let $X,X'$ be two $k$-sets with $\abs{X\setminus X'}=1$. They have a common neighbour $Y$ in $J(v,k,s)$: take $k-s$ elements of $X\cap X'$, and $s$ elements outside $X\cup X'$. This is possible because $s\le v-k-1$. So any two vertices of $J(v,k,s)$ are joined by a walk of even length at most $2k$, and the bipartite double cover $\widehat G$ is connected with diameter at most $2k+1$.

Let $\widehat G$ be any connected graph with diameter $D'$, regular and with an automorphism group that is transitive on the edges. Let $f$ be a function on its vertices. Take two independent uniformly random vertices $x,y$, a shortest path from $x$ to $y$, and apply a uniformly random automorphism to it. The ends are again independent and uniform, so the expected value of the squared difference of $f$ at the ends is $2\Var(f)$. Every edge of the path is uniformly distributed on the edges. By the Cauchy--Schwarz inequality $2\Var(f)\le D'^2\,\E(f_{x'}-f_{y'})^2$, where
$x'y'$ is a uniformly random edge. So the second largest eigenvalue of the walk on $\widehat G$ is at most $1-D'^{-2}$.

The eigenvalues of the walk on the double cover are $\pm$ the singular values of $W$. Therefore $\sigma_2(W)\le1-(2k+1)^{-2}\le1-\ell^{-3}$ for large $v$, and \ref{G1} holds.

\subsection{Small sets}
Fix $C\in\mathbb N$, and let $S,S'$ be sets of rows and columns with at most $\ell^C$ elements. If $d\ge\ell^{C+1}$, then $\norm{W_{S,S'}}\le\ell^C/d\le\ell^{-1}$, since all entries are at most $1/d$.

Now suppose that $d<\ell^{C+1}$, and let $\ell$ be large in terms of $C$. As $1\le s\le v-k-1$, we have $v-k\le\binom{v-k}s\le d<\ell^{C+1}$. So $\log v=O_C(\log\ell)$ and $k\ge c_C\,\ell/\log\ell$ by \eqref{eq:ell}. We claim that $\min(s,v-k-s)<C+3$. Otherwise
\[
 d\ge\binom{v-k}s\ge\binom{v-k}{C+3}\ge\Bigl(\frac k{C+3}\Bigr)^{C+3}\ge\Bigl(\frac{c_C\,\ell}{(C+3)\log\ell}\Bigr)^{C+3}>\ell^{C+1},
\]
for large $\ell$, a contradiction. We compare $W$ with the cube, that is, with the graph on the subsets of $\{1,\dots,v\}$ in which two sets are adjacent if they differ in one element. If $s<C+3$, two sets $X,Y$ with $W_{XY}\ne0$ have the distance $j=2s$ in the cube. If $v-k-s<C+3$, we replace each column $Y$ by its complement $Y^c$. The distance of $X$ and $Y^c$ is
\[
 j=\abs X+\abs{Y^c}-2\abs{X\cap Y^c}=v-2s=(v-k-s)+(k-s).
\]
It is bounded, as $k-s\le v-k-s$, and $j\ge1$. Moreover $v-2k=(v-k-s)-(k-s)$ is bounded in this case.

In both cases let $\mathcal V$ be the set of all vertices of the cube at distance at most $j$ from $S$ or from $S'$ (or its image), and $A$ the adjacency matrix of the subgraph of the cube induced by $\mathcal V$. The number of vertices of $\mathcal V$ is at most $\ell^{C'}$ with $C'$ depending on $C$. Every induced subgraph of the cube with $u$ vertices has a vertex of degree at most $\log_2u$: split it by a coordinate that is not constant, and use induction in the smaller part, where one more neighbour has to be counted. So the edges of our
subgraph can be oriented with out-degrees at most $C'\log_2\ell$, by removing such vertices one after another, and the in-degrees are at most $v$. The matrix of an orientation has a norm of at most the geometric mean of the two maximal degrees, so $\norm A\le2(C'v\log_2\ell)^{1/2}$. For $X\in S$ and $Y\in S'$ with $W_{XY}\ne0$ there are $j!$ shortest paths in the cube between the corresponding vertices, all inside $\mathcal V$. Hence $W_{S,S'}\le\frac1{j!\,d}A^j$ entrywise, on the corresponding rows and columns, and
\[
 \norm{W_{S,S'}}\le\frac{\norm A^j}{j!\,d}\le O_C(1)\,\frac{(v\log\ell)^{j/2}}d .
\]
If $s<C+3$, then $d=\binom ks\binom{v-k}s\ge c_C(kv)^s$ and $j=2s$, so the bound is $O_C((\log\ell/k)^s)$. If $v-k-s<C+3$, then $d=\binom k{k-s}\binom{v-k}{v-k-s}\ge c_Ck^{j}$ and $v=O(k)$ for large $k$, so the bound is $O_C((\log\ell/k)^{j/2})$. In both cases it is $O_C((\log\ell)/\ell^{1/2})\le\ell^{-1/4}$ for large $\ell$, as $k\ge c_C\ell/\log\ell$. This proves \ref{G2}, with a function $\lloc$ that does not depend on $v,k,s$.

\subsection{Copies of the commutator}
We construct an injective map $\phi_0$ from the places of $\Pat$ to the vertices of $J(v,k,s)$ that maps edges to edges, such that for $v=2k$ no two images are complementary sets.

\emph{The case $k\ge1702$.} By Lemma~\ref{lem:commutator}, $\Pat$ is contained in $H(1701,850)$; it is sufficient to map this graph. Let $P$ be a set of $1701$ elements of $\{1,\dots,v\}$. Let $A,A'$ denote subsets of $P$ with $850$ and $851$ elements; they are adjacent if $A\subset A'$.
\begin{itemize}
\item If $s\le k-851$, choose sets $U,U'$ disjoint from $P$ with $\abs U=k-850$, $\abs{U'}=k-851$ and $\abs{U\cap U'}=k-s-850\ge1$. Together with $P$ they have $k+s+850\le2k-1<v$ elements, so this is possible. Map $A$ to $A\cup U$ and $A'$ to $A'\cup U'$. If $A\subset A'$, the intersection of the images has $850+(k-s-850)=k-s$ elements, so the images are adjacent. The map is injective, since the image determines its intersection with $P$.
\item If $s\ge k-850$, then $s\ge852$. Choose $U,U'$ disjoint from $P$ with $\abs U=\abs{U'}=k-850$ and $\abs{U\cap U'}=k-s$; here $0\le k-s<k-850$. Together with $P$ they have $k+s+1$ elements, and $k+s+1\le v$ since $v=2k=2s$ is excluded. Map $A$ to $A\cup U$ and $A'$ to $(P\setminus A')\cup U'$. If $A\subset A'$, then $A$ and $P\setminus A'$ are disjoint, so the intersection of the images has $k-s$ elements. The map is injective because $U\ne U'$.
\end{itemize}
If $v=2k$, then $U\cap U'\ne\emptyset$ in both cases, because in the second case $s<k$. So any two images have a common element, and they are not complementary.

\emph{The case $k<1702$.} For $v\ge1702\cdot8341$ choose a set of $k-s$ elements, and for every place of $\Pat$ a set of $s$ further elements, all disjoint. Map each place to the union of the first set and its own set. Any two images are adjacent. For large $v$ we have $v\ne2k$.

Now let $\phi$ be the composition of $\phi_0$ with a uniformly random permutation of $\{1,\dots,v\}$. In the case of the double cover, map the left places to the first copy and the right places to the second copy of the set of vertices. By the transitivity mentioned above, the image of every place is uniformly distributed, and so is the image of every arc, over all arcs or over all arcs from one part to the other. By Remark~\ref{rem:uniform}, \ref{G4} holds.

For \ref{G3} let $\zeta\ne\zeta'$ be two places, and let $i=\abs{\phi_0(\zeta)\setminus\phi_0(\zeta')}\ge1$. Given that $\phi(\zeta)$ is the set $X$ (in the double cover, in the corresponding copy), $\phi(\zeta')$ is uniformly distributed over the $\binom ki\binom{v-k}i$ sets $Y$ with $\abs{X\setminus Y}=i$. We have $i\le k\le v-k$, and $i=v-k$ would imply that $v=2k$ and that the two images are complementary. So $1\le i<v-k$, and the number of sets is at least $v-k\ge\frac v2$. Hence the
conditional probability is at most $\frac2v\le\ell^{-1/4}$ for large $v$, by \eqref{eq:ell}.

\subsection{Conclusion}
All hypotheses of Theorem~\ref{thm:criterion} are satisfied for all large $v$, with the same data for all $k,s$. The number of vertices tends to infinity with $v$. So Theorem~\ref{thm:criterion} gives the exact Hamilton decompositions and \eqref{eq:count}. The graphs are transitive on their edges, and the last part of Theorem~\ref{thm:criterion} gives the ordered random decomposition mentioned after Theorem~\ref{thm:johnson}. This proves Theorem~\ref{thm:johnson}.

For $v=2k+1$ and $s=k$ the graph $J(v,k,s)$ is the odd graph $O_k$, of degree $\binom kk\binom{k+1}k=k+1$. If in the second part of its double cover each set is replaced by its complement, we obtain the middle levels graph $M_k$. This proves Theorem~\ref{thm:odd}. \qed

\section{Concluding remarks}\label{sec:remarks}

\emph{Where the assumptions are used.} The spectral gap and the small norms on small sets are used everywhere, through \cite{V} and through the two selection theorems. The random copy of $\Pat$ is used only for the last $r=n^{\kappa/10}$ cycles. It is natural to ask whether an exact decomposition exists for every regular graph that satisfies \ref{G1} and \ref{G2}. The copies of $\Pat$ are needed because the last cycles must be joined by a local operation. Any
other fixed graph with the properties in Lemma~\ref{lem:commutator} would do, if one can place it in the given graph.

\emph{Effective bounds.} The main obstacle for a moderate value of $k_0$ is not a single estimate. The spectral gap survives a removal of cycles only up to the degree $n^{1-\delta}$, where $\delta$ depends on the constant $C_0$ of \cite{V}, and after that several exponents are chosen, each of which is much smaller than the one before. A proof for all $k\ge3$ would need other ideas, at least for the small and moderate values of $k$.

\emph{The error term in the count.} The proof gives $\log\Dec(G)=\frac{Nd}2(\log d-2+o(1))$, where the error comes from the entropy estimate in \cite{V} and from the degree of the reserve. We do not know the second-order term, even for the odd graphs.

\emph{What the general form of \ref{G4} is for.} If a graph has less symmetry than the graphs in this paper, one can often construct a random copy of $\Pat$ whose places are almost uniformly distributed, for example by starting from a random copy in a more symmetric graph and rejecting some of the outcomes. The condition \ref{G4}(a) then has to be verified by exhibiting a flow, which moves the mass of a place along a path of bounded length. The proof of Theorem~\ref{thm:criterion} does not distinguish between this case and the uniform one: the flow
enters only in the hypothesis \ref{M1} of the Restriction Theorem~\ref{thm:restriction}, and it is subtracted in the correction of the degrees.

\section{Formal verification}\label{sec:formal}

The proofs in this paper are meant to be read without a computer. Most of the results have also been proved in the proof assistant Lean~4~\cite{Lean4} with its library Mathlib~\cite{mathlib20}, in version 4.36.0 of both. This section says which ones, and how. \leanplace

\subsection{What is proved}
The definitions of the graphs and of an exact Hamilton decomposition are in the file \lean{Decomp/Statement.lean}, which imports only Mathlib. A Hamilton cycle is described there as a connected graph on all vertices in which every vertex has two neighbours, and a decomposition of a $d$-regular graph as a family of $\lfloor d/2\rfloor$ such graphs and a perfect matching, which is empty if $d$ is even;
every edge lies in exactly one of these parts. For the count, the family is replaced by a set of cycles, so that the cycles have neither an order nor an orientation, and the vertices are labelled. The number of these decompositions is \lean{Decomp.Count.numDec}, in the file \lean{Decomp/Count/Statement.lean}. It is proved that this is the number of partitions in Definition~\ref{def:exact}, with the Hamiltonian cycles and the perfect matchings of Mathlib (\lean{Decomp.Meaning.numDec_eq_partitions}). The results are the following.
\begin{itemize}
\leancriterion
\item \emph{Odd graphs and middle levels graphs.} The propositions \lean{Decomp.OddGraphTheorem} and \lean{Decomp.MiddleLevelsTheorem} say that there is $k_0$ such that $O_k$ and $M_k$, respectively, have an exact Hamilton decomposition for all $k\ge k_0$. They are proved as \lean{Decomp.oddGraphTheorem_unconditional} and
\lean{Decomp.middleLevelsTheorem_unconditional}. The counts are \lean{Decomp.Count.oddGraphCounting} and \lean{Decomp.Count.middleLevelsCounting}. Together these statements are Theorem~\ref{thm:odd}.
\leanjohnson
\leanlargecriterion
\item \emph{Upper bound for the count.} The bound $\log\Dec(G)\le\frac{Nd}2(\log d-2)+\varepsilon Nd$ holds for every $d$-regular graph $G$ with $d\ge d_0(\varepsilon)$ (\lean{Decomp.Count.upperBound}). Br\`egman's inequality is proved in the project.
\end{itemize}
The counts are written in the following form: for every $\varepsilon>0$ there is a threshold beyond which $\Dec(G)>0$ and
\[
 \Bigl\lvert\log\Dec(G)-\frac{Nd}2(\log d-2)\Bigr\rvert\le\varepsilon Nd .
\]
This is equivalent to the form with the error $o(1)$ used in this paper.

So the conjecture of Biggs, in the form in which we quote it in Section~\ref{sec:intro}, is formally verified for all sufficiently large $k$. In all these statements the thresholds are only shown to exist.

Lemma~\ref{lem:commutator} is part of the formal proof, with the full graph of $8340$ places; its finite verifications are carried out by the kernel of Lean.

\subsection{What is not proved}
\begin{itemize}
\leanmissing
\item \emph{Explicit values.} Nothing is proved for a given $k$. The decompositions for $k=3,4,5,6$ mentioned in Section~\ref{ss:limits} are not in the project.
\end{itemize}

\subsection{Differences between the two proofs}\label{ss:leandifferences}
For degrees that are at most a fixed power of $\ell$, which includes Theorem~\ref{thm:odd}, the formal proof has the architecture described in Section~\ref{sec:overview}. But it is not a transcription of this text, and the two have not been compared line by line. The main differences known to us are the following; larger degrees are discussed in Section~\ref{ss:leanlarge}.
\begin{itemize}
\item The spectral gap is written as a Poincar\'e inequality, and the norm of a submatrix as a bound on a bilinear form. The equivalence with \ref{G1} and \ref{G2} is elementary, but it is not formalized. It matters only for the criterion, since the final statements on the graphs in Theorems~\ref{thm:odd} and~\ref{thm:johnson} do not mention these notions.
\leanscale
\item In the placement, a candidate is proposed with probability $2\pi_{\mathbf e}$ and kept only if an independent coin allows it, instead of solving \eqref{eq:isolation}. Each candidate is still kept with probability exactly $\pi_{\mathbf e}$.
\item In Section~\ref{sec:sparsification}, the entries in the support of walks replace the connected sets of places, and the hypothesis on the exclusion classes is weaker.
\item In the windows, all colours preserve the word and the position everywhere, except for the principal colour at the junction. The windows are placed after all decisive transitions.
\item In Section~\ref{sec:absorption}, there is one type of paths for each matching, instead of the four kinds of paths at the end of the proof.
\item The gap of the generalized Johnson graphs is bounded from below by $1/(8k^2)$, by an induction on the number of exchanged elements, instead of the argument with the diameter.
\item For polynomial degree the count is an induction in which one cycle is removed at a time, instead of counting sequences of cycles as in Section~\ref{ss:counting}. The number of cycles available in each step comes from the entropy of the law in the main theorem of \cite{V}, not from \ref{V2}. The induction uses the bound $2(h+b)+2q+1\le11\,d^{1-c}$ with some $c>0$, for the degrees of the reserve and of $Q$, which is proved explicitly. If $d$ is odd, the lower bound counts only decompositions with one fixed perfect matching, as
in Section~\ref{sec:extraction}.
\end{itemize}

\subsection{The formal proof for large degree}\label{ss:leanlarge}
Let $d>\ell^A$ with a large constant $A$. The formal proof does not choose a scale $n<d$ as in Section~\ref{ss:scale}. It reduces the problem to the criterion for polynomial degree, as follows. This is only a sketch; for the details we refer to the project.

\emph{Existence.} First we put aside a regular subgraph $K$ of $G$ whose degree is at most a fixed power of $\ell$. It contains many copies of $\Pat$ without common edges, chosen one after another; a sparse graph that makes the degrees equal; a perfect matching, if $d$ is odd; and a regular graph whose normalised matrix is close to $W$. The graph $K$ is chosen such that for every regular subgraph $L'$ of $G\setminus K$ whose degree is at most a certain smaller power of $\ell$,
the criterion applies to $K\cup L'$. Here \ref{G4}(a) is needed in its general form, because a random one among the chosen copies is only almost uniform. The remaining graph $L=G\setminus K$ is regular of even degree. It is exhausted in $O(\ell)$ stages. In each stage we divide $L$ into regular graphs of polynomial degree, the \emph{groups}, each of which is close to $W$ after normalisation. From each group we remove Hamilton cycles, given by the main theorem of \cite{V}, until about half of
its degree is left. The laws of these cycles have the correct arc probabilities; so the remainder of a group is on average proportional to the group, and by an inequality for traces of sums of independent random matrices we can choose the outcomes such that the union of the remainders is again close to $W$. When the degree has become polynomial, the criterion is applied to the union of $K$ and what remains.

The copies in $K$ can be chosen in this way only if the conditional probabilities in \ref{G3} are at most $\ell^{-T}$ with a large $T$. For the generalized Johnson graphs one uses copies in which any two vertices differ in many elements. Where the parameters do not permit this, $v$ is larger than a given power of $\ell$, and copies as in Section~\ref{sec:johnson} suffice.

\emph{Count.} For a $2t$-regular graph $H$ let $X(H)$ be the number of sequences of $t$ oriented $2$-factors that partition the edges of $H$. The lower bound for the permanent of a doubly stochastic matrix gives
\[
 X(H)\ge\exp\bigl(Nt(\log(2t)-2)\bigr),
\]
without an error term, if it is applied first to the orientations of $H$ and then to the $2$-factors. By induction on the stages one proves that $X(L)\le e^{E}\,\Dec(K\cup L)$, where $E\le\varepsilon Nd$ for every fixed $\varepsilon>0$, if $d\ge\ell^A$ and $N$ is large. In one stage, the entropy of the laws of the cycles bounds from below the number of ways to choose the cycles that are removed, and the remainders of the groups are still counted by $X$. It is important that $X$ occurs on both sides: the union of the remainders can be divided among the groups in exponentially many ways,
so one cannot simply count the divisions of $L$ into groups and the outcomes in each group. With $L=G\setminus K$ this gives the lower bound for $\Dec(G)$, since the degree of $K$ is small compared with $d$. The upper bound is the general one. In Section~\ref{ss:counting} this difficulty does not arise: the cycles are removed one at a time from the whole graph, and a decomposition is obtained from at most $2^{d/2}\lfloor d/2\rfloor!$ extractions.

\subsection{Code from other projects}\label{ss:leancode}
The formal proof does not assume any result of \cite{V}: what it needs from that paper is proved in the same environment. It uses the library \lean{ArcMarginals}, that is, the formalization of the main theorem described in \cite[Section~17]{V}. Some intermediate results of \cite{V}, for instance a form of \ref{V4}, had to be stated and proved again in a slightly more general form. \leanweak

The library \lean{ArcMarginals} contains a proof of the lower bound for the permanent of a doubly stochastic matrix (van der Waerden's conjecture), in the folder \lean{ArcMarginals/VdW}. This part is adapted, with modifications, from the project \lean{formalization-beyond-bethe} of Nima Anari~\cite{Ana26}, which is distributed under the Apache License~2.0. The present formal proof depends on it, through the main theorem of \cite{V} and, for large degree, also directly in the count.
The proof of Br\`egman's inequality is copied from the folder \lean{circular-schedules} of the same repository. Four other files adapt proofs from \lean{ArcMarginals}. The origin of all this code is recorded in the file \lean{NOTICE} of the project.

\subsection{Checks and limits}
The project declares no axiom, and its proofs use neither \texttt{sorry} nor \texttt{native\_decide}; only in \leanfinalfile, which contains statements without proofs, \texttt{sorry} stands in the place of each proof. The results named above depend only on the three standard axioms of Lean, \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. \leanchecks

Three separate AI agents, which had written neither the formal proof nor this paper, have audited the formal statements. The first two examined the existence and the count, at a time when the count for the generalized Johnson graphs was proved only for polynomial degree. The third examined the count for all degrees, the restrictive form of the criterion for large degree, and the statements in \leanfinalfile. They compared the formal statements with those of this paper, and proved some consequences as a test: the parts of a decomposition are given by Hamiltonian cycles in the sense of Mathlib; there are arbitrarily large graphs that satisfy the hypotheses of the criterion, and the same holds for its restrictive form; and the Petersen graph $O_2$ has no exact Hamilton decomposition, so that a condition such as $k\ge k_0$ cannot be omitted. The third agent also verified, with a separate program, that the graph described by tables in \leanfinalfile{} has the properties in Lemma~\ref{lem:commutator}. The definition of the number of decompositions is tested on the complete graphs with $4$ and $5$ vertices, which have $3$ and $6$ exact decompositions. The audits concern the statements and the axioms; the proofs, which are checked by Lean, were not read line by line. The agents used the same AI model as those that wrote the formal proof. No human expert has checked the formalization. A reader who wants to rely on it has to check that the formal statements express those of this paper, and has to trust the kernel of Lean. It does not certify the present text.

\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The proof comes from notes written with Astra~6.3, which contributed the main ideas. The critical rereadings of these notes and of the present text, the search for earlier work, the text and its figures, and the formalization described in Section~\ref{sec:formal} with its audits are the work of Claude (Anthropic; the model Opus~5.6, used through Claude Code), as separate agents. For the older library \lean{ArcMarginals}, which the formalization uses, see the declaration in~\cite{V}. The author directed the work. These rereadings are not a substitute for peer review: no human expert has checked the paper or the formalization. The two programs mentioned after Lemma~\ref{lem:commutator} concern only the finite identities in that lemma.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}